\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs,graphicx,xcolor}
\usepackage[margin=27mm,headheight=14pt]{geometry}
\usepackage{fancyhdr}
\definecolor{ink}{RGB}{24,44,65}
\definecolor{teal}{RGB}{0,90,104}
\usepackage[colorlinks,linkcolor=teal,citecolor=teal,urlcolor=teal]{hyperref}
\hypersetup{pdftitle={A planar quartic vector field with exactly 75 limit cycles},
  pdfauthor={},pdfkeywords={limit cycles, Hilbert's sixteenth problem,
  polynomial vector fields, slow-fast systems, computer-assisted proof},
  bookmarksnumbered=true}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\proofrepo}{\href{https://github.com/agerko1729/hilbert-16-examples/tree/quartic75-v1/quartic75}{\texttt{agerko1729/hilbert-16-examples}}}
\title{A planar quartic vector field with exactly 75 limit cycles}
\author{}
\date{}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} A planar quartic vector field\\[2pt]
with exactly 75 limit cycles\par}

\end{center}
\begin{abstract}
We construct a planar polynomial vector field of degree four with rational
coefficients and prove that it has exactly 75 nonconstant periodic orbits.
All are hyperbolic. They form four disjoint nests of 38, 22, 11 and 4
cycles. This gives $H(4)\ge 75$ in Hilbert's sixteenth problem.
In an auxiliary plane, a line representing infinity cuts the ovals
of a first integral. On divided central ovals the two first-order
displacements are opposites. Each of 22 zeros yields one cycle on
each side of the line. A second-order calculation gives 16 more
on uncut ovals, where the first-order displacement vanishes. The remaining
15 lie between two conics. To exclude further orbits, we bound the
variation of energy along an arbitrary periodic orbit and compare its
interior with explicit superlevel regions, even at a saddle connection.
The exact count persists on an open set of coefficients. The proof
uses interval arithmetic. A separate Lean proof covers existence and
hyperbolicity of 75 cycles.
\end{abstract}

\section{The result and its scope}\label{sec:result}

\begin{theorem}\label{thm:main}
The vector field \eqref{field75} with the rational data of
Section~\ref{sec:inputs} and $\epsilon=10^{-50\,000\,000}$ has total
degree four. Its nonconstant periodic solutions have exactly $75$
distinct images in the plane, all hyperbolic limit cycles.
They form four nests of sizes $38,22,11,4$ with disjoint outer
interiors. Of the cycles, $38$ are attracting and $37$ repelling.
\end{theorem}

We count a closed orbit once, regardless of its starting point or the
number of times a solution traverses it. A \emph{limit cycle} is an
isolated periodic orbit. It is \emph{hyperbolic} if the derivative
of its transverse first return differs from one. A \emph{nest} is a
family of cycles whose bounded interiors are ordered by inclusion.

Let $H(n)$ be the supremum of the number of limit cycles of a
real planar polynomial field of degree at most $n$. The theorem gives
a lower bound on $H(4)$. The upper bound of 75 is for the specified
field. Corollary~\ref{cor:open} extends the count to an open
neighborhood of that field without giving a radius.

\medskip\noindent\textbf{Guide to the proof}\par\smallskip
\noindent
\begin{tabular}{@{}ll@{}}
\toprule
Sections & Main steps\\
\midrule
\ref{sec:field}--\ref{sec:contours75}
  & Define the rational field and identify the limiting contours.\\
\ref{sec:calibration}--\ref{sec:fulltest}
  & Bracket 59 cycles at first order and 16 at second order.\\
\ref{sec:exteriorquant}--\ref{sec:proof}
  & Transfer the sign and slope bounds to actual returns.\\
\ref{sec:clearance}--\ref{sec:interp}
  & Confine every orbit and exclude additional fixed points.\\
\ref{sec:configuration}--\ref{sec:open}
  & Prove the configuration in Figure~\ref{fig:configuration} and its persistence.\\
\ref{sec:verify}
  & Reproduce the arithmetic and identify the scope of the Lean proof.\\
\bottomrule
\end{tabular}

\newpage
\begin{figure}[!ht]
\centering
\includegraphics[width=\linewidth]{configuration.pdf}
\caption{The configuration of all 75 cycles. On the left, the
ellipse $K=0$ and the cut $L=0$ divide the disk $Q>0$ into four
regions in the auxiliary $(x,y)$ plane. On the right, each ring
represents one cycle. The rings show containment and forward-time
stability, with a wider gap between groups in the table. Their
shapes and distances are schematic. The nests of 4 and 11 each
have three annular cycles surrounding the cycles near one peak.
Section~\ref{sec:configuration} proves the configuration.}
\label{fig:configuration}
\end{figure}

\subsection{How the four nests arise}
Write $(X,Z)$ for the polynomial coordinates. In the auxiliary
plane, $L=y+d=1/Z$, so the two sides of the cut $L=0$ correspond
to the two signs of $Z$. The disk $Q>0$ contains the ellipse $K=0$.
In both planes the outermost cycles of different nests enclose
disjoint disks.

Inside the ellipse, a cut through a level oval leaves two arcs.
Join each arc to the intervening segment on the cut to form two
\emph{clipped} contours. Their leading return displacements are
opposites. The same 22 sign changes therefore give 22 cycles on
each side. The 16 cycles from uncut ovals lie inside the upper
group of 22, giving the largest nest.

Between the conics, low levels bound annuli. The cut divides each
annulus in two. Three cycles arise on each side. At higher levels
there are two peaks, each surrounded by its own ovals. The three
upper annular cycles enclose one peak cycle. The three lower ones
enclose eight. This accounts for the two smaller nests.

\newpage
\subsection{From limiting contours to actual returns}
The segment on the cut is a limiting path. Actual trajectories
approach the cut, travel close to it and leave on the same side.
The limiting period includes contributions from the arcs and
the connecting segments. It controls the displacement to first
order for $44+6+9=59$ cycles. The same integral around an
uncut central oval vanishes identically.

The key to the remaining 16 cycles is what happens when a
central oval becomes tangent to the cut. Write $s$ for the
logarithmic level measured from tangency. As $s$ increases to
zero, the lower arc and its chord enclose a shrinking cap.
The period of this cap determines the fractional powers of $s$
in the next displacement coefficient on the uncut side, $s>0$.
After adjusting the integer powers, we obtain an approximation
to a degree-16 Chebyshev polynomial in a rescaled $\sqrt{s}$.

To pass from these calculations to hyperbolic cycles, we control
the error in the return and its derivative. Close to the cut the
traversal can take a very long time. We estimate the multiplier
by a variational equation along the path in
Section~\ref{sec:exteriorquant}. On the uncut ovals we use
analyticity in the parameters in Section~\ref{sec:mixbound75}.
A \emph{bracket} below is an interval of section energies with
opposite displacement signs at its ends.

For the upper bound, the starting point is an unknown orbit.
We prove it stays in one of the four regions of the figure.
Inside the ellipse, concavity supplies sections and a direct
estimate excludes the tangency band. Between the conics, a
return near a saddle need not follow a single regular oval.
We compare the Jordan interior of the orbit with one or two
explicit regions in area. Stokes' theorem then gives a necessary
inequality for the corresponding contour integrals. Uniform
estimates exclude all but the original brackets.

\subsection{Relation to earlier work}
Bounding $H(n)$ and describing the possible arrangements of the cycles are
the dynamical part of Hilbert's sixteenth problem~\cite{hilbert}.
By simultaneous bifurcation from three
centers, Christopher~\cite{christopher} obtained $22$ cycles in
degree four and Prohens and Torregrosa~\cite{prohens} obtained
$8+12+8=28$. A computational precedent is Johnson's use of
pseudo-Abelian integrals for a symmetric quartic~\cite{johnson}.
Br\'ehard, Brisebarre, Joldes and Tucker~\cite[Sec.~7.1]{brehard}
found an implementation error in the argument for $26$ cycles and
proved a lower bound of $24$ with different perturbation coefficients.

Recent unrefereed preprints contributed by Gerko~\cite{ag28,ag30}
report cubics with at least $28$ and exactly $30$ cycles, respectively. Those contributed by
Be\v{s}evi\'c~\cite{iv29,iv40} report quartics with at least $29$ and at least $40$
hyperbolic cycles. The latter construction adds ten distant
cycles to a variant~\cite{iv30} of the cubic in~\cite{ag30}.

In degree two, Galias and Tucker~\cite{songling} proved an
exact count of four for the Songling system. In degree three,
Chen, He and Jia~\cite{chen} exhibit three configurations of
25 cycles. The cubic constructions in~\cite{ag28,ag30} pair zeros on two
families of ovals by making the sum of two period integrals small.
Here the two integrals on opposite sides of the line sum to zero
identically for the divided central ovals. As in~\cite{ag30},
we also use path length to control displacement errors when
return times can be very large.

The integrable part has the slow-fast Darboux form studied by
Bobie\'nski, Marde\v{s}i\'c and Novikov~\cite[Eq.~(1.3)]{bmn}.
In the notation of Section~\ref{sec:field}, set $\sigma=0$,
multiply $\alpha$ by $L$ and hold the conic $K^*$ fixed.
The slow curve is $L=0$ and the fast first integral on each
sign component is $Q|K^*|^\nu$. Their bound on isolated zeros
of the first variation assumes a single quadratic contact and
no interior singularity of the fast foliation. Our upper central
region contains a fast center. In Section~5, item~(2) and
Figure~5.1 of \cite{bmn}, the authors discuss precisely such
a slow curve cutting a nest of periodic orbits. We prove the return estimates
separately. Huzak~\cite{huzak} studies finite cyclicity near
nilpotent contact points in this setting.

On regular uncut ovals the second-order calculation in
Section~\ref{sec:ordinary75} uses the decomposition underlying
Fran\c{c}oise's algorithm~\cite{francoise,annulus}. We also
compute how the first variation changes as the slow-fast
parameter varies. The fractional powers in this term link
the displacements on the two sides of the tangency.

\subsection{Exact specification of the example}\label{sec:inputs}
The exact inputs are $\epsilon=10^{-50\,000\,000}$ and the
decimal strings in \texttt{coefficients.json}, read as rationals.
Some cancellations use thousands of digits. The rounded values
in Section~\ref{sec:field} convey the geometry only. The file
is supplied with the source under \texttt{anc/} and in the
\href{https://github.com/agerko1729/hilbert-16-examples/tree/quartic75-v1/quartic75}{versioned proof archive}. Its SHA-256 digest is
\begin{center}\small\ttfamily
03fc939d94dda083a793f327e14f0083d85da8abf5c72116df6ea37075f3d19c
\end{center}
For a direct polynomial specification, each row of
\texttt{monomials.txt} in the proof archive gives a component
and $(i,j,a_0,a_1,a_2)$. Its contribution is
$(a_0+a_1\epsilon+a_2\epsilon^2)X^i Z^j$.
The verifier expands \eqref{field75} and checks every row.

\section{The rational vector field}
\label{sec:field}
We first specify the field by a differential in an auxiliary
plane. Two cancellations make its projective transform polynomial.
In \texttt{coefficients.json} denote the entries of
\texttt{geometry} by $p,q,d,t_{\rm rot},m$ in order. Put
\[
 c=(1-t_{\rm rot}^2)/(1+t_{\rm rot}^2),\qquad e=2t_{\rm rot}/(1+t_{\rm rot}^2),\qquad \nu=1/m .
\]
They give $p\simeq1.02575,\ q\simeq 12.5318,\ d\simeq.25762,\ t_{\rm rot}\simeq.1889045$
and $m\simeq735.05549$. The value of $m$ only enters
the equations as a scalar. In auxiliary coordinates put
\[
 U=cx-ey,\quad W=ex+cy,\quad L=y+d,\quad
 Q=1-U^2-W^2,\quad K=1-pU^2-qW^2 .
\]
The eleven entries of \texttt{omega} in order are
\[
 (A_{1,0},A_{1,1},A_{1,2},A_{2,0},A_{2,1},A_{2,2},
  G,t_0,t_1,t_3,t_5).
\]
Take $A_i(z)=\sum_{j=0}^2 A_{i,j}z^j$. Define
\begin{align*}
 \omega&= A_1(Q)dW - A_2(Q)dU
  -\tfrac12 Q(A_{1,2}W-A_{2,2}U)dQ-G\,dK,\\
 T(x)&=t_0+t_1x+t_3x^3+t_5x^5,\qquad b(x)=-t_5x^4 .
\end{align*}
The seven entries of \texttt{Y} are $y_1,\ldots,y_6,\gamma$.
Use the six $y_j$ in the exact formulas of
Section~\ref{sec:controls} to set
\[
 K^*=K+\epsilon(u_U U+u_W W),\quad
 \omega^*=\omega+\epsilon\omega_1,\quad
 \epsilon=10^{-50\,000\,000},\quad \sigma=\epsilon\gamma .
\]
The appearances of $K$ in $\omega$ and $\omega_1$
remain centered. Put
\[
 \alpha=K^*dQ+\nu Q\,dK^*+\epsilon QK^*dL/L
 -\sigma(\omega^*+\epsilon b\,dx+\epsilon T\,dL/L).
\]
The actual field in coordinates $(X,Z)$ is
\begin{equation}\label{field75}
 (\dot X,\dot Z)=Z^4(-x\alpha_x-L\alpha_y,-\alpha_x),\qquad
 x=X/Z,\qquad y=1/Z-d .
\end{equation}
Here $\alpha_x,\alpha_y$ are coefficients of the form.
The homogeneous part of degree four in $\omega$ annihilates
the radial vector $(x,y)$, and $xb+T$ has degree at most four. Thus both
entries in parentheses are polynomials of total degree
at most four in $x,L$, with powers of $\epsilon$ at most
two. Each $x^iL^j$ becomes $X^iZ^{4-i-j}$ after the
substitution and multiplication by $Z^4$.
In particular the formula extends polynomially to $Z=0$.
The script \texttt{plane.py} expands it over the rationals,
checks the table, and finds a coefficient of degree four
whose constant part in $\epsilon$ has magnitude above one.
All parts have magnitude below $10^{22}$, proving exact
degree four. On $Z\ne0$ the auxiliary equations are
$Z^2(-\alpha_y,\alpha_x)$. Each half-plane of fixed
sign of $L$ maps diffeomorphically to the half-plane with
that sign of $Z$.

\subsection{Six rational perturbation directions}
\label{sec:controls}
The entries $y_1,\ldots,y_6$ select six perturbation directions.
The last two displace the center of $K$ and modify the
differential as well. The choice of the corrections is explained
in Section~\ref{sec:controlverify}.

Apply the following formulas to the two rows
\[
\begin{array}{c|ccccc}
 P&R&k&\rho&a(Q)&y\\ \hline
 U&W&p& 1&A_1(Q)&y_5\\
 W&U&q&-1&A_2(Q)&y_6
\end{array}
\]
Write $a(Q)=a_0+a_1 Q+a_2 Q^2$ and set
\begin{align*}
 t_k&=\frac{m(k-1)}{k(m+1)},&
 E(Q)&=(m-1)a_0+ma_1 Q+(m+3/2)a_2 Q^2,\\
 u_P&=\frac{(m-1)y}{E(t_k)},&
 C_0+C_1Q&=\frac{u_P}{k(m+1)}
        \big[ma_1+(m+3/2)a_2(Q+t_k)\big],\\
 A_P(Q)&=\frac{m-2}{2(m-1)}C_0+\frac{C_1}2 Q,&
 B_P(Q)&=-\frac{m}{2(m-1)}C_0-\frac{C_1}2 Q .
\end{align*}
Each row requires $E(t_k)\ne0$. With
$\chi=y_1K+y_2+y_3(1-Q)$, take
\begin{align*}
 r_0+r_1Q+r_2K&=-\chi+B_U(Q)-A_W(Q),\\
 s_0+s_1Q+s_2K&=\chi+y_4+A_U(Q)-B_W(Q),\\
 \omega_1&=W(r_0+r_1Q+r_2K)\,dU+U(s_0+s_1Q+s_2K)\,dW .
\end{align*}
These coefficients are rational for rational data. The differential
has degree at most three. The function \texttt{regular} in
\texttt{regular.py} returns $u_U,u_W,(r_0,r_1,r_2),(s_0,s_1,s_2)$.

\section{Energy levels and limiting contours}
\label{sec:contours75}
Where the expressions are defined in $Q>0$, put
\begin{gather*}
 h=Q^m K,\qquad f=\log Q+\nu\log|K|,\qquad f_\epsilon=f+\epsilon\log|L|,\\
 \mu=\omega/(QK),\qquad \tau=T/(QK),\qquad \psi=\mu-\tau\,df .
\end{gather*}
Use a star when replacing $K$ by $K^*$ and $\omega$ by
$\omega^*$. Along trajectories with the denominators
nonzero we have
\begin{equation}\label{id}
 df_\epsilon^*=\sigma\Theta,\qquad
 \Theta=\frac{\omega^*+\epsilon b\,dx-T\,df^*}{QK^*-\sigma T}.
\end{equation}
We also write $E=f_\epsilon^*$. The identity follows by substituting $\epsilon\,dL/L=df_\epsilon^*-df^*$
in $\alpha=0$.

Multiplying the auxiliary field by $L^3$ gives
$(-L\alpha_y,L\alpha_x)$, analytic across the line and equal to
$(-\epsilon(QK^*-\sigma T),0)$ there. At
$\epsilon=\sigma=0$ the line consists of equilibria.
Where $QK\ne0$, the transverse eigenvalue is $QKf_x$.
Dividing it by the leading slow speed $-QK$ gives
$-f_x(x,-d)$. Its integral between two points on the
line vanishes precisely when their heights agree. This
balance of contraction and expansion is an entry--exit
relation (compare~\cite{entryexit}). Section~\ref{sec:exteriorquant}
proves the passage estimates directly.

In a chosen component of $Q>0$ with $K$ of either fixed sign,
take the superlevel sets $|Q^mK|\ge |h|$. Intersect them with
either closed half-plane bounded by $L=0$. Orient each boundary
of a clipped disk counterclockwise, with the superlevel region
on the left. Take the first return
in this orientation, using negative time where necessary.
A return and its inverse have the same fixed points.
A piece following the cut
joins two points where $f$ on the cut has the same value, with
strictly larger values in between. Define the contour integral by
\[
                  I_\pm(h)=h\oint\psi ,
\]
for the indicated boundary in $L\gtrless0$, including its
segments on $L=0$. If several components occur, specify
the component when using this notation. We allow an
ordinary oval to have no cut segment. On an ordinary arc
$df=0$, while on the line one uses the full $\psi$. We call $I/h$ the
normalized integral. If $\Delta(F)$ is the change of
$f_\epsilon^*$ from a section mark of energy $F=\log|h|/m$
to its return, the two estimates we need are
\[
 \begin{array}{ll}
 \Delta(F)/\sigma=I(h)/h+R_1(F)
    &\text{on the first-order families},\\
 \Delta(F)/(\sigma\epsilon)=M(F-f_\tau)+R_2(F)
    &\text{on the uncut central family}.
 \end{array}
\]
Here $f_\tau$ is defined below and $M$ in \eqref{mix}.
Both $R_i$ and $R_i'$ are smaller than $10^{-50\,000}$
in absolute value on the brackets used in the proof.

\subsection{Which paths close}
For $K>0$ the function $f$ is strictly concave and
has one maximum at the origin. Its regular ovals bound convex
disks. A cut across a disk gives one arc and a line segment
on each side. Let $x_\tau$ be the maximizer of $f$ on the cut
between the two roots $x_-<x_+$ of $K$ there. Write $f_\tau$
for its value. Near the tangency use $s=f-f_\tau$ as the
signed level offset. For small $s>0$ the full oval lies above
the cut. For $s<0$ near zero the lower part is a short cap (Figure~\ref{fig:contours}).

\begin{figure}[tb]
\centering\includegraphics[width=\textwidth]{contours.pdf}
\caption{On the left, the cut crosses the ellipse at $x_-$ and
$x_+$. The red point is $(x_\tau,-d)$. The disk inside the ellipse has $K>0$. On the right,
arcs of three central ovals near the maximizer $x_\tau$ on the cut,
with level offsets $s=-0.004,0,+0.004$. The shaded cap belongs
to the lowest level. Vertical distances in the detail are
magnified by a factor of about $2.86$. The sixteen uncut cycles
and the nearest seven pairs have much smaller absolute offsets.}
\label{fig:contours}
\end{figure}

For $K<0$ write $(U,W)=r(\cos\theta,\sin\theta)$ and
$J=p\cos^2\theta+q\sin^2\theta$. On this ray
\[
       |h|=Q^m[J(1-Q)-1],\qquad 0<Q<1-1/J .
\]
The unique maximum occurs at $Q=m(1-1/J)/(m+1)$ and
increases strictly with $J$. At heights below the maximum
for $J=p$, the uncut region is an annulus bounded by two
radial graphs. Above it and below the maximum for $J=q$,
there are two disks near the two $W$ semiaxes. The graphs
join smoothly at their ends since $J'$ is nonzero there.
On either disk the indicated semiaxis passes through
the center, where $|h|$ takes its maximum. For existence we avoid
the separating level with saddle points. For the upper bound
we treat it in Section~\ref{sec:detect}.

Put $V=1-d^2$. Between the roots
$-\sqrt V,x_-,x_+,\sqrt V$ on the cut, $f$ is strictly
concave on each of the three intervals. This follows by
factoring both quadratics and differentiating
$\log|x-x_j|$ twice. In the checked geometry
$W(x_-)<0<W(x_+)$ on the cut, and $W$ increases there.
The two exterior intervals thus correspond to opposite
signs of $W$. At small negative heights the annulus has
two cut intervals, each joining the inner and outer
boundaries. Each oval crosses the cut transversely twice
and contributes one connected arc on each side. The two
cut segments pair the four ends into a single circuit on
each side. The inner arc runs clockwise around the hole. This description persists below
the saddle level when both cut maxima are higher, as checked
below. Above the saddle level each peak disk can have
only one cut interval. The part on the side containing
its center is called the major part. The whole radial segment
through the peak stays on this side, including the outer
mark of the circuit. The other part, if present,
is the minor part. The major part continues into a full oval
as the cut interval shrinks to a point. Indeed the $+W$
semiaxis is above the cut outside $K=0$ and the $-W$
semiaxis is below it since $d<c/\sqrt q$. The cut maxima
are strictly below the disk maxima. The vanishing
cut interval therefore gives a regular tangency, with
the normal derivative of $f$ into the major side positive.

\subsection{Cancellation on full contours}
Under the half-turn $(U,W)\mapsto(-U,-W)$ the first three
terms in $\omega$ change sign. The last term divided by
$QK$ integrates to zero on any full level since
$dK/(QK)=-m\,dQ/Q^2$ there. Thus the full central and
annular boundary periods vanish. Splitting their boundaries
with the cut gives opposite tests on opposite sides since
the line contributions cancel. The two perturbed return maps
can have their zeros at different heights in a common bracket.
The two peak disks are
exchanged by the half-turn, so their full periods are
negatives of one another. We write $x_p=x_+$ and $x_m=x_-$.
The upper reference $\mathcal B_+$ is the integral of
$Q^{m-1}\omega$ along the upper arc of $K=0$ from
$x_p$ to $x_m$, minus $\nu[Q^{m-1}T]_{x_p}^{x_m}$.
The term $\mathcal B_+/|h|$ dominates the test at the very
smallest levels and rapidly becomes negligible as $|h|$ grows.
Its prescribed small size accounts for the exceptional precision
of one of the input coefficients.

For reference, the numerical tests use the following level
coordinates, with $A=1-1/q$.
\[
\begin{array}{c|l}
 F=\log|h|/m                 &\text{logarithmic energy}\\
 t=e^F                       &\text{low and middle levels}\\
 j=\log(m|h|/(qA^{m+1}))     &\text{levels near the exterior maxima}\\
 s=F-f_\tau                  &\text{offset from central tangency}\\
 v=\sqrt{-s},\quad u=\sqrt{s}&\text{cut and uncut sides, respectively}
\end{array}
\]
In these tests the geometry, including the rotation parameter
$t_{\rm rot}$ in Section~\ref{sec:field}, is held fixed.

\section{Computing the reference integral on the ellipse}\label{sec:calibration}

Write $L_0=1-1/p$, $A=1-1/q$, $V=1-d^2$. On $y=-d$ we have
$U=cx+ed$, $W=ex-cd$, $Q=V-x^2$ and $K=-ax^2+2bx+f_0$,
where
\[
 a=pc^2+qe^2,\qquad b=(q-p)ced,\qquad
 f_0=1-(pe^2+qc^2)d^2 .
\]
Thus our two abscissas are $x_p=(b+\sqrt{b^2+af_0})/a$ and
$x_m=(b-\sqrt{b^2+af_0})/a$. This calculation uses the rational
parameters directly, with $c^2+e^2=1$ imposed exactly.

For either abscissa $x$ put $r=Q(x)/A$, $k=L_0/A$ and
\[
 J_j(z)=\int_0^1\big[z+(r-z)t^2\big]^{j-1}\,dt .
\]
Assume $0<k<r<1$, $m>0$ and $\cos(\pi m)\ne0$. Define
\[
 C_m=\sqrt{\pi}\,\Gamma(m)/\Gamma(m+1/2),\qquad s=1/2-m.
\]
Then the two moments needed at $x$ are
\begin{align*}
 J_m(k)&=\frac{k^{-s}}{2\sqrt{r-k}}
          \big[C_m\tan(\pi m)-\mathrm B_{k/r}(s,1/2)\big],\\
 J_m(1)&=\frac{\mathrm B_{1-r}(1/2,m)}{2\sqrt{1-r}}.
\end{align*}
Here $\mathrm B_z$ denotes the lower incomplete beta function with
analytic continuation in its parameters. Indeed, substituting
$u=k/(k+(r-k)t^2)$ in the first integral gives the factor
$k^{-s}/(2\sqrt{r-k})$ times
$\int_{k/r}^1 u^{s-1}(1-u)^{-1/2}\,du$.
For $0<m<1/2$ this integral is a difference of beta functions,
and Euler's reflection formula gives
$\mathrm B(s,1/2)=C_m\tan(\pi m)$. The integral from $k/r$ to $1$
is entire in $s$, so the difference continues to the stated $m$.
The second formula follows by substituting $u=(1-r)t^2$.
For $r<1/2$ we use $C_m-\mathrm B_r(m,1/2)$ in its numerator.
Integration of the derivative of $t[z+(r-z)t^2]^m$ gives
\[
 (2m+1)J_{m+1}(z)=r^m+2mzJ_m(z).
\]

Write $(v,b_1)=(J_m(k),J_{m+1}(k))$ and
$(w,b_2)=(J_m(1),J_{m+1}(1))$. The coefficient vector is
\[
 P=(A_{1,0},A_{1,1},A_{1,2},A_{2,0},A_{2,1},A_{2,2},
 G,t_0,t_1,t_3,t_5).
\]
The normalized upper reference $\mathcal B_+/A^{m-1}$ equals
$R\cdot P$, where $R=H(x_p)-H(x_m)$ and $H$ is the row vector
\[
 H(x)=\big(-Wv,-WAb_1,-WL_0Ab_1,Uw,UAb_2,UA^2b_2,0,
             r^{m-1}(1,x,x^3,x^5)/m\big).
\]
Indeed, on $K=0$ the coefficients of $dW$ and $-dU$ in $\omega$
reduce respectively to $A_{1,0}+(A_{1,1}+L_0 A_{1,2})Q$ and
$A_{2,0}+(A_{2,1}+A A_{2,2})Q$. Their primitives weighted by
$(Q/A)^{m-1}$ are obtained by integrating each coordinate from
zero. The arc runs from $x_p$ to $x_m$ and the last four entries
give the oppositely oriented cut term.

\paragraph{The numerical certificate.}
The function \texttt{reference} in \texttt{check.py} sets
the working precision to 19,000 decimal digits before converting
any coefficients to balls. It uses \texttt{calibration.py} to
enclose $R$ and evaluates $R\cdot P$ with these same
ball-arithmetic operations. The resulting interval lies
strictly between $-1.01\cdot10^{-16000}$ and
$-.99\cdot10^{-16000}$. The entry $A_{2,0}$ has
16,010 decimal places. The check needs only this interval,
regardless of how the entries were chosen.

\section{Signs and slopes on first-order contours}
\label{sec:fixedlow}

This section gives 35 brackets, using the first-order
test $I/|h|$. Sections~\ref{sec:low_slopes75} and~\ref{sec:lateslope75}
refine them. Section~\ref{sec:fixedchords75} will add 24 more.
Orient each circuit counterclockwise. Write $Y_j=Q(x_j,-d)$
for $j=p,m$. Put $i=\operatorname{sign}h$,
$t=|h|^{1/m}$ and
\[
 \rho=\mathcal B_+/A^{m-1},\qquad
 \mathcal R(t)=\frac{\rho}{A}\left(\frac At\right)^m
     =\frac{\mathcal B_+}{|h|}.
\]
We use the separately verified bound
$-1.01<10^{16000}\rho<-.99$ for the same rational data.
The sign tables use $I/|h|$. Multiplication by $i$ gives
$I/h$, the integral compared with the normalized return.
The routine \texttt{lowcheck.check(g)} uses the contour
evaluators of \texttt{contours.py} with these data.
It checks the branch inequalities, the order of the probes
and their strict sign margins. In particular,
\[
 .5L_0<t_s<.055<t_{\mathrm{cut},p}<Y_p<.18,\qquad
 .91<Y_m<A .
\]
Here $t_s$ denotes the saddle height in the $t$ variable,
and $t_{\mathrm{cut},p}$ the maximum on the positive-$x$
exterior interval of the cut. The smallest $|h|$ in this
section exceeds $10^{-20608}$ since $m<736$. The checks
in \texttt{lowcheck.py} give a gap in $f=\log t$ of more
than $10^{-8}$ from each critical level bounding the
indicated family. They use the extreme probes of each list.

\paragraph{The cut.}
Write $\omega=P(x)\,dx$ there and set
\[
 N=(P-\nu T')Q-(1-\nu)TQ',\qquad F_{\rm cut}'=N/(Q^2 K).
\]
On the cut $\psi=dC_{\rm cut}$, where
$C_{\rm cut}=F_{\rm cut}+\nu T/(QK)$.
The script computes $F_{\rm cut}$ (called \texttt{F})
by partial fractions, using logarithms of absolute root
distances and simple poles at the roots of $Q$.
Near $x_j$ the cut contact $x=x_{j,h}=x_j+w$ satisfies
\[
 \frac{w}{h/Y_j^m}
   =\frac{1}{(Q(x)/Y_j)^m(K'(x_j)+K_2 w)},\qquad K_2=[x^2]K .
\]
For $|w|\le10^{-60}$ the routine \texttt{close} checks
that the right side has magnitude below two and that
$(t/Y_j)^m<10^{-65}$. Thus the fixed-point map for $w$
takes the interval into itself. This proves existence for each
intermediate height between $0$ and $h$. The checker separates
each enlarged contact box from the two neighboring maxima
on the cut and checks $K'<0$ in the right box and $K'>0$
in the left. Hence for each nonzero height the sign of
$K$ selects one side of $x_j$, and strict concavity on
the cut gives a unique simple root in the box. At zero
height $K'(x_j)\ne0$ gives simplicity directly.
The equation for $w$ gives $\log|w|$ even at the
smallest nonzero height. The routine brackets all other
contacts by strict endpoint signs.

\paragraph{The two low circuits.}
In \texttt{low(t)} one interval encloses $\Phi'(k)$ for
$-t^m\le k\le t^m$. By the mean value theorem it encloses
$(\Phi(h)-\Phi(0))/h$ for both $h=t^m$ and $h=-t^m$, where
\[
 \Phi(k)=\int_{\text{inner arc}}Q^{m-1}\omega
             -\nu[Q^{m-1}T]_{\mathrm{start}}^{\mathrm{end}} .
\]
The arc in this definition runs from the right to the left
contact above the cut, and $\Phi(0)=\mathcal B_+$.
The actual inner arc is reversed on the annular circuit.
Consequently both upper tests $I/|h|$ need the term
$\Phi(0)/h=i\mathcal R(t)$. Add $\mathcal R(t)$ to the first
(central) output of \texttt{low(t)} and subtract it from the
second (annular) output.

For the derivative put $\Delta=q-p$ and
\[
 E_j(z)=(m-1)A_j(z)+zA'_j(z)+\tfrac12 A_{j,2}z^2,\qquad
 D=U E_1(Q)+W E_2(Q)+2(m-1)G\Delta UW .
\]
In ellipse coordinates
$(\sqrt{p}\,U,\sqrt{q}\,W)=\sqrt{1-K}(\cos\theta,\sin\theta)$
write $Y=L_0+(A-L_0)\sin^2\theta$, $Q=Y+(1-Y)K$.
The equation $K=k/Q^m$ has its inner solution in
$|K|\le10^{-60}$ by the checked bound
$(t/(L_0-10^{-60}))^m<10^{-66}$. Both $Q$ and $Q+m(1-Y)K$
exceed $.02$ throughout this box since $L_0>.025$ and $m<736$.
Thus the root is simple and smooth in $k$ even through zero.
The derivative is
\[
 \Phi'(k)=\int_{\rm arc}
 \frac{D\,d\theta}{\sqrt{pq}\,Q(Q+m(1-Y)K)}
 +\left[\frac{N(x)}{Q(x)(Q(x)K'(x)+mK(x)Q'(x))}
    \right]_{\mathrm{start}}^{\mathrm{end}} .
\]
Indeed $d(Q^{m-1}\omega)=-2Q^{m-2}D\,dU\wedge dW$,
the Jacobian in $(K,\theta)$ is $-1/(2\sqrt{pq})$
and $dk/dK=Q^{m-1}(Q+m(1-Y)K)$ at fixed angle.
At each endpoint the contribution is
$(Q^{m-1}P-\nu(Q^{m-1}T)')\,dx/dk$, with the sign
of the end minus the start.
To the enclosure of $\Phi(h)/h$ both tests add
$F_{\rm cut}(x_{p,h})-F_{\rm cut}(x_{m,h})$.

The annular test also adds the integral of $\omega/(Q|K|)$
over the outer arc from right to left and the end minus
start value of $C_{\rm cut}$ there. To see how the cut
contributes, denote the outer contacts by $b_R,b_L$ and
the inner ones by $a_R,a_L$. Including the terms already
in the inner test, the contribution of the two cut segments
to $I/|h|$ is
\[
 C_{\rm cut}(a_R)-C_{\rm cut}(b_R)
   +C_{\rm cut}(b_L)-C_{\rm cut}(a_L).
\]
Each difference uses just one of the two exterior cut intervals,
so the independent constants of integration cancel.

In ordinary polar coordinates put $J=p+\Delta\sin^2\theta$.
On the outer arc
\[
 Q=t\big(J(1-Q)-1\big)^{-\nu},\qquad
 Q'=-\frac{\nu Q(1-Q)J'}{J(1-Q)-1-\nu JQ}
\]
with angular derivatives. For $0<t\le L_0/2$ and
$.99t\le Q\le1.01t$ we have
$.012<.495p L_0\le J(1-Q)-1<13$.
Hence $.99<(J(1-Q)-1)^{-\nu}<1.01$.
Thus the first map has a fixed point in this interval.
The code checks the inclusion with outward rounding and
refines the enclosure by substitution. Positivity of the
last denominator identifies the outer branch.
Each angular integral uses interval ranges on 2048 pieces.

At $t=10^{-28}$ both uncorrected outputs have magnitude
below $10^{30}$, whereas $10^{4500}<-\mathcal R(t)<10^{4600}$.
For $t\ge10^{-16}$ the magnitude of $\mathcal R(t)$ is below
$10^{-4200}$ by monotonicity and the check at $10^{-16}$.
At that probe the corrected upper annular value is between
$-8\cdot10^{15}$ and $-4\cdot10^{15}$. The signs of
$I/|h|$ are
\[
\begin{array}{c|rrrr}
t&10^{-28}&10^{-16}&.05L_0&.5L_0\\ \hline
\text{Upper central}&-&+&+&-\\
\text{Upper annular}&+&-&+&-
\end{array}
\]
In each entry $|I/h|>8000$. The lower signs are opposite
because the cut terms cancel and the uncut centered periods
vanish. For the latter, the terms of $\omega$ other than
$-G\,dK$ change sign under a half-turn, and $dK/(QK)$
is exact along the level.

\paragraph{Direct integrals on the disks.}
For an ordinary arc of height $h$ from $a$ to $b$
closed by one segment on the cut, integration by parts gives
\[
 I=\left[Q^m B_w-h H_w\right]_a^b
     +\int_{\rm arc} Q^{m-2}(UE_2(Q)-WE_1(Q))\,dQ ,
\]
where $B_w=(WA_1-UA_2-\nu T)/Q$ and $H_w=mG/Q+F_{\rm cut}$.
Indeed $-GQ^{m-1}dK=d(-mGh/Q)$ on the level, and the
integral of $\psi$ along the cut goes from $b$ to $a$.

Define $\mathcal U_h(z),\mathcal W_h(z)$ by integrating
the following from $0$ to $z$, with $v_+=\max(v,0)$.
\begin{align*}
 \mathcal U_h'(z)&=z^{m-2}E_2(z)\sqrt{(q(A-z)+h/z^m)_+/\Delta},\\
 \mathcal W_h'(z)&=z^{m-2}E_1(z)\sqrt{(p(z-L_0)-h/z^m)_+/\Delta}.
\end{align*}
The integrands are $O(z^{m/2-2})$ at zero, so $m>2$
ensures convergence. On a level curve the radicals equal $|U|,|W|$.
Write $r$ for the largest $Q$ on the oval. For $h>0$
the arc integrand has continuous primitive
\[
 \operatorname{sign}(U)\big(\mathcal U_h(Q)-\mathcal U_h(r)\big)
 -\operatorname{sign}(W)\mathcal W_h(Q).
\]
Indeed the respective factors vanish when $U$ or $W$
changes sign. On the negative lower disk $W<0$.
Its full period multiplied by $h$ is $2\mathcal U_h(r)$,
since $Q$ increases on the $U>0$ half and
$\mathcal U_h$ vanishes at the smallest admissible $Q$.
The arc omitted by the cut is on $U<0$. In fact for $U\ge0$
we have $-y=eU+c|W|\ge\min(e/\sqrt p,c/\sqrt q)
\sqrt{pU^2+qW^2}>d$. Thus the $dQ$ integral in the formula
for $I$ on the lower major contour is
\[
 2\mathcal U_h(r)+
       [-\mathcal U_h(Q)+\mathcal W_h(Q)]_a^b .
\]
For $|h|=qA^{m+1}\exp(j)/m$ the function \texttt{late(j,i)}
evaluates these formulas divided by $|h|$.
It brackets the radical thresholds and integrates the indicated
differences directly. All quadratures on the disks use Acb
with analytic branch tests on the powers and
radicals~\cite{integration}. The integration tolerances are
accuracy targets. The returned enclosures must be finite,
contain zero in their imaginary parts and yield the stated
strict inequalities.

\paragraph{Subtracting the reference.}
The middle probes have a contact extremely close to $x_m$.
Set $\sigma_p=1$, $\sigma_m=-1$ and
\[
 S_j(x,h)=Q^m B_w(x)+\sigma_j\big(\mathcal U_h(Q)-\mathcal W_h(Q)\big)
                      +(1-\sigma_j)\mathcal U_h(r),
 \qquad Q=Q(x).
\]
Define $\mathcal B_-$ by integrating $Q^{m-1}\omega$ on
the lower arc of $K=0$ from $x_m$ to $x_p$ and subtracting
$\nu[Q^{m-1}T]_{x_m}^{x_p}$. Integrate by parts on this arc
directly, where $dK=0$. The endpoint and $dQ$ terms give
\[
 S_p(x_p,0)-S_m(x_m,0)=\mathcal B_-=-\mathcal B_+ .
\]
Indeed the two endpoint corrections cancel and the weighted
integral on the full ellipse vanishes by the half-turn.
This calculation avoids evaluating $F_{\rm cut}$ at its poles.
For a close contact compute
$D_j=(S_j(x_{j,h},h)-S_j(x_j,0))/|h|$.
The common term in \texttt{middle(t,i)} is
$-iD_m+H_w(x_{m,h})$. For $i=1$ and
$(t/Y_p)^m<10^{-65}$ add
$D_p-H_w(x_{p,h})$. Otherwise the other contact $x$
satisfies $iU(x)>0$. It ends the arc for $i=1$
and starts it for $i=-1$. Add
\[
 \frac{i(Q^m B_w(x)-S_p(x_p,0))+\mathcal U_h(Q)
         -\operatorname{sign}(iW(x))\mathcal W_h(Q)}{|h|}
       -H_w(x),\qquad Q=Q(x).
\]
This subtracts $i(S_p(x_p,0)-S_m(x_m,0))/|h|$ from the
actual test. Thus the lower value $I/|h|$ is the output
of \texttt{middle(t,i)} minus $i\mathcal R(t)$.

In $D_j$ first vary the height at fixed $x_j$, then vary
$x$ at fixed $h$ using the mean value theorem and
\texttt{close}. For the height variation below $Y_j$,
rationalize the difference of the perturbed and unperturbed
radicals above the larger threshold, or above $.98t$
for the radical increased by the perturbation. Below
that point use direct integrals. For $i=-1$ the $W$ radical
stays positive even below $L_0$, since the maximum of
$p(L_0-z)z^m$ there is $t_s^m<|h|$. For $0<z<a=.005$ each
normalized integrand is bounded by $10^5(z/t)^{m/2}/z^2$,
using $\Delta>1$, $q<13$ and $|E_j|\le10^4$ on $[0,1]$.
For each direct integral the error from omitting this part is at most
$10^5(a/.04)^{m/2}/[a(m/2-1)]<10^{-140}$,
also covering the additional probes in
Section~\ref{sec:low_slopes75}.

At the left contact, the $\mathcal U$ terms in $S_m(x_m,k)$
have the form
\[
 -\mathcal U_k(Y_m)+2\mathcal U_k(r(k))
 =\mathcal U_k(Y_m)+2\big(\mathcal U_k(r(k))-\mathcal U_k(Y_m)\big).
\]
Thus the script adds the normalized change up to $Y_j$ with
a plus sign for both $D_j$. For $D_m$ it also adds twice the
change of the integral from $Y_m$ to $r(k)$ divided by $|h|$.
Differentiate this integral in $k$. The endpoint
integrand vanishes and the derivative has an integrable
inverse square root. For each intermediate $k$,
we have $|k|/Y_m^m\le(.72/Y_m)^m<10^{-65}$. Since
$Y_m<A-10^{-61}$, the radicand numerator $q(A-z)+k/z^m$
has opposite signs at $A-10^{-61}$ and $A+10^{-61}$
and is strictly decreasing above $Y_m$. Hence
$|r(k)-A|<10^{-61}$. For $Y_m\le z<r(k)$ the mean value
theorem gives
\[
 q(A-z)+k/z^m=(r(k)-z)(q+mk/\zeta^{m+1}),\qquad z<\zeta<r(k).
\]
The last factor differs from $q$ by at most
$m\,10^{-65}/Y_m<10^{-61}$. Substitute
$z=r-(r-Y_m)v^2$ in the derivative integral. Replacing
that factor by $q$ and using the mean value theorem
in $k$ encloses this doubled, normalized change, up to error
$10^{-50}$, by
\[
  2i\sqrt{\frac{r-Y_m}{q\Delta}}
       \int_0^1\frac{E_2(z)}{z^2}\,dv,\qquad |r-A|\le10^{-61}.
\]
Since $q>12$, the inverse square root changes by less than
$10^{-61}$, with remaining multiplier bounded by
$2\cdot10^4/Y_m^2$. The routine checks these estimates.

\paragraph{Sign counts.}
For both signs of $h$ the lower middle signs at
$t=.055,.18,.72$ are $-,+,-$, with $|I/h|>10^{-4}$.
The lower central signs
at $j=-32,-22,-9,-3,3$ alternate starting positive.
The lower major signs at $j=-32,-22,-9,-4,-2,-1.292$
also alternate starting positive. At the last two values
the upper major contour is a full oval with signs $-,+$,
obtained by reversing the signs of the full lower period
under the half-turn. Every late test satisfies
$|I/h|>10^{-16}$.

Omitting $10^{-16}$ from the central list gives ten
changes on each clipped central family through $j=3$.
There are three changes on each annular family, eight
on the lower major family and one on the upper major
family, for a total of $35$ changes before the probes
near the central tangency.

\subsection{Eighteen brackets below the 0.72 probe}
\label{sec:low_slopes75}

To prove simplicity we narrow the sign brackets. Write
$F=\log t=\nu\log|h|$, $P_i=I(h)/|h|$ on the indicated contour.
There are two useful slope tests. At low heights we enclose
$\partial_F P_i$. At middle heights we enclose $I'(h)$
and use
\[
 \partial_F(I/h)=m\big(I'(h)-I/h\big).
\]
Indeed, if the actual normalized displacement differs from
$I/h=iP_i$ by at most $\delta$ in value and in $F$ derivative,
then at any zero of the displacement its absolute derivative
exceeds $m\beta-(m+1)\delta$ whenever $|I'(h)|>\beta$.
The direct test $|\partial_F P_i|>\beta$ gives
$\beta-\delta$ throughout the bracket.

In the first table the endpoints are in $t$. In the second
they are $t=v\pm10^{-11}$. In both tables $s_R$ is the sign
of $P_i$ at the right endpoint, and $-s_R$ its sign at the left.
\[
\begin{array}{l|rr|c}
\text{Low contour}&t_{\rm left}&t_{\rm right}&s_R\\ \hline
\text{Upper central}&1.544\cdot10^{-22}&1.546\cdot10^{-22}&+\\
                    &.0022&.0029&-\\
\text{Upper annular}&1.469\cdot10^{-22}&1.472\cdot10^{-22}&-\\
                    &5\cdot10^{-6}&10^{-5}&+\\
                    &.0022&.0029&-
\end{array}
\]
\[
\begin{array}{l|r|c}
\text{Middle contour}&v&s_R\\ \hline
\text{Lower central}&.040099780596&-\\
                    &.113918311721&+\\
                    &.642262595813&-\\
\text{Lower major}&.114283626142&+\\
                  &.634596314226&-
\end{array}
\]
The routine \texttt{low\_slope.check} verifies strict inclusion
in the original brackets and, in the first table, $|P_i|>1$
at the ends and $s_R\partial_F P_i>1000$ throughout.
In the second table it verifies $|P_i|>10^{-14}$ at the ends
and $s_R i I'(h)>10^{-5}$ throughout. The opposite side of each
central or annular circuit has the opposite test and slope.
This gives $2\cdot5+2\cdot3+2=18$ brackets.

\paragraph{Low heights.}
Write $\mathcal A(k)$ for the angular integral in $\Phi'(k)$
and $\mathcal E_j(k)$ for the endpoint expression there
at $x_{j,k}$. Thus
$\Phi'(k)=\mathcal A(k)+\mathcal E_m(k)-\mathcal E_p(k)$.
Differentiating the cut primitive gives
$h\,dF_{\rm cut}(x_{j,h})/dh=\mathcal E_j(h)$. Hence the derivative
of the part common to the two upper tests is
\begin{align*}
 &\partial_F\big(\Phi(h)/h+F_{\rm cut}(x_{p,h})-F_{\rm cut}(x_{m,h})\big)\\
 &\qquad=m\big(\mathcal A(h)-\Phi(h)/h\big)\\
 &\qquad=m\big(-i\mathcal R(t)+\mathcal E_p(k)-\mathcal E_m(k)
                 +\mathcal A(h)-\mathcal A(k)\big)
\end{align*}
for some $k$ between $0$ and $h$, by the mean value theorem.
The contact boxes from \texttt{close} cover all such $k$.

We use $|\mathcal A(h)-\mathcal A(k)|<10^{-35}$.
In the ellipse coordinates, throughout $|K|\le10^{-60}$
both $Q$ and $Q+m(1-Y)K$ exceed $.02$. The magnitudes of
$U,W$ and their partial derivatives in $K$ at fixed angle
are at most two. The coefficient sums of the quadratics
$E_j$ in absolute value are below $10^4$, and $|G|<6$.
These bounds in the displayed formula for $D$ give
$|D|,|\partial_K D|<10^7$. By the quotient rule the
angular integrand and its $K$ derivative are bounded by
$10^{18}$. On the common angle interval of length at most
$2\pi$, the two values of $K$ differ by at most $2\cdot10^{-60}$.
At each end the angular shift costs at most
$8\cdot10^{-60}$ in length since
$|d\theta/dx|=\sqrt{pq}\,d/(1-K)<4$ near the contacts.

The additional term $B_{\rm out}$ for the upper annular
test is $-\int_{\rm outer}\mu$ plus the end minus start
value of the cut primitive $C_{\rm cut}$.
With $\omega=B\,dU+C\,dW$, put $S=\partial_U C-\partial_W B$.
The moving endpoints contribute $-[T/(QK)]_a^b$
to $\partial_F B_{\rm out}$ since $\psi-\mu=-T\,df/(QK)$.
Here $a,b$ are the right and left contacts of the outer arc.
In ordinary polar coordinates the Jacobian in $(Q,\theta)$
is $-1/2$, and $\partial_F Q=QK/(K+\nu JQ)$
at fixed angle. Differentiating the arc integral using $d\mu$
and $t/Q=|K|^\nu$ now gives
\[
 t\partial_F B_{\rm out}=
 \int_{\theta_a}^{\theta_b}
 \frac{t\big(S+2(pUC-qWB)/K\big)+2|K|^\nu(UC-WB)}
      {2(K+\nu JQ)}\,d\theta
 -\left[|K|^\nu T/K\right]_a^b .
\]
The routine \texttt{ring\_slope} takes interval hulls of the
two contact enclosures at the ends of the bracket, valid by
monotonicity on each cut branch. It encloses this integral
over the whole bracket on 4096 angular subintervals, using
the same substitution for $Q$ as in \texttt{low}.

\paragraph{Disk contours.}
For an arc from $a$ to $b$ the cut primitive gives
\[
 I(h)=\int_{\rm arc} Q^{m-1}\omega
       -\nu[Q^{m-1}T]_a^b-h[F_{\rm cut}]_a^b .
\]
Vary the arc smoothly in $h$, keeping its endpoints on the
cut. This is possible since the level is regular and the
contacts are transverse. The variation vector $V_h$ satisfies
$d(Q^m K)(V_h)=1$. At each contact the coefficient of $dx/dh$
in the derivative of $I$ vanishes since
\[
 Q^{m-1}P-\nu(Q^{m-1}T)'=Q^{m-2}N=h F_{\rm cut}' .
\]
Thus, by differentiation of the line integral,
\[
 I'(h)=\int_{\rm arc} d(Q^{m-1}\omega)(V_h,\cdot)-[F_{\rm cut}]_a^b .
\]
Since $d(Q^mK)\wedge dQ=-4\Delta UW Q^m\,dU\wedge dW$,
the formula for $d(Q^{m-1}\omega)$ above gives, off the axes,
\[
 d(Q^{m-1}\omega)(V_h,\cdot)
   =\frac{D}{2\Delta UW Q^2}\,dQ
   =\left(\frac{E_2(Q)/U+E_1(Q)/W}{2\Delta}+(m-1)G\right)
      \frac{dQ}{Q^2}
\]
on vectors tangent to the level. Integrating the $G$ term yields
\begin{equation}\label{eq:diskprime75}
 I'(h)=\left[G/Q-H_w\right]_a^b+
   \int_{\rm arc}
   \frac{E_2(z)/U+E_1(z)/W}{2\Delta z^2}\,dz,\qquad z=Q .
\end{equation}
The bracket is absent on a full oval. The variation formula
is smooth through the axes. In $z$ the simple zeros of
$U^2$ or $W^2$ give integrable inverse square roots.

Define $J_U(u,v)$ as the integral of
$E_2(z)/(2\Delta z^2|U|)$ from $u$ to $v$, and $J_W$
likewise with $E_1,|W|$. Write $\ell,r$ for the extreme
values of $Q$ and $Y=Q(x_{m,h})$, $Z=Q(x)$ for the two
contacts. The code checks $\ell<Z<Y<r$ and the signs
of $U,W$ at the contacts. For $i=1$ the arc goes from
$x_{m,h}$ to $x$. By the central primitive above, the
integral in \eqref{eq:diskprime75} is
\[
 -2J_U(Y,r)-J_U(Z,Y)+J_W(\ell,Y)
             +\operatorname{sign}(W(x))J_W(\ell,Z).
\]
For $i=-1$ the arc goes from $x$ to $x_{m,h}$.
Both contacts have $U,W<0$. The lower major formula gives
\[
 J_U(\ell,Y)+J_U(\ell,Z)+2J_U(Y,r)-J_W(Z,Y).
\]
The smaller turn solves $p(z-L_0)z^m=|h|$ for $i=1$
or $q(A-z)z^m=|h|$ for $i=-1$ on the increasing branch.
For this turn and the contacts away from $K=0$ the routine
takes hulls of the root boxes at the ends of the bracket.
It checks $|r-A|<10^{-61}$ by opposite signs at the ends
of that box uniformly in $t$. On $[Z,Y]$ it uses an affine
substitution. The integrals reaching a turn use the
regularization \eqref{eq:rad75} below.

\subsection{Seventeen brackets above the 0.72 probe}
\label{sec:lateslope75}

We refine the remaining brackets of Section~\ref{sec:fixedlow}
using the coordinate $j=\log(m|h|/(qA^{m+1}))$. Each
refined interval has radius $10^{-17}$ in $j$.
The table gives its exact midpoint.
\[
\begin{array}{r|r|r}
\text{Central (both sides)}&\text{Lower major}&\text{Upper full}\\ \hline
-70.75121607108002293&-75.70627064038781675&-1.29522955479054395\\
-26.85428891877860788&-29.93241527904676026&\\
-11.30374217221328449&-13.28538683087913432&\\
 -4.39018633382740870& -5.88916958413717102&\\
  2.37358024111391233& -2.51829202018896993&\\
                     & -1.29645157246499150&
\end{array}
\]
For the lower central and lower major tests, the signs of
$I/|h|$ at the right endpoints alternate down each column,
starting positive. The upper central signs are the opposite
of the lower central signs. The upper full test is positive
at the right endpoint. In all cases the left endpoint has
the opposite sign.

The routine \texttt{late\_slope.check} verifies strict inclusion
in the original brackets, the indicated signs, magnitudes
above $10^{-32}$ at both ends and
\[
                       |I'(h)|>4\cdot10^{-15}
\]
throughout each interval. For the first two columns it
evaluates $I/|h|$ and $I'(h)$ on the lower central and
lower major contours. The upper central test and derivative
have the opposite signs. For the last column the full oval
around the lower maximum crosses the cut. Integrating around
this entire oval gives an auxiliary period. The half-turn of
Section~\ref{sec:contours75} takes this oval to the full upper
oval and reverses the signs of both $I/|h|$ and $I'(h)$.
This gives $2\cdot5+6+1=17$ brackets.

Each turning point $r$ in $Q$ with $U=0$ solves
$q(r-A)r^m=h$. The function on the left is strictly monotone
on each side of $mA/(m+1)$. Each cut contact is also monotone
in $j$ on its own branch by strict concavity of $f$ there.
The routine bisects at the ends of the $j$ interval and takes
the interval hull of each pair of enclosures. These hulls
and the hull for $|h|/A^m$ therefore enclose all the
parameters in the integral \eqref{eq:diskprime75}.

Off the turning points, the routine maps each interval of
integration affinely to $[0,1]$. To integrate up to a simple
radical zero $r$, write the radicand as
\[
 R(z)=D(z)-D(r)(r/z)^m,\qquad
 D(z)=q(A-z)\quad\text{or}\quad p(z-L_0).
\]
For the other endpoint $b$ put $k=b-r$, $z=r+kv^2$,
$w=kv^2/r$, and define
\[
 S(v)=D'k+D(r)\frac{k}{r}\frac{1-(1+w)^{-m}}{w}.
\]
Then $R(z)=v^2 S(v)$, and the derivative quadrature
\texttt{rad} uses
\begin{equation}\label{eq:rad75}
 \int_{\min(r,b)}^{\max(r,b)}
    \frac{E(z)\,dz}{2z^2\sqrt{\Delta R(z)}}
 = \frac{|k|}{\sqrt\Delta}\int_0^1
    \frac{E(z)\,dv}{z^2\sqrt{S(v)}} .
\end{equation}
Here $E$ is $E_2$ for the $U$ radical and $E_1$ for $W$.
The sign from differentiation and the direction of integration
are applied separately. For the value quadrature replace
$1/\sqrt{S(v)}$ on the right by
$2v^2 z^m\sqrt{S(v)}/|h|$. If both endpoints are turning
points, split at their midpoint first. For $|w|<.001$ the
quotient in $S$ is evaluated as
$m\,{}_2F_1(1,m+1;2;-w)$, by the binomial series.
This expression includes the removable value $m$ at zero.
Acb checks the branches of the other powers and square roots.
For the derivative, both endpoints and all intervening
heights are covered by one evaluation with interval parameters.

Applying the slope test of Section~\ref{sec:low_slopes75}
with $\beta=4\cdot10^{-15}$ gives the lower bound
$4m\cdot10^{-15}-(m+1)\delta$ for the absolute derivative
of the actual normalized displacement in $\log t$ at any
zero in these intervals.

\section{Short chords near the central tangency}
\label{sec:fixedchords75}
We describe the checks in \texttt{chords.py} for the upper test
$C(s)=I_+(h)/h$ at $s=-v^2<0$. In functions of a single
abscissa $x$ below, all the data are restricted to $y=-d$.
Write $f_w=\log Q+\nu\log K$ on the central cut interval.
Let $\xi=x_\tau$ maximize $f_w$, and put $Q_c=Q(\xi)$, $K_c=K(\xi)$.
For real $v>0$ let $a<\xi<b$ solve
\[
             f_w(x)-f_w(\xi)+v^2=0 .
\]
The tangency and both endpoint computations use Newton
approximations followed by strict opposite interval signs at
the ends of each proposed root box. For $\xi$ the polynomial
is $Q'K+\nu QK'$. The strict concavity of $f_w$ gives
uniqueness on each indicated branch.

The full central period is zero, so the upper test is the
negative of the short lower test. On the cut write
$\omega=P(x)\,dx$. The checker verifies $U>0$ and $W<0$
at both ends and $Q(b)<Q(a)$. On the lower arc the variable
$z=Q$ decreases with $U$ since
$Q_U=-2\nu(q-p)UQ/(K+\nu qQ)$. More explicitly, between
the endpoint values put
\[
 k(z)=K_c e^{-mv^2}(Q_c/z)^m,\quad
 u(z)=\sqrt{\frac{q(A-z)+k(z)}{q-p}},\qquad
 w(z)=-\sqrt{\frac{p(z-L_0)-k(z)}{q-p}}.
\]
The first radicand is decreasing and the second increasing,
so both are positive throughout. The arc joins the endpoints
on the lower $W$ graph over $U$. By strict convexity of the
enclosed disk, the intervening graph lies below its chord.
This means $L<0$ there since $L=-eU+cW+d$ and $c>0$.
Integrating the cut from $a$ to $b$ and reversing the arc gives
\[
\begin{split}
 C(-v^2)={}&
  \int_a^b \frac{P(x)-T(x)f_w'(x)}{Q(x)K(x)}\,dx\\
 &+\int_{Q(b)}^{Q(a)}
   \frac{A_1(z)w'(z)-A_2(z)u'(z)
       -z(A_{1,2}w(z)-A_{2,2}u(z))/2-Gk'(z)}{z\,k(z)}\,dz .
\end{split}
\]
The function \texttt{chord} uses Acb quadrature with branch
tests for the powers and radicals.

\subsection*{A bound for higher coefficients}
Set $R=.003$. For $|x-\xi|\le 2R$ the function \texttt{circle}
checks $\operatorname{Re}Q(x)>0$, $\operatorname{Re}K(x)>0$
and $\operatorname{Re}(-f_w''(x)/2)>1$ by enclosing the disk
in a complex rectangle. The removable quotient
\[
            b_0(x)=\frac{f_w(\xi)-f_w(x)}{(x-\xi)^2}
\]
has real part greater than 1 on the same disk. Indeed it
is the average of $-f_w''(\xi+t(x-\xi))/2$ against
$2(1-t)\,dt$ on $[0,1]$. For $|v|\le R$ the equation
$(x-\xi)\sqrt{b_0(x)}=v$ has exactly one root there
counting multiplicities, by Rouch\'e's theorem on the circle
of radius $2R$. This root $x(v)$ is analytic and satisfies
$|x(v)-\xi|\le |v|$. The continued endpoints are
$a=x(-v), b=x(v)$.

Take straight segments between the complex endpoints of
each integral. The first segment lies in
$|x-\xi|\le R$ and the second in $|z-Q_c|\le R_Q$,
where $R_Q=(|Q'(\xi)|+|[x^2]Q|R)R$.
The script encloses each integrand on the respective disk
for $|v|\le R$, using the analytic branch tests. The finite
enclosures prove analyticity there. The two absolute bounds
multiplied by $2R,2R_Q$ respectively have sum below 1.
Thus $C(-v^2)$ extends to an odd analytic function of $v$
with $|C(-v^2)|<1$ on the disk.

Write $C(-v^2)=\sum_{k\ge1} c_{2k+1}v^{2k+1}$ for $v>0$
in this disk. Replacing $v$ by $-v$ in the continuation
interchanges the two endpoints and reverses both integrals.
The linear term vanishes by tangency. Cauchy's inequality
gives $|c_{2k+1}|\le R^{-2k-1}$.

\subsection{The short-chord signs}
Let $a_*$ be the rational \texttt{ordinary\_scale} from
the input, with $2.7\cdot10^{-22}<a_*<2.8\cdot10^{-22}$.
Write $v$ for the positive square root of the level drop
$f_\tau-f$. The list in decreasing order starts with
\[
            .0021,\quad .0018,\quad .0015,\quad .00125,\quad .0005
\]
and continues with $a_*$ times each of
\[
                  4,\quad 1.9,\quad 1,\quad .6,\quad .3,\quad .1,\quad .02 .
\]
All these levels follow the central probe $j=3$ and have
$v^2>10^{-50}$. Direct integration in \texttt{chords.py}
shows that the upper signs start positive and alternate
with magnitude above $10^{-420}$. The upper sign at $j=3$
is negative. This adds twelve brackets on each side.
For the last seven probes, \texttt{check.py} also checks
these signs from the series for $C(-v^2)$ through degree
25 with error $2(v/R)^{27}$.

\subsection{Computing the coefficients of the short chord}
For clarity we give the series algorithm in
\texttt{periods.jets}. Set $w^2=1-\exp(-v^2)$ with $w$
of the same sign as $v$. The exponentiated cut equation
is $w^2=1-(Q(x)/Q_c)(K(x)/K_c)^\nu$. Its constant
and linear terms at $\xi$ vanish exactly. Revert the
signed square root by ordinary Taylor arithmetic at $\xi$,
obtaining $x=\xi+J_*(w)$ with $J_*(0)=0$. The opposite
endpoint is obtained at $-w$. Integrate the cut
differential formally from $\xi$ to $\xi+J_*(w)$.
The part of the arc from $U_c$ to $U_c+cJ_*(w)$ is
parametrized by $U=U_c+rcJ_*(w)$, $0\le r\le1$.
At that $U$ solve
\[
 K=1+(q-p)U^2-q+qQ,\quad
 Q=Q_c(1-w^2)(K_c/K)^\nu,\quad W=-\sqrt{1-Q-U^2}.
\]
Formal Newton iteration from $Q_c(1-w^2)$ doubles the
order of agreement from at least one at each step.
The code sets the known zero coefficients of the residual
to zero before division. Five steps suffice.
Using $Q_U$ above, integrate $\omega/(QK)$ on this part.
The coefficient of $w^j$ of the integrand including
$dU=cJ_*(w)\,dr$ has degree at most $j-1$ in $r$, by
analytic expansion in $rJ_*(w)$ and $w^2$.
Thirteen Gauss--Legendre nodes are therefore exact
through degree 25. Subtract the arc from the cut,
double the odd part, and substitute the series for $w$.
The linear term vanishes since the two paths agree
to first order at contact and the cut derivative of
$f$ there is zero. This gives $c_3,c_5,\ldots,c_{25}$
with interval enclosures.

\subsection*{Nonvanishing derivatives on the 24 chord intervals}
\label{sec:chord-slopes}
Write $G_c(v)=C(-v^2)$ for the upper test. The lower test
is $-G_c(v)$. We narrow each of the twelve intervals in
decreasing $v$ and verify opposite endpoint signs and a
strict slope bound on every narrowed interval. In all twelve,
the endpoint magnitudes exceed $10^{-394}$ and
\[
                 |C'(-v^2)|=\frac{|G_c'(v)|}{2v}>10^{-345}.
\]
Thus the slope bound uses the same logarithmic level variable as
the finite-perturbation estimate.

For the first five intervals the endpoints are
$(n\pm1)10^{-100}$ for the integers in \texttt{centers}
in \texttt{chord\_slope.py}. Their midpoints are approximately
$.091226$, $.001997$, $.001734$, $.001414$ and $.001000$.
The script checks strict containment in the original intervals,
including the one starting at $j=3$. It verifies the required
endpoint geometry at $v=.095$. This covers all twelve narrowed
intervals. Indeed the cut intervals are nested by strict
concavity of $f_w$, so the linear functions $U,W$ retain
their signs on all shorter chords. Since $U$ increases with
$x$ on the cut, the formula for $Q_U$ along the oval gives
$Q(b)<Q(a)$. The script evaluates both integrals for $G_c$
at the endpoints of the first five narrowed intervals.
Opposite signs with magnitudes above $10^{-165}$ give an
absolute secant slope above $10^{-65}$.

We bound $|G_c''|$ by $2\cdot10^{22}$ on all five narrow intervals.
For the last four, each disk of radius $10^{-10}$ about a point
of the interval lies in $|v|<R$. For the first we verify
$|G_c|<100$ on the complex disk $|v-v_0|\le r_v=2\cdot10^{-10}$
about its midpoint. At each of the two real cut roots $z$
at $v_0$, the routine \texttt{wide} verifies for $r_x=10^{-8}$
\[
  |f_w'(z)|r_x >
  \tfrac12 r_x^2\sup_{|x-z|\le r_x}|f_w''(x)|
                      +2v_0 r_v+r_v^2.
\]
Both logarithms are holomorphic there. Rouch\'e's theorem
with the linear comparison function $f_w'(z)(x-z)$ gives a
unique simple root in each disk for every such $v$.
The continued endpoints are therefore holomorphic. Their
real values have $U>0$, $W<0$ and $Q(a)>Q(b)$ throughout.
The checker parametrizes each of the two straight integration
segments by $[0,1]$. On each of 256 equal subintervals it
verifies analyticity of the branches and bounds the modulus
of the integrand, including the segment differential, by $50$.
This proves the asserted bound of $100$. Now Cauchy's estimate
on radius $10^{-10}$ gives the stated second-derivative bound.
By the mean value theorem the derivative differs from the
secant slope by at most $4\cdot10^{-78}$ anywhere in an interval.

In order of increasing energy, the upper test ends the
first narrowed bracket positive and alternates its right-end
sign over all twelve brackets. Here the higher-energy
endpoint has the smaller $v$. These signs are checked in
\texttt{chord\_slope.py}.

For the last seven intervals put $\lambda=v/a_*$. The endpoints
in $\lambda$ are $n/10^5,(n+1)/10^5$, in order
\[
           n=523276,\ 238370,\ 134627,\ 77963,\ 42142,\ 18883,\ 5048.
\]
All lie in $.05<\lambda<6$. Write
$d_k=10^{386}a_*^k c_k$ for odd $k\ge3$. The two normalized
functions
\[
 \frac{10^{386}G_c(a_*\lambda)}{\lambda^3},
 \qquad
 \frac{10^{386}a_*G_c'(a_*\lambda)}{\lambda^2}
\]
have respective series with terms $d_k\lambda^{k-3}$ and
$k d_k\lambda^{k-3}$. In both cases the absolute tail after
$k=17$ is bounded by
\[
 \sum_{k=19,21,23,25} k|d_k|\,6^{k-3}
                +54\cdot10^{386}(6a_*/R)^{27}<10^{-17}.
\]
Indeed $6a_*/R<1/10$, so the Cauchy bounds for the terms from
$k=27$ onwards decrease by a factor less than $1/2$ at each step.

The script encloses the first eight $d_k$ by rounding
outwards to multiples of $10^{-10}$. With the displayed tail
included, the first normalized function has opposite signs
and magnitude above $10^{-4}$ at the two endpoints of each
narrowed interval. The second has magnitude above $1$
throughout each interval. Undoing the normalizations gives the
claimed bounds since $a_*<3\cdot10^{-22}$.

\section{How the cap determines the fractional powers}
\label{sec:cap}
Keep the conics centered and put $s=f-f_\tau$ on central ovals.
For $s<0$ near zero the upper contour integral is
\[
 C(s)=I_+(h)/h=\sum_{p\ge1}c_{2p+1}(-s)^{p+1/2}.
\]
It is the negative of the integral of $\psi$ around the lower cap.
For $s>0$ the full oval stays above the cut. Define
\[
 B(s)=\left.\partial_\epsilon\right|_0
     \oint_{f_\epsilon=f_\tau+s}
       \big(\psi+\epsilon b\,dx/(QK)\big).
\]

\begin{lemma}[Cap identity]\label{lem:cap}
There is a function $\mathcal D$ real analytic at zero such that,
for small $s>0$,
\begin{equation}\label{frac}
 B(s)=\mathcal D(s)+\pi\sum_{p\ge1}(-1)^p(p+1/2)c_{2p+1}s^{p-1/2}.
\end{equation}
\end{lemma}

\begin{proof}
Near contact use coordinates $\zeta,s$ with
$\zeta=\operatorname{sign}(x-x_\tau)\sqrt{f_\tau-f(x,-d)}$.
The maximum on the cut is nondegenerate, so $\zeta$ is analytic
with positive derivative. Also $f_y>0$ at contact by concavity
and $f(0,0)>f_\tau$. Thus the coordinates preserve orientation
and $L=(s+\zeta^2)\Lambda(\zeta,s)$ with $\Lambda$ analytic and
positive. Write $d\psi=F(\zeta,s)\,d\zeta\wedge ds$. For $s<0$,
Stokes' theorem gives
\[
 C(s)=-\int_{-\sqrt{-s}}^{\sqrt{-s}}\int_s^{-\zeta^2}
              F(\zeta,v)\,dv\,d\zeta,
 \qquad C'(s)=\int_{-\sqrt{-s}}^{\sqrt{-s}}F(\zeta,s)\,d\zeta .
\]
If $F_e$ is the even part in $\zeta$, write
$\int_0^\zeta F_e(t,s)\,dt=\zeta\,\mathcal A(\zeta^2,s)$ with
$\mathcal A$ analytic. Then $C'(s)=2\sqrt{-s}\,\mathcal A(-s,s)$.

For $s>0$ the oval moves to first order by $-V\log L$,
up to a tangent vector, where $df(V)=1$. Differentiation of
the integral on the closed oval gives the motion term
$-\oint\log L\,\iota_V d\psi$. The explicit $b\,dx/(QK)$ term
integrates to zero by the half-turn. On the lower arc take
$V=\partial_s$ and note that $\zeta$ increases. For fixed
small $a>0$, the contribution from $\log\Lambda$ on
$|\zeta|\le a$ is analytic in $s$ at zero. The rest of the
oval stays away from $L=0$ and has analytic moving endpoints.
Thus up to analytic terms $B(s)$ equals
$\int_{-a}^a \log(\zeta^2+s) F_e(\zeta,s)\,d\zeta$.
Integration by parts gives an analytic boundary term and
\[
 -2\int_{-a}^a\frac{\zeta^2\mathcal A(\zeta^2,s)}
                         {\zeta^2+s}\,d\zeta .
\]
Subtracting the numerator's value at $\zeta^2=-s$ gives
an analytic divided difference. The remaining integral is
\[
 2s\,\mathcal A(-s,s)\int_{-a}^a\frac{d\zeta}{\zeta^2+s}
   =\big(2\pi\sqrt{s}-4\sqrt{s}\arctan(\sqrt{s}/a)\big)
       \mathcal A(-s,s).
\]
The arctangent term is analytic in $s$. Expanding
$2\mathcal A(-s,s)$ using $C'(s)/\sqrt{-s}$ on the negative
side gives \eqref{frac} on the positive side.
\end{proof}

\section{The normalized return on full ovals}
\label{sec:ordinary75}
On a regular compact band of full central ovals with $s>0$,
the change in the starred energy $f_\epsilon^*$ divided by
$\sigma\epsilon$ tends to
\begin{equation}\label{mix}
            M(s)=B(s)+\sum_{j=1}^6 y_j F_j(s)+\gamma H(s).
\end{equation}
The $F_j$ are the derivatives of the uncut full period
$\oint\omega/(QK)$ using the six controls in
\texttt{regular.py}. Section~\ref{sec:controls}
gives them explicitly. The function $H$ is the second order
coefficient in $\sigma$ of the uncut displacement.
All seven functions are analytic across tangency because
their calculation uses full ovals with the cut omitted.
Treat $\sigma,\epsilon$ as independent for this expansion.
There is no pure $\epsilon$ term of any order since the
starred energy is conserved at $\sigma=0$. To second
order the displacement is
\[
 \sigma\epsilon\Big(B+\sum_{j=1}^6 y_j F_j\Big)+\sigma^2 H .
\]
To see this, expand the analytic return at $\sigma=0$,
keeping all starred data and $\epsilon$ fixed at first.
The linear coefficient there is the integral of the numerator of
$\Theta$ in \eqref{id} divided by $QK^*$ on the integrable oval.
At $\epsilon=0$ this coefficient is identically zero.
Differentiating it in $\epsilon$ at zero gives
$B+\sum_{j=1}^6 y_j F_j$. In particular a first-order change of
section or level label has no effect. Substitution of
$\sigma=\epsilon\gamma$ gives the remaining term.
Lemma~\ref{lem:mixbound75} below quantifies this expansion.

\subsection*{Full periods and the analytic part of the cut term}

Row $j$ of the table computed by \texttt{periods.columns} encloses
\begin{equation}\label{eq:columns}
 [s^j]\,\frac{1}{2\pi}\big(F_1(s),\ldots,F_6(s),H(s),\mathcal D(s)\big).
\end{equation}
Here $[s^j]$ extracts a Taylor coefficient at zero. The last column
uses only the analytic part of $B$. The other powers of $s$
come from Lemma~\ref{lem:cap}.

Put $\nu=1/m$, $U=\sqrt z\cos\theta$, $W=\sqrt z\sin\theta$,
$x=cU+eW$, $y=cW-eU$, and
\[
 J=p\cos^2\theta+q\sin^2\theta,\qquad Q=1-z,\qquad K=1-Jz.
\]
Use $f=\log Q+\nu\log K$ on the central ovals and solve this
equation for $z=z(f,\theta)$. Subscripts $f,\theta$ mean
differentiation holding the other coordinate fixed. Write
$\mu=n\,d\theta+u\,df$, and let angle brackets denote the angular
mean. We have $\langle n\rangle=0$ by the full-oval identity.
For a periodic function $g$ of zero mean, let $\mathfrak p g$
be its periodic primitive in $\theta$ with zero mean. Put
$u_*=u-\mathfrak p n_f$.

The first four columns are the means of
\[
 z/Q,\qquad z/(QK),\qquad z^2/(QK),\qquad UW_\theta/(QK).
\]
For the next two use respectively $(P,\eta)=(U,dW)$ and $(W,-dU)$.
Write $\eta/(QK)=n_1\,d\theta+u_1\,df$. Each column is
\[
 \left\langle -(n_1+\nu\partial_f n_1)P/K
                      -\nu u_1\partial_\theta(P/K)\right\rangle .
\]
In fact the replacement $K\mapsto K+\lambda P$ moves the old
level coordinate by $-\lambda\nu P/K$ to first order.
The direct variation of the denominator gives $-n_1P/K$.

For the seventh column we have
\[
   \mu=d(\mathfrak p n)+u_*\,df,\qquad
   H=\oint u_*\,\mu=2\pi\langle n\,u_*\rangle .
\]
This is the second step of Fran\c{c}oise's algorithm~\cite{francoise}
on the regular annulus. To check the sign directly, at $\epsilon=0$
write the equation as $df/d\theta=\sigma n/(1-\sigma u)$.
The first variation of $f$ is $\mathfrak p n$ plus a constant.
Thus $H/(2\pi)=\langle n\,u+n_f\,\mathfrak p n\rangle$ since
$\langle n_f\rangle=0$. Integration by parts gives the stated formula.

To obtain the last column, first compute $B$ for $s>0$.
With $\ell=L_\theta/L$ we have
\begin{equation}\label{eq:finiteb}
 \frac{B(s)}{2\pi}=\langle -\ell(u_*-\tau)\rangle .
\end{equation}
Here $f=f_\tau+s$ and $\tau=T/(QK)$. The moving oval changes
$f$ by $-\epsilon\log L$ to first order. Differentiating the
integral of $\psi=n\,d\theta+(u-\tau)\,df$
gives the mean of $-n_f\log L-(u-\tau)\ell$, which yields
\eqref{eq:finiteb} by parts. The integral from $b(x)\,dx/(QK)$
vanishes by the half-turn.

Let $A_\pm(s)$ be the means in \eqref{eq:finiteb} taken at
$\operatorname{Im}\theta=\pm0.19$. We claim that
\begin{equation}\label{eq:shifted}
 \frac{\mathcal D(s)}{2\pi}=\frac{A_+(s)+A_-(s)}{2},
 \qquad A_-(s)=\overline{A_+(\overline{s})}.
\end{equation}
This average is holomorphic in $s$ and each of its Taylor
coefficients is the real part of the corresponding coefficient
of $A_+(s)$.

The bounds below show that $n,u,\tau$ extend holomorphically
to $|\operatorname{Im}\theta|\le0.30$, $|s|\le10^{-5}$.
The identity $\langle n_f\rangle=0$ continues to complex $s$.
Consequently $\mathfrak p n_f$ extends periodically in $\theta$,
with its zero mean preserved under horizontal contour shifts.
The first seven column means are unchanged by these shifts.
The bounds also show that $L$ has exactly two zeros per period
in this strip, both in $|\operatorname{Im}\theta|<0.08$,
counting multiplicity. Thus $A_\pm$ are holomorphic, and
conjugation gives the second identity in \eqref{eq:shifted}.

At $s=0$ the two zeros coincide at contact. For small real
$s>0$ they have contact coordinates $\zeta=\pm i\sqrt{s}$.
On the line $d\theta/dx=d/(x^2+d^2)>0$ near contact.
The two angles $\theta_\pm(s)$ are therefore conjugate
and interchanged by negating $\sqrt{s}$ in their convergent
series. At either simple zero of $L$, the residue of $\ell$
is one. Shifting the real contour upward gives
\[
 \frac{B(s)}{2\pi}
   = A_+(s)-i(u_*-\tau)(\theta_+(s),f_\tau+s).
\]
The real part of the residue term is odd in $\sqrt{s}$ by
conjugation. Taking the even powers of $\sqrt{s}$ and
using \eqref{frac} proves the first identity in \eqref{eq:shifted}.

\subsection*{Complex domain and quadrature error}

The script \texttt{periods.py} uses the tangency height
$f_\tau$ computed at the certified abscissa of
Section~\ref{sec:fixedchords75}.

On $|\operatorname{Im}\theta|\le 0.30$, $|s|\le10^{-5}$,
we use the disc $|z-0.0665|\le0.0036$. Put
$J_0=q+(q-p)\sinh^2(0.30)$. Then $|J|\le J_0<14$.
The script checks $1-0.0701J_0>0.04$ and $\nu J_0/0.04<1/2$.
Thus $\operatorname{Re} K>0.04$, $|K|<2$ and
$|\log K+1.25|<2.54$ by the rectangle bounds on the real and
imaginary parts of the principal logarithm.
With $a_0=\exp(f_\tau+1.25\nu)$ the script checks
\[
 |1-a_0-0.0665|+a_0\big(\exp(10^{-5}+2.54\nu)-1\big)
                 <0.0036 .
\]
Consequently $\Phi(z)=1-\exp(f_\tau+s-\nu\log K)$ maps the
disc into itself. Since $|1-\Phi(z)|<1$,
$|\Phi'(z)|\le\nu J_0/0.04<1/2$. The unique fixed point is
holomorphic and periodic in the strip. For any trial point
$\widehat z$ in the disc the error is at most
$r=2|\Phi(\widehat z)-\widehat z|$.

For the zero count put $\alpha=\arctan(e/c)$ and
$L_*=d(1+\sin(\theta-\alpha))$.
At $\theta=t+ih$,
$|L_*|=d(\cosh h+\sin(t-\alpha))$.
Also $\operatorname{Re}\sqrt z>0.25$ and $d>0.25$, so
\[
 |L-L_*|\le 2\cosh h\big(|\widehat z-d^2|+r\big).
\]
For $h=0.08,0.30$ the script covers $0\le t\le 2\pi$
by 2048 equal intervals and checks
$|L_*|-2\cosh h(|\widehat z-d^2|+r)>10^{-4}$ on each.
The residual is enclosed for the entire interval of angles
and the full disc of offsets. Conjugation gives the same
estimates at the two negative heights. Rouch\'e's theorem
on each periodic strip, equivalently on its exponential
annulus, gives the claimed zero counts. By the maximum modulus
principle for $1/L$, $|L|>10^{-4}$ throughout
$0.08\le\operatorname{Im}\theta\le0.30$.

Here are sufficient uniform bounds for the quadrature. We have
$|Q|>0.9$, $|U|,|W|<0.3$, $|J_\theta|<30$, $|z_f|<2$
by the contraction, and
$|z_\theta|=|\nu z_f z J_\theta/K|<0.15$.
It follows that $|U_\theta|,|W_\theta|<1$,
$|U_f|,|W_f|<5$, $|K_\theta|<6$ and $|K_f|<28$.
All eleven input coefficients of $\omega,T$ have absolute value
below six. Substitution gives
$|n|,|u|,|n_1|,|u_1|,|\tau|,|\ell|<10^5$ on the shifted strip.
On $|s|\le 5\cdot10^{-6}$ the $f$ derivatives of $n,n_1$
are bounded by $2\cdot10^{10}$ by Cauchy's inequality.
Thus with $M=10^{12}$ each of the first six integrands has
modulus below $M^2$, and each individual factor in the products
$n\,u$, $\ell(u-\tau)$, $n\,\mathfrak p n_f$ and
$\ell\,\mathfrak p n_f$ is bounded by $M$ before taking primitives.

We use the periodic trapezoidal rule~\cite{trapezoid}. Take $N=10240$ equally spaced nodes on the shifted contour.
To form $\mathfrak p n_f$ at the nodes, take the discrete Fourier
transform, delete the constant mode, divide each remaining mode
by $ik$ in the range $-N/2<k\le N/2$, and invert the transform.
Let $r_0=\exp(-0.11)$. A factor bounded by $M$ has Fourier
coefficients at most $Mr_0^{|k|}$ on this contour.
In a mean of the product of two factors, with the primitive
applied to one, the discrete and exact contributions of a
frequency pair $(j,k)$ agree if $|j|+|k|<N$. Indeed an alias
in the mean requires $j+k$ to be a nonzero multiple of $N$,
and if $j+k=0$ both indices in this range are strictly below
$N/2$ in absolute value. For the other pairs the error is at
most $2M^2 r_0^{|j|+|k|}$ per pair. There are $4a$ pairs
with $|j|+|k|=a>0$. For a single integrand bounded by $M^2$
the mean error is at most $2M^2 r_0^N/(1-r_0^N)$.
Summing these bounds and applying Cauchy's inequality in $s$
gives the following error allowance for each column at degree $j$,
\[
              100N M^2\,\frac{r_0^N}{(1-r_0)^2}\,200000^j .
\]

At each node the script encloses $z$ at $s=0$ with the
residual bound above. Its coefficients through degree twelve
follow successively from
\[
 [1+\nu J-(1+\nu)Jz]\,z_f=-(1-z)(1-Jz).
\]
All subsequent evaluations, including the discrete transforms,
use ball arithmetic. The script adds the quadrature error
to the real part of each coefficient through degree eleven.

\subsection{Verification of the six directions on full ovals}
\label{sec:controlverify}
Use the notation of Section~\ref{sec:controls}, writing $t=t_k$.

Hold $h=Q^m(K+\lambda P)>0$ fixed and continue a regular central
oval with counterclockwise orientation in $(U,W)$. Denote integration
on it by $\oint_\lambda$. Its period for a differential $\eta$ is
\[
 \oint_\lambda\frac{\eta}{Q(K+\lambda P)}
       =\frac1h\oint_\lambda Q^{m-1}\eta.
\]
In each row the unit column is the $\lambda$ derivative of this
period at zero for $\eta=\rho\,dR$, divided by $2\pi$.
Indeed at fixed polar angle the old value of $f$ changes by
$-\lambda P/(mK)$ to first order. Differentiating the old form
$\eta/(QK)=n_1\,d\theta+u_1\,df$ along the moving oval and including
the denominator change gives the angular mean of
\[
 -(n_1+m^{-1}\partial_f n_1)P/K-m^{-1}u_1\partial_\theta(P/K).
\]

For $\eta=\omega$ the other row's part is invariant under $R\mapsto-R$,
which reverses orientation. Its integral is zero. The same holds
for $-G\,dK$. Integrating the remaining part by parts gives
\[
 \rho\oint_\lambda Q^{m-1}
   \big[a(Q)\,dR-\tfrac12 Q a_2 R\,dQ\big]
 =-\rho\oint_\lambda Q^{m-2}R E(Q)\,dQ.
\]
Let $\ell$ be the coefficient of $R^2$ in $1-K$ and put
$\Delta=k-\ell$. Then
\[
 \Delta R^2=k-1-kQ+hQ^{-m}-\lambda P .
\]
Differentiate this identity both along the oval and with respect
to $\lambda$ at zero. Subscripts $\lambda$ below refer to a smooth
moving parametrization. Eliminating the common derivative in $Q$
gives $R_\lambda\,dQ-Q_\lambda\,dR=-P\,dQ/(2\Delta R)$.
The quotient extends across $R=0$ because on the centered oval
\[
 (kQ+mK)\,dQ=-2\Delta RQ\,dR .
\]
Differentiation of the last integral for $\omega$, followed by
integration by parts of the $dQ_\lambda$ term, therefore gives
the period derivative
\[
 \frac{\rho}{2\Delta h}\oint_0 Q^{m-2}\frac P R E(Q)\,dQ .
\]
The unit form $\rho\,dR$ gives the same expression with $E=m-1$.

The correction for this row is
$\rho(P A_P\,dR+R B_P\,dP)$.
Integrate the $dP$ term by parts with weight $Q^{m-1}$ and use
the centered identity for $dR$. In the preceding period integral
this correction contributes in place of $E$ the numerator
\[
 (kQ+mK)(B_P-A_P)
 -2(k-1-kQ+K)\big[(m-1)B_P+QB_P'\big].
\]
Writing $C=C_0+C_1Q$, we have $A_P-B_P=C$ and
$(m-1)B_P+QB_P'=-mC/2$. Thus the numerator equals
\[
 -k(m+1)(Q-t)C=u_P[E(t)-E(Q)].
\]
The shift adds $u_P E(Q)$, leaving $(m-1)y$ as required.
The two corrections sum with $\chi(U\,dW-W\,dU)+y_4 U\,dW$,
which realizes the first four columns since
$U\,dW-W\,dU=(1-Q)\,d\theta$. The function \texttt{check} in
\texttt{regular.py} verifies these six identities over
$\mathbb Q[Q,K]$ for given base data.

The derivative in $\epsilon$ of the period at zero is linear
in the changes of the conic and the form. On compact ordinary
bands the extra $\epsilon\log L$ in the first integral and the
explicit passage terms retain their previous first-order contribution.
The base period vanishes identically, so a first-order change of
the level label also contributes zero. Hold $\gamma\ne0$ fixed and
take $\sigma=\epsilon\gamma$. In the limit as $\epsilon\to0$ the
six columns enter the return displacement divided by $2\pi\sigma\epsilon$
with multipliers $y_1,\ldots,y_6$. The second order term in
$\sigma$ uses the unchanged base data in this limit.

\section{Sixteen simple zeros on full central ovals}
\label{sec:fulltest}
For $s=u^2$ and $u>0$, the normalized test is
\[
 \frac{M(u^2)}{2\pi}=\sum_{j\ge0}D_j u^{2j}
 +\sum_{\substack{k\ge3\\ k\ {\rm odd}}}
       (-1)^{(k-1)/2}\frac{k}{4}c_k u^{k-2}.
\]
Here $D_j$ is the dot product of row $j$ of the eight
analytic columns with $(y_1,\ldots,y_6,\gamma,1)$.
The expression holds near zero by \eqref{frac} and on
the whole positive interval used here by analytic
continuation. For the analytic part use the average
of the two conjugate shifted-contour prescriptions.
This is holomorphic for complex $|s|\le 5\cdot10^{-6}$.
A zero-mean periodic primitive has supremum norm at
most $4\pi$ times the supremum norm of its integrand
on a horizontal period. The integrand bounds in
Section~\ref{sec:ordinary75}, and $|y_j|,|\gamma|<5$,
therefore give the bound $10^{32}$ on this analytic part.

\subsection{Comparison with a polynomial}
Retain the terms $0\le j\le11$ and $3\le k\le25$,
and call their sum $P(u)$. Set
\[
 u=a_*(1+z),\qquad
 S=69925.17016450179702994941171469148800\,a_*^{16}/32768 .
\]
Here $10^{-345}<S<3\cdot10^{-345}$. Denote by $T_{16}(z)$
the Chebyshev polynomial of the first kind obtained by
iterating $z\mapsto2z^2-1$ four times.
For the given inputs the routine \texttt{full\_slope.verify} proves
\[
  \sum_{j=0}^{23}(1+j)\left|
   [z^j]\left(-\frac{P(a_*(1+z))}{S}-T_{16}(z)\right)
                          \right|<10^{-6}.
\]
Each coefficient difference is also checked to be smaller
than $10^{-9}$ in absolute value, and the weights sum to $300$.
The sum bounds both the absolute difference and the
absolute difference of the derivatives on $[-1,1]$.

The convergent series in $u$ defines the holomorphic continuation
of the expression for $u>0$ through $u=0$. On the complex
disk $|z|\le2$, put $w=3a_*$, so $|u|\le w$.
The sum of the two omitted absolute tails is at most
\[
      2\cdot10^{32}(200000 w^2)^{12}
                  +100(w/.003)^{27}/w^2 < 10^{-6} S.
\]
For the even powers sum the geometric series from Cauchy's
estimate for the analytic part. For the odd powers use
$|c_k|\le (.003)^{-k}$ from Section~\ref{sec:fixedchords75},
including the factor $k/4$ in the sum. On $|z|\le.999$,
Cauchy's estimate on a disk of radius one gives the same
bound on the derivative in $z$.

Write $\Delta(F)$ for the change of $f_\epsilon^*$ in the
first return starting at energy $F$ and put
\[
 g(z)=-\frac{\Delta(f_\tau+a_*^2(1+z)^2)}
                  {2\pi\sigma\epsilon S},\qquad |z|\le.999 .
\]
On this interval $10^{-50}<s=u^2<10^{-10}$ and $|ds/dz|<1$.
Lemma~\ref{lem:mixbound75} with $\delta=10^{-50\,000}$ shows
that the error of replacing $g$ by $-M(s)/(2\pi S)$ is
less than $10^{-6}$ in value and derivative. Combining the
three errors gives
\begin{equation}\label{eq:close16}
       |g-T_{16}|<.005,\qquad |g'-T_{16}'|<.005 .
\end{equation}

\subsection{Rational windows}
Take intervals of radius $.001$ about the sixteen points
\[
 \frac{\pm1}{10^5}
     \{9802,29028,47140,63439,77301,88192,95694,99518\}.
\]
They are disjoint in $(-.999,.999)$. Evaluation by four
iterations gives $|T_{16}|<.001$ at each midpoint and opposite
signs of magnitude $>.015$ at its endpoints. The iteration maps
$[-1,1]$ into itself and has Lipschitz constant $4$ per step,
so $|T_{16}|<.257$ throughout each interval. The identity
\[
 (1-z^2)T_{16}'(z)^2=256(1-T_{16}(z)^2)
\]
now gives $|T_{16}'|>15$ there. Thus $g$ retains opposite
endpoint signs and $|g'|>14$ throughout each window.
The energy coordinate is strictly increasing with nonzero
derivative in $z$, so the sixteen zeros are simple in $F$.

\subsection{How the two tests were tuned}
The following describes the search for the data. Its success
can be checked from the data alone. The truncated series
for the chord is $v^3$ times a polynomial in $v^2$.
We targeted the five coefficients $c_{17},\ldots,c_{25}$
at odd indices by a scalar multiple of the coefficients
of $\prod_{i=1}^4(w-i\,10^{-6})$ in ascending order.
This favors four zeros at intermediate values of $v$.
For $c_3,\ldots,c_{15}$ we used the odd coefficients of
$-S T_{16}(u/a_*-1)$ and the factors $(-1)^{(k-1)/2}k/4$
above. The degree-fifteen term ties $a_*$ to $c_{17}$.
We iterated the following adjustments. These targets and the near-cancellation of the reference
$\mathcal B_+$ guided the choice of $\omega,T$ and the
geometry. We matched the even coefficients through degree
twelve by solving a linear system for the seven entries of
\texttt{Y}, and varied $m$ to match degree fourteen.
The size of $D_8$ sets the scale of the degree-sixteen term.
This explains why the short chords and the full ovals
can oscillate together at scale $a_*$. The estimates use
the rounded rational parameters throughout.

\section{The first-order return and its derivative}
\label{sec:exteriorquant}
The limiting contour may have a segment on the cut. For fixed
$\epsilon$ the corresponding trajectory stays on one side but
can pass exponentially close to the cut. We first follow the
trajectory in three coordinate systems and bound the error in the
return displacement. We then use a scalar variational equation
to control its derivative even in the narrowest part of the
passage. The powers of the tolerance $\delta$ below are chosen
for these uniform bounds.

Use orthogonal coordinates $x=cU+eW$, $y=-eU+cW$. Put
\[
 Q=1-U^2-W^2,\quad K=1-pU^2-qW^2,\quad
 L=y+d,\quad f=\log Q+\nu\log|K|,\quad \nu=1/m .
\]
Use the following bounds on the geometry.
\begin{gather*}
 1.01<p<1.1,\quad 10<q<15,\quad 700<m<800,\quad
 c,e>0,\quad c^2+e^2=1,\quad .2<d<.3,\\
 c/\sqrt q-d>.001,\qquad K(0,-d)>0
        \quad\text{in }(x,y)\text{ coordinates}.
\end{gather*}
Write $x_-<0<x_+$ for the two roots of $K$ on the line.
Require $W(x_-,-d)<-.01$ and $W(x_+,-d)>.01$.
Let $f_-,f_\tau,f_+$ be the maxima of $f$ on the three
intervals of the line in $Q>0$, from left to right.
Let $x_\tau$ denote the middle maximizer. Put
\[
 r_j=\sqrt{1-\frac{m}{m+1}(1-1/j)},\qquad
 M_j=\log(1-r_j^2)+\nu\log(jr_j^2-1),\qquad j=p,q .
\]
In $K<0$ the saddle and peak levels are $M_p$ and $M_q$.
Require $M_p<\min(f_-,f_+)$.

Let $0<\delta\le10^{-100}$ and $|h|\ge\delta$. Write
$F=\nu\log |h|$. We use the following contours of the
superlevel region $f\ge F$, in $Q>0$ and
$\operatorname{sign}K=\operatorname{sign}h$, on the
specified side of the line.
\begin{itemize}
\item For $h>0$ take either side, with $F\le f_\tau-\delta$.
\item For $h<0$ and $F\le M_p-\delta$ take either side
of the annulus, with two segments on the line.
\item For $h<0$ and $M_p+\delta\le F\le M_q-\delta$
take the lower major component if $F\le f_- -\delta$,
or the upper full oval if $F\ge f_++\delta$.
\end{itemize}
The last two alternatives concern the disks of negative and
positive $W$, respectively. A cut maximum on the other disk
may equal the test level.

Write $K^*=K+\epsilon K_1$ and
$\omega^*=\omega+\epsilon\omega_1$. As in the field
construction, take $K_1,T,b$ and the coefficients of both
one-forms $\omega,\omega_1$ to be polynomials of degree
at most five. Bound their polynomial coefficients and
$\gamma$ in absolute value by $\delta^{-1}$, using both
orthonormal coordinate systems for the two-variable inputs.
Use these data in $\alpha$ and \eqref{id}.

\begin{proposition}\label{prop:exteriorquant}
Suppose $0<\epsilon\le\delta^{1000}$ and
$\sigma=\epsilon\gamma\ne0$. For positive levels use
the section $x=x_\tau$, $|L|>\delta^6$ on the specified
side. For negative levels use $U=0$, $W>r_q$ on the
upper side and $W<-r_q$ on the lower.
In each indicated range the section mark
$f_\epsilon^*=F$ near the unperturbed mark $f=F$
has a transverse first return around the selected contour
in the counterclockwise direction, using reversed time
if needed. Let $\mathcal P(F)$ be the value of
$f_\epsilon^*$ at this return. Write $\Gamma(F)$ for
the oriented unperturbed contour, including the segments on
the cut. Put
\[
 \mathcal D_1(F)=\frac{\mathcal P(F)-F}{\sigma},\qquad
 \mathcal I_1(F)=\int_{\Gamma(F)}\psi=\frac{I(h)}{h}.
\]
Then $\mathcal P$ is locally analytic, $\mathcal P'>0$ and
\begin{equation}\label{eq:exteriorC1}
  |\mathcal D_1(F)-\mathcal I_1(F)|<\delta,\qquad
  |\mathcal D_1'(F)-\mathcal I_1'(F)|<\delta .
\end{equation}
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{prop:exteriorquant}]
Throughout the proof $t=|L|$ is the distance to the cut.
The variable called $t$ in the numerical brackets is $e^F$.
In a range with two disks we follow only the specified disk.

\subsection*{Geometry and size estimates}
On a positive contour the uncut superlevel region is a
strictly convex disk by the negative definite Hessian of $f$.
On a negative contour write $J=p\cos^2\theta+q\sin^2\theta$
in principal polar coordinates. The radial maximum of
$\log Q+\nu\log(J(1-Q)-1)$ occurs at radius $r_J$ and
increases strictly with $J$. This gives the annulus below
$M_p$ and two disks above it. The three line restrictions
of $f$ are strictly concave by factoring the two quadratics
into real linear factors. The outer intervals lie in $W<0$
and $W>0$ respectively. Below $M_p$ each of them joins the
two boundary ovals. Indeed this holds as $F\to-\infty$
and persists up to $M_p$ by transversality. The centers
of the two disks lie on opposite sides, by $c/\sqrt q>d$.
These facts give the circuits and marks of the proposition.

On every full level curve used here and on every indicated
cut segment, $Q\le1$, $|K|\le15$, and $Q^m|K|\ge\delta$.
Thus $Q,|K|\ge\delta/15$. In their $\delta^4$ neighborhoods
both are at least $\delta/30$. There, with Euclidean norms,
\begin{equation}\label{eq:qsize}
 \begin{split}
 |\nabla f|&\le\delta^{-2},\qquad \|D^2 f\|\le\delta^{-3},\\
 \|\psi\|_{C^1}&\le\delta^{-7},\qquad
 \|\psi\|_{C^2}\le\delta^{-10},\\
 \|\Theta-\psi\|_{C^1}&+\|f^*-f\|_{C^2}\le\epsilon\delta^{-15}.
 \end{split}
\end{equation}
Here is one verification. On the complex polydisk of
radius $\delta^2$ about each such real point,
$|Q|,|K|,|K^*|\ge\delta/31$ by the linear and quadratic
increments. The first two derivatives and values of
$Q,K$ are bounded by 200, and those of the input
polynomials by $10^6\delta^{-1}$, by summing monomials
at coordinate moduli at most two. With $J_0=QK$ and
$J_1=QK^*-\sigma T$ we have $|J_i|\ge\delta^2/2000$
and $|J_1-J_0|\le10^9\epsilon\delta^{-2}$.
The quotient rule applied to $df=dQ/Q+\nu\,dK/K$
gives the first line of \eqref{eq:qsize}, with
$|df|\le10^5\delta^{-1}$. Also
\[
 f^*-f=\nu\log(1+\epsilon K_1/K),\qquad
 J_1(\Theta-\psi)=\epsilon(\omega_1+b\,dx)
                  -T\,d(f^*-f)-(J_1-J_0)\psi .
\]
The logarithm is analytic near 1. These identities give
$|f^*-f|\le10^9\epsilon\delta^{-2}$,
$|d(f^*-f)|\le10^{14}\epsilon\delta^{-3}$,
$|\psi|\le10^{16}\delta^{-4}$ and
$|\Theta-\psi|\le10^{30}\epsilon\delta^{-8}$.
For derivatives of order $i=1,2$ at the real point,
Cauchy's inequalities cost at most a further
factor $100\delta^{-2i}$. This proves \eqref{eq:qsize}.

In the real neighborhoods of \eqref{eq:qsize} with $t>0$,
put $E=f_\epsilon^*$ and $B=dE-\sigma\Theta$.
Direct substitution gives $\alpha=J_1 B$, where $J_1$
has the sign of $K$ by the bounds on $J_0$ and $J_1-J_0$.
At regular points a curve follows the field precisely when
$B$ vanishes on its tangent vectors, or equivalently
\begin{equation}\label{eq:qflow}
   df+\epsilon\,d\log t=R,\qquad
   R=\sigma\Theta-d(f^*-f),\qquad
   |R|\le\epsilon\delta^{-16}.
\end{equation}
This estimate requires no lower bound on $|\gamma|$.
In $(x,t)$ coordinates we write $R=R_x\,dx+R_t\,dt$
and $df=f_x\,dx+f_t\,dt$.

Every full level curve used has $|\nabla f|>\delta^2$.
For $K>0$ the radial derivative has magnitude at least
$2r$, and $r<.01$ gives $f>-.01>f_\tau$.
For $K<0$ suppose $|\nabla f|\le\delta^2$.
One coordinate has modulus $>1/6$ since $r>1/\sqrt q$.
Let $j$ be the coefficient of its square in $1-K$.
Let $i$ and $z$ denote the other coefficient and coordinate. From
$f_U=-2U(K+\nu pQ)/(QK)$ and the corresponding $f_W$,
\[
 |K+\nu jQ|\le3\delta^2 Q|K|,\qquad
 |z|\,|K+\nu iQ|\le\delta^2 Q|K|/2 .
\]
The first inequality gives $|K|<2\nu jQ$, whence
$Q=(J-1-|K|)/J>10^{-4}$ by $J>1.01$ and $J\le15$.
It also gives $|K|>\nu jQ/2>10^{-8}$. Subtraction
in the factors of the two inequalities gives
$|z|\le10^4\delta^2$. Now
$K+\nu jQ=1-j+j(1+\nu)Q+(j-i)z^2$ gives
$|Q-(1-r_j^2)|<10^3\delta^2$.
The point is within $10^6\delta^2$ of the axis critical
point of radius $r_j$ with the same coordinate sign.
On the joining segment $|\nabla f|<10^{12}$ by the
last lower bounds on $Q,|K|$. Thus $|F-M_j|<\delta$,
contrary to the level restrictions.

The total length of the full curves at a given height
is at most 32. Indeed
\[
 (q-p)U^2=q-1-qQ+h Q^{-m},\qquad
 (q-p)W^2=1-p+pQ-h Q^{-m}.
\]
Each right side has at most one stationary point on
$Q>0$. For $h>0$ both are strictly monotone. For $h<0$
the first is strictly concave and the second strictly convex.
Thus their common nonnegative set has at most two intervals
and, in each quadrant, the curve is a graph in $Q$ on each.
On each interval the total variations of the two
coordinates are at most two apiece. The same length
bound applies when using only parts of the ovals.

\subsection*{Where the contour meets the line}
Set $\eta=\delta^{60}$. On every cut interval used for
a passage write $f_w(x)=f(x,-d)$ and let $a<\beta$ be the
two points of height $F$. The maximum exceeds $F$ by
at least $\delta$. Concavity and the bound of two on the
length of the interval imply
\[
             f_w'(a)\ge\delta/2,\qquad
             f_w'(\beta)\le-\delta/2 .
\]
More generally, wherever $|f_w-F|\le\delta/2$ the
derivative on either branch has magnitude at least
$\delta/4$ by the chord to the maximizer. The separation
of the endpoints is at least $2\delta^3$ by
\eqref{eq:qsize} on the segment. Endpoints on different
outer intervals are separated by at least $.02$ by
the bounds on $W$.

In the strip $0\le t\le 3\eta$, every point of a
marked level curve on its chosen side is within
$20\eta\delta^{-3}$ of a cut endpoint in $x$. Indeed,
projection to the cut preserves the signs of $Q,K$
and changes $f$ by at most $3\eta\delta^{-2}$.
For either negative disk the projection cannot be on
the other cut interval, by the sign of $W$ and its
clearance there. On the upper full oval the projection
is impossible, by $F\ge f_++\delta$.
Otherwise use the last derivative bound on $f_w$.
In the rectangles $|x-a|\le\delta^{10}$, $0\le t\le3\eta$,
and similarly about $\beta$, $f_x$ keeps its endpoint sign
and $|f_x|\ge\delta/3$ by \eqref{eq:qsize}.
The incident and terminal level arcs are unique graphs
over $t$ there. They extend all the way from zero to
$3\eta$ since $|dx/dt|\le3\delta^{-3}$.

The positive section marks have $t\ge\delta^3$.
Indeed the line segment from the cut to the mark has
$f\ge F$ by convexity and the same gradient upper
bound as in \eqref{eq:qsize}. It spans a height
difference of at least $\delta$. At each mark
$|f_y|\ge\delta/2$ by concavity along the same vertical.
This argument gives $|f_y|\ge\delta/4$ and
$t\ge\delta^3/2$ for the level points on either side
with $|x-x_\tau|\le\delta^{80}$, since the cut height
there exceeds $F+\delta/2$. There is only one such graph
on each side. At the negative axis marks $t>.001$.
In the strip $|U|\le\delta^{80}$ on negative levels
we have $|f_U|\le\delta^{78}$ and $|f_W|>\delta^2/2$.
Every level point in this strip extends to $U=0$
along a graph, with $|dW/dU|<1$. Its continuation
follows by the uniform derivative bound and compactness
of the uncut level. On the axis the inner and outer
marks are on opposite sides of $|W|=r_q$, each at
distance $\ge\delta^3$ from it. This follows by using
the gradient upper bound along the radial segment to
the center, where the superlevel inequality holds and
the height increases by at least $\delta$.
Thus only the outer graph of the chosen sign of $W$
is used by the section.

\subsection*{Regular arcs}
On a full oval of height $F$ let $z(s)$ run at unit speed
in the desired orientation. Use the short flow of
$N=\nabla f/|\nabla f|^2$ to set
\[
              \Xi(s,u)=\operatorname{flow}^{N}_u(z(s)),
                 \qquad f(\Xi(s,u))=F+u .
\]
For $|u|\le\delta^{300}$ this chart is one-to-one modulo
the length of the oval. Indeed the height determines $u$,
and flowing for time $-u$ recovers the unique point of
the original oval. On the $\delta^8$ neighborhood
of the oval, \eqref{eq:qsize} and the gradient lower
bound give $|N|\le\delta^{-3}$ and
$\|DN\|\le\delta^{-9}$. The flow stays in the neighborhood,
and its variational equation over this short time gives
\[
 |\Xi-z|\le\delta^{-3}|u|,\qquad
 |\Xi_s-z'|\le 2\delta^{-9}|u|,\qquad |\Xi_u|\le\delta^{-3}.
\]
For the middle inequality use
$\exp(\delta^{-9}|u|)-1\le2\delta^{-9}|u|$.
We use no estimate exponential in the length of a level arc.

Extend the regular portions $t\ge\eta$ of the nominal
arcs at their endpoints to $t=\eta/2$. At their points
in the chart $t\ge\eta/3$. Equation~\eqref{eq:qflow}
gives a graph over $s$ by
\[
       \frac{du}{ds}=\frac{S(\Xi_s)}{1-S(\Xi_u)},\qquad
                 S=R-\epsilon\,dt/t .
\]
Here $|S|\le\epsilon\delta^{-62}$, hence the denominator
is positive and $|du/ds|\le\epsilon\delta^{-64}$.
As long as $|u|\le\delta^{400}$, the graph and its
$s$ derivative differ from $z,z'$ by less than
$\delta^{380}$. The actual traversal crosses $t=\eta$
once in each relevant endpoint patch. Indeed the
nominal $t$ derivative there has constant sign and
magnitude $|f_x|/|\nabla f|\ge\delta^4$. The crossings
differ in arclength parameter by less than $\delta^{370}$.
The part outside the patches at nominal $t>2\eta$
cannot meet $t=\eta$.

The same estimates apply to crossings of the marking
sections. In the strips about the marks just considered,
the nominal derivative of $x$ or $U$ along the
respective graphs has modulus $>\delta^5$.
The actual graphs therefore cross exactly once there
and only the indicated branch crosses the chosen section.
The bounds on $t$ and on the distances from $|W|=r_q$
also exclude contact with the boundary of the section.
Outside the strips the coordinate change $<\delta^{380}$
cannot produce another crossing. On the upper full oval
one uses the chart for one turn, extending slightly past
the section if necessary. On a cut contour one starts and
ends in this chart at the section and uses the strip
calculations below to join consecutive arcs.

At the nominal mark the derivative of $f$ along the section
has modulus $>\delta^3$. On the section interval of radius
$\delta^{10}$ about it the modulus stays $>\delta^4$ and
$t>\delta^4$. By \eqref{eq:qsize} the correction
$f_\epsilon^*-f$ and its derivative there are bounded by
$\epsilon\delta^{-16}$. Thus the required mark exists
uniquely in this interval, with $|u|\le\epsilon\delta^{-16}$
and distance from the nominal mark $\le 2\epsilon\delta^{-20}$.
Its projection by the $N$ flow of time $-u$ is on the same
level graph in the strip, by the graph and displacement bounds.
By implicit inversion of $E$ along the section the initial
mark is locally analytic in $F$. Different energy labels
give different marks since $E$ is single-valued there.

\subsection*{Two short end pieces and the middle passage}
Above the cut the boundary orientation runs to the right on
a cut segment. On a level arc the oriented unit tangent is
$(f_y,-f_x)/|\nabla f|$, so $t$ decreases on approach to
the left endpoint and increases on departure at the right.
We describe this increasing traversal in $x$ on the middle
piece. For a decreasing traversal replace $x$ by $-x$
and relabel the endpoints. Use coordinates $(x,t)$
into the chosen half-plane. On the two end pieces
$\epsilon^2\le t\le\eta$, equation~\eqref{eq:qflow}
gives
\[
       \frac{dx}{dt}=-\frac{f_t-R_t+\epsilon/t}{f_x-R_x}.
\]
The denominator has constant sign in each endpoint
rectangle and modulus $\ge\delta/4$. The absolute slope
is at most $\delta^{-4}(1+\epsilon/t)$.
Thus either end piece has length at most
\[
         2\delta^{-4}(\eta+2\epsilon|\log\epsilon|)
             <\delta^{50}.
\]
Beginning at $t=\eta$ from the regular chart or at
the terminal $t=\epsilon^2$ near $\beta$ as below, the
piece stays in its rectangle by this length bound.
Across any part of such a piece the change in $f$
has modulus at most $\epsilon\delta^{-16}
+2\epsilon|\log\epsilon|$ by \eqref{eq:qflow}.
At the incident $t=\epsilon^2$, if $|f-F|\le
\delta^{400}$, then $|x-a|<\delta^{390}$ by projection
to the line and the bound on $|f_w'|$.

Follow the field with $x$ increasing as long as
$0<t\le\epsilon^2$ and $a-\delta^{100}<x<\beta+\delta^{100}$.
This is a neighborhood covered by \eqref{eq:qsize}.
Now
\[
  \epsilon\,\frac{d\log t}{dx}=
        -\frac{f_x-R_x}{1+t(f_t-R_t)/\epsilon},
       \qquad |dt/dx|<\epsilon\delta^{-3}.
\]
The denominator is positive, the graph initially
decreases, and $\log t$ has bounded slope at fixed
$\epsilon$. Thus the graph cannot reach $t=0$ in a
bounded interval. Its length before exit is at most
four. With $(x_i,\epsilon^2)$ the incident point,
integration of \eqref{eq:qflow} gives
\[
 \epsilon\log(t/\epsilon^2)
       = f(x_i,\epsilon^2)-f(x,t)+\int R,\qquad
                \left|\int R\right|\le4\epsilon\delta^{-16}.
\]
At $x=\beta+\delta^{100}$ the cut height is at most
$F-\delta^{101}/2$ by concavity. The right side would
then be strictly positive, since $|f(x,t)-f_w(x)|
\le\epsilon^2\delta^{-2}$, which contradicts the
left side. A first exit at $t=\epsilon^2$ therefore
exists. At that point the change in $f$ since entrance
has modulus at most $4\epsilon\delta^{-16}$.
The cut height differs from $F$ by at most
$2\delta^{400}$. This places the exit within
$\delta^{390}$ of $a$ or $\beta$ by the cut derivative
bound. It cannot be near $a$, where $dt/dx<0$.
Near $\beta$ the graph has $dt/dx>0$, and it continues
on the terminal graph over $t$ up to $\eta$.

There the point is in the regular chart. In fact
at this fixed $t$ its $x$ distance to the nominal
graph is at most $3\delta^{-1}|f-F|$ by the rectangle
bound on $f_x$. Project by the $N$ flow for time
$-(f-F)$. By the chart estimates the point lands on
the unique extended nominal graph at height $F$
in this rectangle. The arc continues with the desired
orientation by transversality at the crossing. None
of the three pieces in $t\le\eta$ can meet a section:
the positive section has $t>\delta^6$ and the indicated
negative axis section has $t>.001$.

To justify the bound $|f-F|\le\delta^{400}$ used above,
sum the accumulated bounds outside the interiors of
the middle pieces. They apply up to the first attempted
failure of the bound, counting a middle piece by its
net change at exit. The total regular arc parameter
length is less than 100, allowing the extensions
at the sections and end pieces. There are at most
four end pieces and two middle passages.
Including the initial offset, the sum is at most
\[
     100\epsilon\delta^{-64}+13\epsilon\delta^{-16}
            +8\epsilon|\log\epsilon|<\delta^{400},
\]
using $\epsilon|\log\epsilon|\le\sqrt\epsilon$.
There is consequently no failure. The nonvanishing
denominators in the three graph equations show that $B$
is nowhere zero on the traversal. For fixed $\epsilon$
this is a compact path of finite length with $t>0$.
Since $\alpha=J_1 B$, the speed of
$Z^2(-\alpha_y,\alpha_x)$ in the auxiliary plane has
a positive minimum on the path. Its length divided by
that minimum bounds the travel time in \eqref{field75}.

At the initial regular arc the superlevel region lies
on the side pointed to by $\nabla f$. The positive
boundary orientation keeps that side on the left.
Since $B=df-S$ there with $|S|<|\nabla f|$, the
quarter-turn $(-\alpha_y,\alpha_x)$ gives this orientation
for $K<0$ and its reverse for $K>0$. The overlapping
charts continue the same regular trajectory. Thus each
family uses one time direction on all its intervals.
The crossing estimates prove that the traversal ends at
the first return in that direction.

\subsection*{Comparison of the integrals}
Write $\Gamma^*$ for the traversal from initial to final
mark, in the chosen orientation. Its length is less
than 300 by the graph estimates. On the regular
arcs compare integrals of $\psi$ using the same $s$
where the parameter intervals overlap. The integrand
difference there is at most $4\delta^{-7}\delta^{380}$
by \eqref{eq:qsize} and the position and derivative
bounds. The crossings at each endpoint or section
differ in $s$ by at most $\delta^{370}$ by their
derivative lower bounds. The unmatched intervals cost
at most $2\delta^{-7}\delta^{370}$ each.
Each short end piece and its nominal counterpart
down to the cut have length less than $\delta^{50}$.
Each middle graph differs from its cut segment by
at most $\epsilon^2$ in $t$ and $\epsilon\delta^{-3}$
in slope, with endpoint errors less than $\delta^{390}$
in $x$. Hence
\[
 \left|\int_{\Gamma^*}\psi-\int_\Gamma\psi\right|<\delta^{40}.
\]
Replacing $\psi$ on $\Gamma^*$ by $\Theta$ costs at
most $300\epsilon\delta^{-15}$. The identity
$\Delta f_\epsilon^*=\sigma\int_{\Gamma^*}\Theta$
proves the first estimate in \eqref{eq:exteriorC1} with error
$<\delta^{39}$. In particular $|\mathcal D_1|<\delta^{-9}$
by the length and size bounds. Both actual marks lie in the
section interval of radius $\delta^{10}$ used above. Since
$|d f_\epsilon^*/d\ell|\ge\delta^4/2$ there, with $\ell$
arclength along the section, their distance is less than
$2|\sigma|\delta^{-13}$.

\subsection*{The return multiplier}

Fix $\epsilon>0$. The field is analytic along the finite traversal
just constructed. Analytic dependence of the flow on the initial
mark and transversality at the final mark give a locally analytic
hitting time. This hit remains the first return for nearby marks.
Indeed, transversality controls both ends and the intervening
compact subarc stays away from the closure of the section.
The resulting local map is analytic, with the opposite-time
return as its inverse. The path itself depends differentiably on
$F$ if we rescale its travel time to $0\le v\le1$, allowing
negative travel time for the prescribed orientation. Write
$z_*(v,F)$ for this path, $\dot z_*=\partial_v z_*$ and
$V_*=\partial_F z_*$. We need no bound on the travel time
or on $V_*$.

Recall that $E=f_\epsilon^*$ and $B=dE-\sigma\Theta$.
Put $w=B(V_*)$. We have $B(\dot z_*)=0$, and
\[
 \partial_v w
 =\partial_F\big(B(\dot z_*)\big)+dB(\dot z_*,V_*)
 =\sigma\,d\Theta(V_*,\dot z_*) .
\]
The factor $\epsilon\,dt/t$ in $B$ disappears in $dB$.
Choose any vector $N_B$ along the path with $B(N_B)=1$.
In the plane $V_*-wN_B$ is parallel to $\dot z_*$,
so the scalar equation integrates to
\begin{equation}\label{eq:extmult}
 w(1)=w(0)\exp(\sigma J_*),\qquad
 J_*=\int_{\Gamma^*}d\Theta(N_B,\cdot).
\end{equation}
This integral is independent of the choice of $N_B$,
which may be made separately on each piece.

For the nominal contour we use the Gelfand--Leray variation
on the level arcs. The resulting formula is
\begin{equation}\label{eq:extvar}
 \mathcal I_1'(F)
     =\int_{\Gamma(F)\setminus\{L=0\}}d\psi(N,\cdot).
\end{equation}
Indeed each arc can be varied smoothly in $F$ by the
level chart and the transverse endpoint equations. In
differentiating its integral one obtains the integral of
$d\psi$ applied to the variation and the tangent, plus
endpoint terms. The latter cancel pairwise on the closed
contour. On a level arc the variation has $df$ equal to
one, so differs from $N$ by a tangent vector. On a cut
segment it is tangent to the line and contributes zero.

To compare \eqref{eq:extmult} and \eqref{eq:extvar}
we use the following three choices.
\begin{itemize}
\item On a regular arc take $N_B=N/B(N)$. Since $B=df-S$
there and $|S|\le\epsilon\delta^{-62}$, we have
$|N_B-N|\le 2\epsilon\delta^{-68}$ at the same point.
\item On an end piece take $N_B=\partial_x/(f_x-R_x)$,
of norm at most $4/\delta$.
\item On a middle piece take
$N_B=\partial_t/(f_t+\epsilon/t-R_t)$, of norm
at most $2t/\epsilon\le2\epsilon$. The singular
coefficient of $dt$ thus makes the middle contribution
small.
\end{itemize}
In particular $|N_B|\le\delta^{-4}$ and by
\eqref{eq:qsize} we have $|d\Theta|,|d\psi|\le\delta^{-8}$.
Hence $|J_*|<\delta^{-13}$. On overlapping regular
arcs parametrized by $s$, the two integrands differ by
less than $\delta^{350}$. Indeed the points and their
$s$ derivatives differ by less than $\delta^{380}$.
The values of $N$ differ by at most $\delta^{-9}\delta^{380}$,
and those of $d\Theta$ on the actual arc and $d\psi$
on the nominal arc by at most
$2\epsilon\delta^{-15}+2\delta^{-10}\delta^{380}$.
The unmatched regular pieces have total length
less than $100\delta^{370}$. Each end piece and its
nominal counterpart have length less than $\delta^{50}$.
On the middle pieces the actual integral has magnitude
at most $16\epsilon\delta^{-8}$ in total, while the
nominal contribution is zero. Thus
\begin{equation}\label{eq:extlog}
       |J_*-\mathcal I_1'(F)|<\delta^{35}.
\end{equation}

Finally, on the section put
$b_\Sigma=\Theta(\partial_\ell)/(dE/d\ell)$ and denote
its values at the initial and final marks by $b_i,b_f$.
On the section interval above, $|dE/d\ell|\ge\delta^4/2$,
$|d^2 E/d\ell^2|\le\delta^{-4}$ by \eqref{eq:qsize}
and $t>\delta^4$. The quotient rule gives
$\|b_\Sigma\|_{C^1}\le\delta^{-24}$, hence
$|b_f-b_i|\le 2|\sigma|\delta^{-37}$ by the bound on
the distance between marks. Now $w(0)=1-\sigma b_i$
and $w(1)=(1-\sigma b_f)\mathcal P'(F)$. Thus
\[
 \mathcal P'(F)=e^{\sigma J_*}\frac{1-\sigma b_i}{1-\sigma b_f}>0,
 \qquad
 \mathcal D_1'(F)
    =\frac{e^{\sigma J_*}-1}{\sigma}
        +e^{\sigma J_*}\frac{b_f-b_i}{1-\sigma b_f}.
\]
Since $|\sigma|\le\delta^{999}$, the first term in
$\mathcal D_1'$ differs from $J_*$ by at most
$|\sigma|\delta^{-26}$ by Taylor's inequality. The second
term is bounded by $8|\sigma|\delta^{-37}$. Together with
\eqref{eq:extlog} this proves \eqref{eq:exteriorC1}.
\end{proof}

At a fixed point of the return the section marks coincide by
the local injectivity of $E$, and the multiplier in the stated
orientation is $e^{\sigma J_*}$. This is the Poincar\'e multiplier
formula in differential form~\cite[Thm.~3.3]{movasati}.
The derivation above retains the endpoint ratio for open paths.
The multiplier for the
opposite orientation is its reciprocal. A nonzero
$\mathcal D_1'$ at a fixed point therefore
establishes hyperbolicity in physical time.

\paragraph{Separation from full central ovals.}
Every clipped central cycle obtained this way reaches
$|L|=\epsilon^2$. For a full central orbit on the other
side of the tangency, use the same $\delta$ in
Lemma~\ref{lem:mixbound75}. There $L\ge\delta$
on the centered oval and the radial departure is at
most $\delta^2$. Thus the entire full orbit stays
in $L\ge\delta-\delta^2>\epsilon^2$. This distinguishes the two
families even if one of their marking sections also
intersects the other family. Within the first-order families,
the signs of $K$ and $L$ are preserved throughout each
traversal. For given signs the marks lie on one common
section, which each closed traversal meets just once.
In particular, annular and major contours on the same
side share an outer marking ray. Their marks have energies
$E=F$ on opposite sides of $M_p$. On the tested intervals
the annular labels are also below $\log(.05)$ and the major
labels above it. Thus the marks are distinct and the
corresponding closed images cannot coincide.

\section{An explicit error bound on full central ovals}
\label{sec:mixbound75}

Assume that the centered data satisfy
\[
  1<p<q<13,\qquad 0<\nu<0.0014,\qquad
  0.25<d<0.26,\qquad c^2+e^2=1 .
\]
Take the differential $\omega$ and the polynomials $T,b$
of Section~\ref{sec:field}. Suppose $|G|\le10$ and the
coefficients of $A_1,A_2$ and those
of $T(x)$ have absolute value at most ten. No chord or reference
conditions are needed. More generally, the proof allows any
polynomial differential $\omega$ of degree at most four whose coefficients in $U,W$ have absolute
value at most $10^4$ and whose periods $\oint\omega/(QK)$ vanish
identically on the full central ovals. The displayed representative
satisfies both conditions by expansion, half-turn symmetry and
exactness of $dK/(QK)$ on each oval.

Keep $T,b$ and the rotation fixed. Here $t$ varies in place of
$\epsilon$. Let $0<\delta\le10^{-20}$. Write the perturbations as
$K_t=K+tP$ and $\omega_t=\omega+t\eta$, where $P$ is a linear
form and $\eta$ is any polynomial differential through
degree four. Bound the absolute values of their monomial
coefficients in $U,W$ by $\delta^{-1}$, and take
$0<|\gamma|\le\delta^{-1}$. Use
\[
 g_t=\log Q+\nu\log K_t,\qquad F_t=g_t+t\log L,\qquad
 \sigma=t\gamma .
\]
The tangency height $f_\tau$ always refers to $f=g_0$ for the
centered data. Denote the right side of \eqref{mix} by $M(s)$,
with the six linear terms understood as the total period
derivative in the direction $(P,\eta)$.

\begin{lemma}\label{lem:mixbound75}
For $\delta\le s\le10^{-10}$ and $0<t<\delta^{20}$ the
counterclockwise first return exists at the mark $F_t=f_\tau+s$
near the centered oval. If $\Delta F_t$ is the final minus
initial energy and $R(s)=\Delta F_t/(\sigma t)-M(s)$, then
\[
                   |R(s)|<\delta,\qquad |R'(s)|<\delta .
\]
One can instead keep the initial point on the centered level
$f=f_\tau+s$ and measure the same energy difference. Either
convention works on any fixed ray from a point of norm at most
$0.1$, including the upward vertical from $(x_\tau,0)$ in the
$(x,y)$ plane. Throughout the traversal the radial departure
from the centered oval on each ray is at most $\delta^2$.
\end{lemma}

\begin{proof}
At $(x,y)=(0,-d)$ we have $Q\ge0.9324$ and $K\ge0.1212$.
Hence
\[
  0.929<0.9324(0.1212)^{0.0014}
       \le \exp f_\tau \le 1-d^2<0.9375 .
\]
On all the centered levels in the lemma and at tangency,
$Q\ge \exp f>0.929$ and $K>1-13(0.071)=0.077$.
The norms of these points are below $0.267$, and
$x_\tau^2<0.071-0.25^2<0.01$.
The disk of radius $0.2$ about the origin is strictly inside
each oval since there $\exp f\ge0.96(0.48)^{0.0014}>0.95$.
At the contact point $a=(x_\tau,-d)$, we have $f_x(a)=0$
and $0<f_y(a)<1$. Positivity follows from concavity and
$f(0,0)>f_\tau$. The upper bound follows from
\[
  |\nabla f(a)|\le 2(0.267)
       \big(1/0.929+0.0014\cdot13/0.077\big)<1 .
\]
The supporting tangent plane gives $s\le f_y(a)L$ everywhere
on the centered oval. In particular $L\ge\delta$.

Fix a real $s$ in the stated band. Write $(U,W)=o+r v(\theta)$,
where $|o|\le0.1$ and $v=(\cos\theta,\sin\theta)$.
The centered level has a unique radius $r_*(\theta)$ between
$0.1$ and $0.4$. Since $\nabla^2 f\le-2I$ inside the central
ellipse and $f(o)>f_\tau+s$, Taylor's inequality from $r_*$ to
zero gives $f_r(r_*)<-r_*<-0.1$.

We invert $F_t=f_\tau+s+E$ at each real angle for complex
$|t|\le\delta^6$ and $|E|\le\delta^3$.
On $|r-r_*|\le\delta^2$ the point has norm below $0.3$,
and the real parts of $Q,K,K_t,L$ exceed $0.9,0.07,0.07,\delta/2$,
respectively. Indeed $Q,K,L$ change by at most
$\delta^2,8\delta^2,\delta^2$, respectively, and $|tP|\le\delta^5$.
Use the principal logarithms. On this disk
\[
 |F_t-f|\le10^3\delta^5,\quad
 |(F_t-f)_r|\le10^5\delta^5,\quad
 |f_{rr}|\le10^5,\quad
 |\nabla g_t|,\ |\nabla F_t|\le 2 .
\]
For the first two bounds use $|\log L|\le3/\delta$,
$|\nabla L|=1$, $|\nabla P|\le2/\delta$ and
\[
  \nabla\log K_t-\nabla\log K
       =t\big(\nabla P/K_t-P\nabla K/(K K_t)\big).
\]
The remaining bounds follow from $|\nabla Q|\le0.6$,
$|\nabla K|\le7.8$ and $|Q_{rr}|\le2$, $|K_{rr}|\le26$.

The map
\[
 r\longmapsto r-\frac{F_t-f_\tau-s-E}{f_r(r_*)}
\]
has derivative of modulus below $1/2$ and moves its center
by at most $10(\delta^3+10^3\delta^5)<\delta^2/2$.
Its fixed point $\rho(\theta,E,t)$ is periodic in angle and
holomorphic in $(E,t)$. At the fixed point $|(F_t)_r|>0.05$,
so implicit differentiation gives $|\rho_E|\le20$ and
$|\rho_\theta|\le20$ using $|r|<0.5$.

Put $\tau_t=T/(QK_t)$. In the coordinates $(\theta,E)$ write
\[
 \frac{\omega_t+t b\,dx}{QK_t}-\tau_t\,dg_t
     =n_t\,d\theta+(u_t-\tau_t)\,dE .
\]
Both $n_t$ and $u_t$ have modulus below $10^{12}$ there.
Indeed each polynomial coefficient function of $\omega_t$
is bounded by $15(10^4+1)$, while $|T|,|b|\le60$.
Division by $QK_t$ costs a factor below $16$, and the
coordinate derivatives of $o+\rho v$ have norms below $21$.
In these coordinates $\alpha/(QK_t)=(1-t\gamma u_t)dE-
t\gamma n_t\,d\theta$. Thus \eqref{id} gives exactly
\[
       \frac{dE}{d\theta}=t\gamma\,N,\qquad
       N=\frac{n_t}{1-t\gamma u_t},\qquad |N|\le 2\cdot10^{12}.
\]
In particular the angular component of the real field cannot
vanish in this chart, since the coefficient of $dE$ in
$\alpha/(QK_t)$ is $1-t\gamma u_t$.

To include offset derivatives, start at angle $\theta_0$ with
$E=\zeta$, $|\zeta|\le\delta^3/4$. For a fixed centered starting
point use instead $E=\zeta+(F_t-f)$ evaluated at
$r=\rho(\theta_0,\zeta,0)$. In either case $|E|<\delta^3/2$
initially. The change of $E$ in any part of one turn is at most
$4\pi\,10^{12}\delta^5<\delta^3/2$. Thus continuation gives
the whole turn in the chart and holomorphic dependence on
$(t,\zeta)$ by the local analytic ODE theorem. At real parameters
the angle is strictly monotone in the chosen time direction
and the return is the first one on the ray. The radius bound
follows from the inversion disk.

Integrate $N$ along this solution over the turn and call the
result $A(t,\zeta)$. We have $|A|<10^{14}$ and
$\Delta F_t=t\gamma A$. At $t=0$ the integral is the
vanishing full period, so $A(0,\zeta)=0$ also for complex
$\zeta$ by analytic continuation. For real $\zeta$,
\[
                   \partial_t A(0,\zeta)=M(s+\zeta).
\]
Indeed the derivative of $\int n_t(\theta,\zeta)\,d\theta$
at constant energy is the sum of the cut contribution $B$
and the derivative in $(P,\eta)$. When only $(K,\omega)$
vary, the $dg_t$ term vanishes on the moving levels of $g_t$.
The denominator and the change in energy along the solution
contribute
\[
 \gamma\int_{\theta_0}^{\theta_0+2\pi}
 \left[n_0 u_0+(\partial_E n_0)
       \int_{\theta_0}^{\theta}n_0(\beta,\zeta)\,d\beta\right]d\theta
     =\gamma H(s+\zeta).
\]
Here the outer integrand uses $E=\zeta$. This is the second
return coefficient for the equation with $t=0$ and independent
$\sigma$, namely $E'=\sigma n_0/(1-\sigma u_0)$.
Changing the section conjugates that return by an energy map
equal to the identity at $\sigma=0$. Its quadratic coefficient
is unchanged since its linear coefficient vanishes identically.
An initial energy derivative in $t$ multiplies
$\int\partial_E n_0\,d\theta=0$.

Cauchy's estimate in $t$ and summation of the geometric
tail give, for $0<t<\delta^{20}$,
\[
  \left|\frac{A(t,\zeta)}{t}-\partial_t A(0,\zeta)\right|
                   \le 2\cdot10^{14}\,t\,\delta^{-12}.
\]
For small real $\zeta$ the expression inside the absolute value is
$R(s+\zeta)$ by local uniqueness of the radial inversion and the
traversal starting at the prescribed mark. At $\zeta=0$ this bounds $|R(s)|$. Cauchy's estimate in
$\zeta$ gives $|R'(s)|\le8\cdot10^{14}\,t\,\delta^{-15}$.
Both bounds are below $\delta$. No lower bound on $|\gamma|$
enters the estimates.
\end{proof}

\section{Existence and hyperbolicity}
\label{sec:proof}
\begin{proposition}\label{prop:existence}
At the fixed parameter of Theorem~\ref{thm:main}, each of the
59 refined first-order brackets and 16 full-oval windows
contains exactly one fixed point of the indicated return.
They yield 75 distinct hyperbolic limit cycles.
\end{proposition}
\begin{proof}
Take $\delta=10^{-50\,000}$. We have
$\epsilon=\delta^{1000}<\delta^{20}$.
The geometric inequalities and critical-level gaps for
Proposition~\ref{prop:exteriorquant} and
Lemma~\ref{lem:mixbound75} are checked in
\texttt{lowcheck.py} and \texttt{plane.py}.
The latter bounds the absolute value of each correction scalar by
$10^{16}$, each base entry by six, and gives $0<\gamma<1$.
In $U,W$, the sum of absolute monomial coefficients in both
components of $\omega$ is at most
$2(10+30+90)+3\cdot20\cdot4/2+10\cdot52=900$.
For $\omega_1$ the sum is below $2(1+3+27)10^{16}$.
Rotation costs at most $2^{k+1}$ on a form of degree $k$,
so coefficients below $10^{22}$ suffice in both systems. Every first-order interval has
$|h|>10^{-20608}$. The critical-level gaps exceed $\delta$,
including the short-chord gaps of more than $10^{-50}$.
The bounds at the ends apply throughout a bracket by
monotonicity of the level label.

Write $D(F)=(\mathcal P(F)-F)/\sigma$ and
$J(F)=I(h)/h$, where $F=\log|h|/m$.
By \eqref{eq:exteriorC1}, $D$ and $J$ differ by less
than $\delta$ in value and derivative. Replacing $I/|h|$
by $J$ for $h<0$ reverses both endpoint signs. All 59
refined first-order brackets have endpoint magnitudes larger
than $\delta$, so $D$ has a zero inside each.
In the ten low and 24 chord brackets the lower bound
on $|J'|$ exceeds $\delta$. For the other 25 use
\[
 |D'(F)|\ \ge\ m|I'(h)|-(m+1)\delta
                \qquad\text{at any zero of }D.
\]
Indeed, $J'=m(I'-J)$ and $|J|<\delta$ there. The bounds
$10^{-5}$ for eight middle brackets and $4\cdot10^{-15}$
for seventeen later ones make the right side positive.
In each of these 25 brackets $I'$ has a fixed sign by continuity.
At every zero of $D$ the error in replacing $D'$ by $mI'$
is at most $(m+1)\delta$. Thus in each of the 59 brackets
all zeros of $D$ are simple with the same crossing direction.
They are finite in number by compactness and the nonzero
endpoint signs. Consecutive simple zeros would cross in
opposite directions, proving uniqueness.

For the uncut central ovals, \eqref{eq:close16} already
includes the perturbation error. The sixteen separate windows
of Section~\ref{sec:fulltest} each give a unique simple zero of
$\mathcal P(F)-F$. All these returns traverse an oval once.

On either kind of section the coordinate $F$ is regular.
A simple zero of $\mathcal P(F)-F$ gives
$\mathcal P'(F)\ne1$. First returns are local analytic
diffeomorphisms with positive derivative
\cite[Sec.~3.4]{perko}. Reversing time replaces the derivative
at the fixed point by its reciprocal. The orbit is therefore
hyperbolic for the actual flow. It is also isolated. In one
time direction the return contracts a small section interval
toward the fixed point. If another periodic orbit met this interval, it
would contain a sequence of iterated marks converging to the
fixed point. By compactness it would contain the fixed point
itself, contradicting uniqueness of solutions. Flow boxes along the orbit give an open neighborhood
with the same exclusion property.

Finally, the signs of $K,L$, the single section crossings and
the distance from the cut separate the closed traversals as
shown at the end of Section~\ref{sec:exteriorquant}. For the
uncut central orbits take a common ray. Each is a radial graph
and meets that ray once. The change of coordinates in
\eqref{field75} maps each closed orbit diffeomorphically into
the physical plane and preserves the return multiplier.
This gives $44+6+9+16=75$ distinct hyperbolic limit cycles.
\end{proof}

\section{Confinement of arbitrary periodic orbits}\label{sec:clearance}

The returns in Proposition~\ref{prop:existence} start on prescribed
sections. An arbitrary periodic orbit need not a priori reach one of
those sections or even stay in the chart $Z\ne0$. We first confine
every such orbit to one of four regions. The very small but nonzero
ellipse integral $\mathcal B_+$ of Section~\ref{sec:calibration}
is essential here.

Write $r^2=x^2+y^2$, $\rho=\omega^*+\epsilon b\,dx$,
$H=QK^*-\sigma T$ and $E=f_\epsilon^*$ wherever $E$ is defined.
Thus $\alpha=K^*dQ+\nu Q\,dK^*+\epsilon H\,dL/L-\sigma\rho$.
In the upper-bound argument, $\iota$ denotes the sign of $L$.

\begin{lemma}[Clearance]\label{lem:clearance}
Every nonconstant periodic orbit stays in one open half-plane
$Z>0$ or $Z<0$. Its auxiliary image $\Gamma$ satisfies
\[
             Q>10^{-25},\qquad |L|^{m\epsilon}Q^m|K|>10^{-17\,801}.
\]
On $\Gamma$ the functions $K,K^*,H$ have the same constant sign,
and $|K|,|K^*|,|H|,e^{mE}$ all exceed $10^{-17\,802}$.
Moreover $|L|>10^{-25/\epsilon}$ and the length of $\Gamma$ is at most $24$.
\end{lemma}

\begin{proof}
The detailed scalar bounds and their checks are in
\texttt{After75/escape/}. We give the argument, including the
estimates for portions of the orbit close to the cut.

\paragraph{A barrier in the polynomial plane.}
Put $V=(x,L)$ and $D=\alpha(V)$, so $\dot X=-Z^4D$.
For $r\ge1$ we have
\[
 -K^*>.02r^2,\qquad dQ(V)\le-1.48r^2,\qquad dK^*(V)<0 .
\]
For the last inequality, in the norm $\sqrt{pU^2+qW^2}$
the point $(x,y)$ has norm at least $r$ and the shift $(0,d)$
has norm less than $.94$. The linear correction to $K$ has
gradient smaller than $2\cdot10^{16}\epsilon$. The degree-four
part of $\omega$ annihilates $(x,y)$ and $xb+T$ has degree
at most three. Thus the coefficient bounds of Section~\ref{sec:proof}
give $D\ge(.02\cdot1.48-2000\epsilon)r^4>.029r^4$.
In particular $\dot X<0$ also on $Z=0$, by taking the limit in
\eqref{field75}.

In $r\ge1$ put
\[
 B=(r^2-1)(-K^*)^\nu,\qquad
 b_0=\epsilon(10^9-10^8\arctan|X|).
\]
Adjoin $Z=0$ to the set $r\ge1,\ B\ge b_0$. All points of $Z=0$
are interior points, since $B$ diverges there. On the boundary
$B=b_0$ we have $4\cdot10^8\epsilon<r^2-1<2\cdot10^9\epsilon$,
$0<H<1$, $|\nabla B|<5$ and $|\rho|<1000$.
Along a trajectory the boundary test uses
\[
 \frac{dB}{dX}
 =\frac{\epsilon L H B_x+\sigma L^2(\rho_x B_y-\rho_y B_x)}{D},
\]
where $\rho_x,\rho_y$ are form coefficients. For $|X|\ge1$
we have $|x|\ge|L|$ and $|x|>1/4$, so $B_x$ has the sign
of $x$. The first term then contributes nonnegatively to
$dB/d|X|$. For $|X|\le1$ its absolute contribution multiplied
by $1+X^2$ is at most $1000\epsilon$. Since $(1+X^2)L^2<4$
on the boundary, in the direction of increasing $|X|$
\[
 (1+X^2)\frac{d(B-b_0)}{d|X|}
 \ge(10^8-1000-4\cdot1000\cdot5/.02)\epsilon>0.
\]
Either outward direction works at $X=0$. If an orbit reached
this set, choose the time direction increasing $|X|$. It could
neither leave the set nor reverse that increase, precluding
periodicity. Hence $Z$ has constant nonzero sign and $r<1.001$.

\paragraph{Length and a vanishing integral.}
Traverse $\Gamma$ once in forward time. It is a regular Jordan
curve by uniqueness of solutions. Its length inside any
axis-parallel rectangle of width $a$ and height $b$ is at most
$6(a+b)$. Indeed the horizontal velocities at transverse
intersections with a generic vertical line alternate in sign,
by alternation of entry into and exit from the Jordan interior.
The components of $L(-\alpha_y,\alpha_x)$ are polynomials
of degree at most five, and the rescaling of the velocity has
constant sign. Thus between successive intersections there is
a root of a polynomial of degree at most five. The same bound
of six intersections holds on horizontal lines. Integrating
the counts bounds the total variation of each coordinate,
giving the length estimate. The square of side $2.002$ gives length below $30$.

Put $\ell=|L|$, $w=\ell^{m\epsilon}$ and $z=\max(Q,0)$.
Use the function and one-form
\[
 J=wz^{m-1}H,\qquad
 R=z^{m-2}\big[Q(\rho-\nu\,dT)-(1-\nu)T\,dQ\big].
\]
Across both conics $J$ is continuously differentiable. The product
rule gives $dJ=mwz^{m-1}\alpha+m\sigma wR$, hence
\begin{equation}\label{eq:clear-period}
                     \oint_\Gamma wR=0.
\end{equation}
On $r\le1.001$ the coefficient bounds give $w<2$,
$|R|\le10^4z^{m-2}$ and $|J-wz^mK|<10^{18}\epsilon$.
Along the orbit $\alpha=0$, so the length bound gives
$\operatorname{osc}_\Gamma J<10^9\epsilon$.
If $wz^m|K|\le10^{-17\,801}$ anywhere, then $|J|<g=10^{-17\,800}$
everywhere. We derive a contradiction under this last hypothesis.

\paragraph{Passages along the ellipse.}
Take $k=10^{-6}$ and $u=10^{-16\,200}$. Remove the positive
speed factor $Z^2$ and put $C=K^*dQ+\nu Q\,dK^*-\sigma\rho$.
Then $|C|<100$ and
\[
              x'=-C_y-\iota\epsilon H/\ell,\qquad y'=C_x .
\]
Where $Q\ge .001,\ |K|\ge k$ we have $|H|\ge Q|K|/2$
and $w<2g/(kQ^m)<.1$. Since $(\epsilon^2)^{m\epsilon}>1/2$,
this forces $\ell<\epsilon^2$ and
\[
        |x'|>10^{10},\qquad \operatorname{sign}x'
        =-\iota\operatorname{sign}K .
\]
The orbit must meet $|K|\le k$. Otherwise $K>k$ would give
$Q>.02$ and monotone $x$. For $K<-k$, the region $Q\le .001$
has $D>0$ by the barrier estimates extended to $r^2\ge .999$
(\texttt{clearance.tex}). The orbit cannot stay there or
wholly in $Q\ge .001$. At $Q=.001$ the bound on $x'$ gives
$\operatorname{sign}Q'=-\iota\operatorname{sign}x$.
Each passage through $Q>.001$ would therefore cross $x=0$
with $\ell<\epsilon^2$, where $K>0$.

In the band $|K|\le k$ one has $Q>.02$. Where also $\ell\le2u$,
factor $K(x,-d)$ to obtain for the nearer cut root $x_j$
\[
             |x-x_j|\le |K(x,-d)|\le |K|+30\ell .
\]
In these two disjoint neighborhoods $|K_x|>1$ and
$|C_x-\nu QK_x|<4k$. Thus $\ell'=\iota C_x$ has opposite
strict signs at the two ends of the band. At $|K|=k,\ \ell\le u$,
the term $K_x x'/(\iota C_x)$ dominates $\iota K_y$ in
$dK/d\ell$ and has sign $-\operatorname{sign}K$.
Following the orbit in the direction of increasing $\ell$
therefore keeps it in the band until $\ell=u$.

In the band with $\ell\ge u$ we have $|w-1|<10^9\epsilon$,
so $|K|<4g/.02^{736}<u/100$. Radial projection
$(x,y)\mapsto (x,y)/\sqrt{1-K}$ moves each point by less
than $u/10$. The projection stays on the same side of the
cut and travels clockwise, since
\[
 \left|xy'-yx'+2\nu Q(1-K)\right|<u,\qquad
                         2\nu Q(1-K)>10^{-5}.
\]
It cannot make a whole turn on that side. Each maximal passage
in $\ell>u,\ |K|\le k$ thus ends at $\ell=u$ in opposite
root neighborhoods. It projects onto the whole ellipse arc
except for two end pieces of total length $<10^3u$, using
$|dx/dy|<30$ there. There are between one and six passages,
by the preceding argument and the horizontal intersection bound.
Transverse intersections persist on a nearby generic line.

\paragraph{The contradiction.}
On each passage $wR$ differs by less than $u$ from
$R_0=Q^{m-1}\omega-\nu\,d(Q^{m-1}T)$.
Joining the passage to its projection by straight segments
sweeps area at most $40u$ counted with multiplicity, by the
two length bounds. Since $|R_0|<10^4$, $|dR_0|<10^8$,
Stokes' theorem gives an error below $10^{15}u$ in replacing
the passage integral by $-\mathcal B_\iota$. The minus
sign comes from the clockwise orientation.

For the remaining pieces use $h_0=10^{-24}$. Where
$|K|\ge k$ and $Q\le h_0$, we have $|wR|\le2\cdot10^4 h_0^{733}$.
Where $Q\ge h_0$ and $|K|\ge u$ we have
$|wR|\le 2\cdot10^4g/(Q^2|K|)$.
Inside the band with $\ell\le u$, the root neighborhoods give
length $<10^3u$ for $|K|\le u$. On each shell
$a\le |K|\le10a$ for $a=u,10u,\ldots,k/10$, the same rectangle
estimate gives length $<10^3a$. This cancels the factor $1/a$ in
the bound on $|wR|$. The total remaining integral has magnitude at most
\[
  30\cdot2\cdot10^4\big(h_0^{733}+g/(h_0^2 k)\big)
             +2\cdot10^7u+16\,194\cdot10^{11}g<10^{-16\,150}.
\]
But $\mathcal B_-=-\mathcal B_+$ by cancellation on the full
ellipse, and $|\mathcal B_\iota|>.99\cdot .9^{735}10^{-16\,000}
>10^{-16\,100}$. Even one passage outweighs all errors, and
all have the same sign. This contradicts \eqref{eq:clear-period}.

We have proved $wz^m|K|>10^{-17\,801}$. In particular $Q>0$.
The other bounds follow from $w<2$, $|K|<15$, $735<m<736$
and $|K^*-K|,|H-QK|<10^{17}\epsilon$. The rectangle bound
in the square of side two gives length at most $24$.
\end{proof}

\section{The exact count inside the ellipse}\label{sec:central}

In $K>0$ we must treat both the center and the tangency, where
regular return estimates alone leave open the possibility of
additional cycles. Put
\[
 A_\tau=(x_\tau,-d),\qquad \delta=10^{-50\,000},\qquad
 \eta=10^{-10\,000}.
\]
The tolerance $\delta$ controls errors in the returns.
The larger number $\eta$ separates clipped ovals from full
ovals by a band in which we will exclude periodicity directly.

\begin{proposition}\label{prop:central}
Exactly $60$ nonconstant periodic orbit images lie inside
the ellipse. Of these, $38$ are above the cut and $22$ below.
\end{proposition}

For the proof, let $\Gamma$ be any periodic orbit in $K>0$.
By Lemma~\ref{lem:clearance} and the coefficient bounds,
$|\Theta|<10^{35\,700}$ and $|f^*-f|<10^{18\,000}\epsilon$
on $\Gamma$. Integrating \eqref{id} gives
\begin{equation}\label{eq:centralosc}
               \operatorname{osc}_\Gamma E<10^{36\,000}\epsilon .
\end{equation}
The Hessian satisfies $\nabla^2 f\le-2\mathrm{Id}$, and
$.4<f_y(A_\tau)<1$ by the radial derivative and the bounds
of Section~\ref{sec:mixbound75}. Since $f_x(A_\tau)=0$,
\begin{equation}\label{eq:tangent-plane}
          f(w)-f_\tau\le f_y(A_\tau)L(w)-|w-A_\tau|^2 .
\end{equation}
We use $w$ for a point of the auxiliary plane.

\subsection{From full ovals to the center}

Let $o_\epsilon$ be the perturbed equilibrium near the origin.
We count all periodic orbits \emph{meeting} the translated disk
\[
   D_\epsilon=o_\epsilon+\{w:K(w)>0,\ f(w)\ge f_\tau+\delta\}.
\]
The shift has size at most $10^{22}\epsilon$. If $E>f_\tau+2\eta$
at any point, then $f>f_\tau+\eta$ there, since $|L|<2$.
That point is in $D_\epsilon$ by the shift bound and
$|\nabla f|<2$ near this superlevel set.
The supporting estimates for the disk are in
\texttt{After75/wider/README.md} and \texttt{RETURN.md}.

\paragraph{Sign up to the center.}
Write $F_c=-f_\tau$, $u=\sqrt s$ and $g(u)=M(u^2)/(2\pi)$.
To control the ordinary return coefficient on $0\le u\le\sqrt{F_c}$,
remove the center zero, then the small Taylor coefficients at contact.
For the degree-$15$ Taylor polynomial $P_{15}$ at zero of
$g(u)/(F_c-u^2)$, put
\[
       R(u)=u^{-16}\big(g(u)/(F_c-u^2)-P_{15}(u)\big).
\]
Both endpoint singularities are removable. At the center the mean
defining $g$ vanishes and is even in $\sqrt{F_c-u^2}$, since
negating the radius shifts the angle by $\pi$. At contact use
the analytic continuation in $u$ of Section~\ref{sec:fulltest}.

The program \texttt{checkwide.py} verifies the bounds
\[
 R<-1110,\qquad |R|<1.17\cdot10^6,\qquad
 |R'|<2.89\cdot10^7.
\]
The proof in \texttt{README.md} continues $R$ to a Bernstein
ellipse of parameter $1.3$ with bound $10^{64}$. It uses an
angular contour shift with a residue near contact and the real
angular contour farther away. The program interpolates at the
$720$ Chebyshev roots and bounds the tail and its derivative
by summing the corresponding geometric majorants.

For $u\ge10^8a_*$, the coefficients in
Section~\ref{sec:fulltest} give $|P_{15}(u)|<u^{16}$. Thus
$g<-999u^{16}(F_c-u^2)$ for $u<\sqrt{F_c}$ in this range.
For $3a_*\le u\le10^8a_*$ the degree-$16$ Taylor
polynomial of $g$, divided by $u^{16}$, differs by less than
five from $-S T_{16}(u/a_*-1)/u^{16}$, which is below $-32$.
Indeed $T_{16}(x-1)/x^{16}$ increases for $x\ge3$ by factoring
over its roots. By the bounds on $R,R'$, the remaining error
after division by $u^{16}$ is below one. On $2a_*\le u\le3a_*$
the degree-$23$ comparison of Section~\ref{sec:fulltest} gives
negativity directly, using $T_{16}(z)\ge z^{16}$ for $z\ge1$.

\paragraph{Actual returns.}
On a ray of unit direction $v_0$ from $o_\epsilon$, label a
mark $o_\epsilon+r v_0$ by $s=f(r v_0)-f_\tau$. For
$\delta\le s\le F_c-10^{-45}$ the counterclockwise return
exists and $\Delta E/(\sigma\epsilon)$ differs from $M(s)$
in value and $s$ derivative by less than $\delta$.
Here is the extension of Lemma~\ref{lem:mixbound75} to this
larger range. The centered radius exceeds $10^{-23}$ since
$-f(r v_0)<2r^2$, and $-f_r\ge2r$. The same radial inversion
on disks of radius $\delta^2$ therefore works with the reciprocal
slope bounded by $10^{23}$. Varying $\epsilon$ to a complex
parameter $\xi$ with $|\xi|\le\delta^6$, the origin shift
is at most $10^{22}|\xi|$ and the angular equation has
$|dE/d\theta|\le2\cdot10^{35}|\xi|$. The return stays in the
chart. Since its first variation vanishes, translating the
section leaves the quadratic displacement coefficient unchanged.
Cauchy's estimate gives error at most
$2\cdot10^{37}\epsilon\delta^{-12}$ in the normalized return,
and differentiating in the label costs at most $4\delta^{-3}$.

On this band $M<-10^{-400}$ for $u\ge2a_*$. For $u<2a_*$
use $z=u/a_*-1$. The comparison in
Section~\ref{sec:fulltest} gives errors below $.005$ in both
value and $z$ derivative of $-\Delta E/(2\pi\sigma\epsilon S)$
against $T_{16}(z)$. Every zero lies in $|T_{16}|<.005$,
which has $16$ components in $(-1,1)$, all in the allowed
band. On each $|T'_{16}|>15$. There is precisely one zero
per component, by the endpoint signs and monotonicity.
These closed radial graphs stay in $D_\epsilon$ since
$s>(.003a_*)^2$ at the marks and the radial deviation is
at most $\delta^2$.

For the remaining radii it suffices to treat $0<r\le10^{-20}$.
The linear part of $\alpha$ at $\epsilon=0$ in the principal
axes is $-2\operatorname{diag}(1+\nu p,1+\nu q)$. A contraction
about the origin gives $o_\xi$ and the shift bound above.
In polar coordinates centered at $o_\xi$, the equation is
$dr/d\theta=rN$ with $|N|<2$. Thus $C_0(\xi,r)=\Delta r/r$
extends holomorphically through $r=0$ with $|C_0|<10^6$
for $|\xi|\le10^{-30}$, $|r|\le10^{-20}$.
At positive radius the coefficient of $\xi^2$ is
$\gamma M(s)/(r f_r(r v_0))$ and both lower coefficients
vanish. Using $-f\ge r^2$, $-f_r<4r$, $s>.06$,
$\gamma>.2$ from the rational input and the
sign bound near the center gives
\begin{equation}\label{eq:center-factor}
 \frac{C_0(\epsilon,r)}{\epsilon^2}\ge
             10^{-8}-2\cdot10^{96}\epsilon>0
\end{equation}
by Cauchy's estimate, also at $r=0$ by continuity.

Along each ray up to the disk boundary and $\delta^2$ beyond
it, all crossings have the same strict direction, by the
radial coefficient of $\alpha$ in the two estimates above.
Suppose a periodic orbit meets the disk and follow the return
from a meeting point. If the returned point were different,
the segment joining the two marks would meet the orbit twice
with no change of crossing direction, impossible for a Jordan
curve. Thus every orbit meeting the disk is a closed radial
graph. Counting on a common ray gives exactly $16$.

\subsection{Exclusion at tangency}

Suppose $|E-f_\tau|\le2\eta$ anywhere on $\Gamma$.
Then $|f-f_\tau|\le4\eta$ throughout. For the lower bound
use \eqref{eq:centralosc} and $|L|<2$. For the upper bound
use $|\epsilon\log|L||<10^9\epsilon$ if $|L|\ge\epsilon$,
and \eqref{eq:tangent-plane} otherwise.
The detailed estimates below are in
\texttt{Next106/transition/fixed.md}.

\paragraph{Below the cut.}
By \eqref{eq:tangent-plane} the orbit and its interior are
in the ball of radius $2\sqrt\eta$ about $A_\tau$.
Write $f_w(x)=f(x,-d)$. The formula for $C'$ in
Lemma~\ref{lem:cap} gives at $A_\tau$
\[
 [d\psi]_{dx\wedge dy}
   =-\tfrac34 c_3\sqrt{-f_w''(x_\tau)/2}\ f_y(A_\tau).
\]
Here $c_3<-10^{-330}$ by the short-chord coefficient check.
Both the spatial and perturbation derivatives of
$[d\Theta]_{dx\wedge dy}$ are bounded by $10^{100}$ in this
ball. Thus $d\Theta$ is strictly positive throughout it.
Stokes' theorem contradicts $\oint_\Gamma\Theta=0$.

\paragraph{Above the cut.}
On the orbit $r>.2$, $f_r\le-2r$ and the positive part of
$\epsilon L_r/L$ is at most $\epsilon/d$. Hence the radial
coefficient of $dE-\sigma\Theta$ is negative. The angle
is strictly monotone and winds once by simplicity. Traverse
the orbit counterclockwise, writing it as a graph
$s(\theta)=f-f_\tau$. Start on the upward vertical at
$\theta_0$ and put $s_0=E(\theta_0)-f_\tau$.
Let $s_c(\theta)$ describe the oval of offset $s_0$ with
each radius shortened to the cut if necessary.

Set $B_0=10^{100}$. Then $|s-s_c|\le B_0\epsilon$.
Indeed on this small band $|\Theta|$ and
$|(f^*-f)/\epsilon|$ are below $10^{25}$. Where
$L\ge\epsilon$, integrate \eqref{id} and bound $\log L$.
Where $L<\epsilon$, the radial distance to the cut is
less than $2\epsilon$, and $s\ge s_0-10^{28}\epsilon$.
Thus clipping allows an estimate even where
$|\epsilon\log L|$ is much larger than $\epsilon$.

To compare the two graph integrals to first order, write
$\Theta_\xi=dJ_\xi+N_\xi\,d\theta$ in $(\theta,s)$ coordinates,
using $\xi$ in place of $\epsilon$ and $\sigma=\gamma\xi$.
Take $J_\xi$ to be the integral of the $ds$ coefficient
from $0$ to $s$. Both functions are periodic. They and
$G_\xi=(g_\xi-f)/\xi$, with $g_\xi=\log Q+\nu\log(K+\xi K_1)$,
extend smoothly through $\xi=0$. Their derivatives through
order two in $s,\xi$ are bounded by $B_0$ on this band
by the complex domain of Section~\ref{sec:ordinary75}.
On the ordinary oval of offset $\eta$ the first variation of
the graph at fixed initial energy is
\[
  Y(\theta)=\gamma\int_{\theta_0}^{\theta}
       \psi\big|_{s=\eta}-G_0(\theta,\eta)-\log L(\theta,\eta).
\]
It is periodic since the full period vanishes. Hence
\[
 M(\eta)=\int_{\theta_0}^{\theta_0+2\pi}
 \left(\left.\partial_\xi N_\xi\right|_{\xi=0}
                     +Y\,\partial_s N_0\right)(\theta,\eta)\,d\theta ,
\]
by differentiating the return integral. The exact term has
zero first variation at the endpoints.

Where $L(\theta,\eta)>\sqrt\eta$, there is no clipping
at offset $s_0$. Equation~\eqref{id} expresses
$(s-s_c)/\epsilon$ by the same three terms as $Y$,
now using $\Theta_\epsilon,G_\epsilon,L$ on the orbit.
The partial integrals differ by at most $100B_0\eta$,
using the endpoint values of $J$ and the integral of $N$.
The logarithms differ by at most $10B_0\sqrt\eta$.
The remaining angles have total length at most $100\eta^{1/4}$
by \eqref{eq:tangent-plane}. On them $|Y|\le20B_0$ and
$|s-s_c|/\epsilon\le B_0$. Consequently
\[
       \int |(s-s_c)/\epsilon-Y|\,d\theta
                                  <10^5B_0\eta^{1/4}.
\]
The exact terms vanish on the two closed graphs. Subtracting
their integrals and expanding $N_\xi$ to first order now gives
\[
    0=C_{\rm clip}(s_0)+\epsilon\{M(\eta)+R\},
              \qquad |R|<B_0^4\eta^{1/4}<10^{-400}.
\]
The clipped integral is zero for $s_0\ge0$. For $s_0<0$
it is $C(s_0)<0$, since $c_3<-10^{-330}$ dominates the
tail at $|s_0|\le3\eta$. Moreover $M(\eta)<-10^{-345}$
by the comparison with $T_{16}$ near $-1$.
This contradiction excludes the entire tangency band.

\subsection{Clipped ovals and the common section}

It remains to count orbits with $E<f_\tau-2\eta$ everywhere.
Set $A_\iota=A_\tau+(0,\iota\epsilon)$ in $(x,y)$ coordinates.
On the convex domain $Q,K^*>0$, $\iota L>0$, the function $E$
is strictly concave. Since $E(A_\iota)>f_\tau-\eta/2$,
\[
             dE(w)(w-A_\iota)\le E(w)-E(A_\iota)<-\eta .
\]
Subtracting $\sigma\Theta(w)(w-A_\iota)$ preserves the
strict sign. Thus the angle around $A_\iota$ is monotone,
winding once. The orbit crosses the vertical ray from
$A_\iota$ away from the cut exactly once.

At the crossing put $F=E$. Here $|L|\ge\epsilon$, so
$|f-F|<10^{18\,001}\epsilon$. On this ray at values
$f<f_\tau-\eta$ the outward derivative of $f$ is below
$-\eta/2$ by concavity from $A_\tau$. The mark lies within
$2\cdot10^{18\,001}\epsilon/\eta<\delta^{10}$ of the
nominal point $f=F$. Since $e^{mF}>10^{-17\,802}>\delta$,
this is the continued mark of Proposition~\ref{prop:exteriorquant}.
The returned mark is on the same ray, hence must coincide
with it. We may now count zeros using \eqref{eq:exteriorC1}.

\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Range of marks, $t=e^F$, $v=\sqrt{f_\tau-F}$ & $L>0$ & $L<0$\\
\midrule
$10^{-28}\le t\le .026$ & 2 & 2\\
$t\ge .026,\ v\ge .0021$ & 9 & 9\\
$6a_*\le v\le .0021$ & 4 & 4\\
$\sqrt{2\eta}\le v\le6a_*$ & 7 & 7\\
\midrule
Total on clipped contours & 22 & 22\\
\bottomrule
\end{tabular}
\end{center}

Clearance gives $t>10^{-28}$. The upper and lower limiting
tests are negatives of one another. We give the exclusions
for the upper sign convention, except where indicated.
All endpoint signs are strict. The details are in
\texttt{Next106/transition/central.md}.

\paragraph{First two ranges.}
Through $t=(1-1/p)/2$ the $F$ derivative of the upper
normalized integral is $-m\mathcal B_+/t^m+c(t)$ with
$-14\,000<c(t)<-13\,000$. The reference term decreases
from above $10^8$ at $t=1.546\cdot10^{-22}$ to below
one at $t=2\cdot10^{-22}$. Between these points the
integral exceeds $10^5$. Thus there is at most one zero
on each of the two remaining monotone intervals.
At $t=(1-1/p)/2$ the lower normalized integral exceeds
$8000$, and $I_-'(h)>3000$ from there through $.026$.
Indeed with $h_0=((1-1/p)/2)^m$,
\[
 I_-(h)>8000h_0+3000(h-h_0)\ge3000h .
\]
These value and slope margins exceed $\delta$, so
\eqref{eq:exteriorC1} transfers the exclusions to both returns.
See \texttt{After75/negative/RESULTS.txt} for the bounds. In the second row
Section~\ref{sec:interp} uses ten possible sign changes of
$I_-'(h)$ and the two endpoint signs to allow only the
nine known lower zeros and their upper counterparts.

\paragraph{Four intermediate pairs.}
The program \texttt{four.py} expands $C(-v^2)$ through
degree $151$, using $|c_k|\le(.008)^{-k}$. Divide both
the test and its $v$ derivative times $v$ by $c_{17}v^{17}$,
where $c_{17}>10^{-20}$. The omitted tails are below $10^{-12}$.
From $6a_*$ to $10^{-5}$ the normalized value is positive.
From $10^{-5}$ to $.0021$ the terms below degree $17$
cost at most another $10^{-12}$ in either test. The
remaining polynomials are $P(z)$ and $17P(z)+2zP'(z)$,
$z=(v/.001)^2$. On intervals of radius $.01$ about
$1,2,3,3.987$ the derivative signs alternate. On the
complement the value signs alternate. The resulting absolute margins
in value or $F$ derivative exceed $10^{-400}$ before
the passage to the actual return.

\paragraph{Seven shortest pairs.}
Put $\lambda=v/a_*$. Enclose
$10^{386}C(-v^2)/\lambda^3$ by two degree-seven polynomials
in $\lambda^2$, using the coefficient endpoints and the tail
$\pm10^{-17}$ of Section~\ref{sec:fixedchords75}.
Subtract $9\cdot10^{-5}$ from the lower one and add it to
the upper one. Both still change sign on all seven narrowed
intervals, so neither has any further root. Off the intervals
they have matching signs. Hence there
$|C(-v^2)|>9\cdot10^{-391}\lambda^3>\delta$ since
$\lambda>\sqrt\eta$. Within each interval the slope bound
of Section~\ref{sec:fixedchords75} gives uniqueness.

These exclusions together with existence in
Proposition~\ref{prop:existence} give the table. Adding
the $16$ full ovals on the upper side proves
Proposition~\ref{prop:central}.\hfill$\square$

\section{Detecting every orbit between the conics}\label{sec:detect}

Between the conics, $K<0<Q$, the unperturbed level
$f=M_p$ contains saddle connections.
A bound on the change of energy alone does not specify which
arcs of a near-critical level an orbit follows. We instead
determine which components of a slightly higher level lie
inside the orbit. This gives an area estimate valid all the
way to the critical level.

Write $\iota=\operatorname{sign}L$, put
$(U,W)=r(\cos\theta,\sin\theta)$ and let
$J=p+(q-p)\sin^2\theta$. Then
\[
 f=\log(1-r^2)+m^{-1}\log(Jr^2-1),\qquad f_{rr}<-2.
\]
The radial maximum is at $r_J^2=1-m(1-1/J)/(m+1)$,
with height $M_J$ increasing with $J$. There are two saddles
at $(\pm r_p,0)$ and two peaks at $(0,\pm r_q)$.
Recall that $f_i$ is the maximum on the outer interval of
the cut where $\operatorname{sign}W=i$. The checked ordering
is $M_p<f_+<f_-<M_q$, with successive gaps exceeding $10^{-4}$.

Below $M_p$ the open superlevel set is an annulus. The cut
divides it into two connected pieces. Between $M_p$ and
$M_q$ there are two disks, one for each sign $i$ of $W$.
The major piece, on side $\iota=i$, contains the peak.
If present, the minor piece has $\iota=-i$. At and above
contact the major piece is the full open disk.
All these pieces are connected by the cut geometry of
Section~\ref{sec:contours75}. At $M_p$ the open lobes have
closures meeting at the saddles.

\begin{lemma}[Detection by an area comparison]\label{lem:detect}
Let $F$ be the energy $E$ at any point of a periodic orbit
$\Gamma$ with $K<0$. Put
\[
 a=10^{-10\,000\,000},\qquad b_0=10^{-4\,000\,000},
 \qquad \eta=10^{-10\,000}.
\]
If $|F-M_p|>16b_0$, one of the pieces $D$ on side $\iota$
at threshold $f>F$ satisfies
\begin{equation}\label{eq:small}
              \left|\int_{\partial D}\psi\right|<10^{-1\,000\,000}.
\end{equation}
Above the saddle its sign of $W$ is that of the orbit.
The deficit $M_q-F$ exceeds $\eta$, as does $f_i-F$
in the minor case. For the annular half or the piece
containing a peak, the ray $U=0,\ \iota W>r_q$ intersects
$\Gamma$ exactly once.

If $|F-M_p|\le16b_0$, inequality \eqref{eq:small} holds
for one of the two open lobes on side $\iota$ at $M_p$
or for their union. In the last case add their two
counterclockwise boundary integrals.
\end{lemma}

\begin{proof}
Let $\Omega$ be the Jordan interior of $\Gamma$. The closed
ellipse intersects the cut and thus connects to infinity
outside $\Gamma$. The other half-plane and the exterior of
the circle also connect to infinity. Hence $\overline\Omega$
is contained in $\iota L>0,\ Q>0,\ K<0$. Neither $Q$ nor
$-K$ has a local minimum there. Their lower bounds from
Lemma~\ref{lem:clearance} hold on the whole closure. With
$\lambda=10^{-20\,000}$ the pointwise estimates
\eqref{eq:qsize} give
\[
 \|\psi\|_{C^1}\le\lambda^{-7},\qquad
 \|\Theta-\psi\|_{C^1}+\|f^*-f\|_{C^2}
       \le\epsilon\lambda^{-15}.
\]
The length bound and \eqref{id} give $|E-F|<10^{-49\,000\,000}$
on $\Gamma$. Since $|L|<2$, we have $f>F-b_0$ there.
Radial concavity rules out an interior minimum of $f$,
so the lower bound holds throughout $\overline\Omega$.
On the part of $\Gamma$ where $\iota L\ge a$ we also have
$f<F+b_0$. Integrating \eqref{id} around $\Gamma$ gives
\begin{equation}\label{eq:stokes-zero}
                 0=\oint_\Gamma\Theta=\int_\Omega d\Theta
\end{equation}
in counterclockwise orientation.

\paragraph{Components above the orbit's height.}
Take $F_1=F+4b_0$ off the saddle band and $F_1=M_p+32b_0$
in it. Every component of $\iota L>a,\ f>F_1$ in the region
misses $\Gamma$. It lies either entirely inside or entirely
outside. The same cut geometry holds with the shifted line
$\iota L=a$. Indeed, the four roots on it remain ordered
and the two outer intervals retain their signs of $W$.
On each interval $f_{xx}<-2$. The maximizing abscissa moves
by at most $\lambda^{-3}a$ using the Hessian bound of
\eqref{eq:qsize}, so each cut height changes by less than $b_0$.

\paragraph{Why at least one component is inside.}
Consider the zeros of $B=dE-\sigma\Theta$ in $\overline\Omega$.
Its coefficient vector is related to the field by a fixed
rotation and a factor of constant nonzero sign.
Where $\iota L\ge a$, a zero satisfies
$|df|<10^{-38\,000\,000}$ by the size bounds and $\epsilon/a$.
Radial concavity gives $|r-r_J|\le |df|/2$. From
\[
 f_\theta=\frac{2(q-p)r^2\sin\theta\cos\theta}{m|K|}
\]
we have $|\sin\theta\cos\theta|<10^5 |df|$. Since
$|dr_J/dJ|<3$, these estimates place the zero within
$10^{-30\,000\,000}$ of an axial critical point.
The Jacobian of $B$ differs from the Hessian of $f$ by
less than $10^{-28\,000\,000}$ there, using $\epsilon/a^2$.
Near either saddle the two diagonal Hessian entries have
opposite signs with absolute values above one. Such zeros
are simple of index $-1$.

Where $\iota L<a$, at a zero $|f_x|<10^{-49\,000\,000}$.
Projection to the cut changes this derivative by at most
$\lambda^{-3}a$. Concavity there puts the zero within
$10^{-9\,000\,000}$ of a cut maximum. In its box of radius
$10^{-12}$, $.01<i f_y<100$. Since
$|f_y+\epsilon/L|<10^{-49\,000\,000}$ at the zero,
$\iota=-i$ and $\epsilon/200<\iota L<200\epsilon$.

The index on a periodic Jordan curve is one, by the turning
number of its tangent. If the interior contained only zeros
near saddles, they would be finite in number by compactness
and simplicity, with nonpositive total index. Thus a zero
near a peak or a cut maximum must lie inside.

\paragraph{Excluding collapse.}
Above the saddle band, $\Omega$ lies in a single sign of $W$
because $f>F-b_0>M_p$. In a major piece the required zero
is near the peak, and in a minor piece it is near the cut
maximum. Denote the corresponding height by $F_0$.
If $F_0-F\le\eta$, then $\Omega$ stays within a box of radius
$10^{-12}$ about this point. Indeed, at a peak the Hessian
bound puts $f$ below $F_0-10^{-27}$ on a circle of radius
$10^{-13}$. At a minor contact of abscissa $x_i$ we have
$f\le f_i-(x-x_i)^2-.01\,\iota L$ locally. The three edges
in the open half-plane of the rectangle
$|x-x_i|<10^{-13}$, $0<\iota L<10^{-13}$ are again below
$F_0-10^{-27}$. In either case connectedness confines
$\Omega$ because it contains the zero and misses those edges.
On each of the four boxes the coefficient of $d\psi$ has
constant sign and magnitude above $10^{-5}$. The same strict
sign holds for $d\Theta$, contradicting \eqref{eq:stokes-zero}.
This proves the deficit bounds. Below and within the saddle
band the gaps between critical heights already suffice.

A zero near a peak now belongs to the set at threshold $F_1$.
From a zero near a cut maximum move at fixed $x$ to
$\iota L=2a$. Along this segment $|f-f_i|<b_0$ by the
gradient bound, and $|E-f|<b_0$ since $\iota L\ge\epsilon/200$.
The ordering of heights or the deficit bound gives
$f_i-F_1>2b_0$. The segment stays at energy above the
orbit, so its endpoint in the higher set is still inside.

\paragraph{Area of the symmetric difference.}
Off the saddle band take the annular half or the component
of sign $i$ at threshold $F$ on the original side of the cut.
In the saddle band retain precisely the signs of $W$ for
which the higher component is inside. This selects at least
one lobe. In both cases $D$ and $\Omega$ agree above $F_1$
outside the strip $0<\iota L\le a$. There the symmetric
difference lies in a band of width at most $50b_0$ in $f$.
On either monotone radial branch an interval of length $k$
spans at least $k^2$ in height since $f_{rr}<-2$.
Integration in angle, using $r<1$, gives
\[
        \operatorname{area}(D\triangle\Omega)
                   \le4\pi\sqrt{50b_0}+2a .
\]
The same bounds on the smooth forms hold on $\overline D$
since $Q^m|K|\ge e^{m(F-16b_0)}>10^{-17\,803}$ there.
Use \eqref{eq:stokes-zero} and apply Stokes' theorem to
each piece separately. The saddle boundaries are piecewise
smooth by the Morse lemma. We obtain
\[
 \left|\int_{\partial D}\psi\right|
 \le 2\lambda^{-7}(4\pi\sqrt{50b_0}+2a)
                   +2\pi\epsilon\lambda^{-15}<10^{-1\,000\,000}.
\]

\paragraph{The section crossing.}
In the annular and major cases the ray starts in the included
component. On the ray $\iota L>.001$ up to the circle.
At each crossing $f<F+b_0\le M_q-\eta+b_0$.
Integrating $2f_r f_{rr}\ge-4f_r$ from $r_q$ gives
$-f_r\ge 2\sqrt{M_q-f}$ there. Thus $B$ has strictly
negative radial coefficient. All crossings have the same
orientation, so there is exactly one. The geometric checks
are in \texttt{geometry.py}, with the detailed estimates in
\texttt{area.md}, both under \texttt{Next106/global/}.
\end{proof}

\section{The exact count between the conics}\label{sec:negative}

\begin{proposition}\label{prop:negative}
There are exactly $15$ nonconstant periodic orbit images with $K<0$.
Their distribution by limiting contour is
\begin{center}\normalfont
\begin{tabular}{@{}lcc@{}}
\toprule
Contour & $L>0$ & $L<0$\\
\midrule
Half of an annulus &3&3\\
Minor piece of a disk &0&0\\
Major piece of a divided disk &0&8\\
Full disk around a peak &1&0\\
\midrule
Total &4&11\\
\bottomrule
\end{tabular}
\end{center}
\end{proposition}

\begin{proof}
For a region $D$ of Lemma~\ref{lem:detect} away from the saddle
band, write $h=-e^{mF}$, $t=e^F$ and
\[
 A=1-1/q,\qquad j=\log\frac{m|h|}{qA^{m+1}},\qquad
 P=\frac{I(h)}{|h|}=-\int_{\partial D}\psi .
\]
The last sign uses counterclockwise orientation and $h<0$.
To apply \eqref{eq:small}, it suffices to keep $|P|$ above
$10^{-1\,000\,000}$ outside the existence brackets. We derive
larger margins, including near a peak or a contact where the
integral tends to zero. Sections~1--5 of the proof file
\texttt{After75/negative/RESULTS.txt} and
\texttt{Next106/global/rest/README.md} give the integral bounds
used below. The associated programs are listed in
Section~\ref{sec:verify}.

\paragraph{Annular halves.}
Put $L_0=1-1/p$ and $t_s=e^{M_p}$. Through $t=L_0/2$, the
upper test satisfies
\[
 P_F=c(t)+m\mathcal B_+/t^m+B(t)/t,\qquad
 -14\,000<c(t)<-13\,000 .
\]
Here $B(t)$ is $t$ times the contribution to the slope from
the outer arc and its cut terms in Section~\ref{sec:low_slopes75}.
The angular enclosure gives $.4<B(t)<.8$ through $t=.0001$
and $B(t)<13\,000\,t$ from there through $L_0/2$. Put
$a=1.472\cdot10^{-22}$, $b=1.5\cdot10^{-22}$ and
$c=2\cdot10^{-5}$. The program \texttt{low.py} checks
\[
 m\mathcal B_+ a^{1-m}+.8<0,\qquad
 m\mathcal B_+ b^{1-m}-14\,000c+.4>0.
\]
Since $m\mathcal B_+ t^{1-m}$ increases and stays negative,
these inequalities bound $tP_F$ on the first two of
\[
 (0,a],\qquad [b,c],\qquad [.0001,L_0/2].
\]
The test is decreasing, increasing and decreasing, respectively.
Each interval contains one of the upper annular brackets.
Integration of the slope bounds from the left ends of the two
gaps gives $P<-10^{20}$ and $P>8000$ respectively there.
From $L_0/2$ up to $t_s$, the lower test starts above $8000$
and the derivative of the lower $I$ in $h$ is below $-10\,000$.
Thus the lower test stays above $8000$ by integration in
$|h|=-h$. The two tests are negatives. On moving each endpoint
of a bracket inward by $10^{-4}$ times its width in $t$, the
endpoint signs stay opposite with $|P|>1$. This gives $|P|>1$
off the three smaller brackets on each side, including arbitrarily
near the saddle.

\paragraph{Regions that shrink to a point.}
Let $n$ be the coefficient of $dU\wedge dW$ in $d\psi$.
Consider a minor cap at energy $f_i-s$ or a full disk at
$M_q-s$, with $0<s\le10^{-40}$. The local curvature and normal
derivative bounds in the proof of Lemma~\ref{lem:detect} confine
the region to a box of radius $4\cdot10^{-15}$ in principal
coordinates. Throughout the box $|n|>10^{-5}$ and $|\nabla f|<100$.
The region contains a square of side $s/1000$ on the allowed
side with a corner at the maximum, up to its boundary.
Stokes' theorem gives $|P|>10^{-11}s^2$.

\paragraph{Both minor pieces.}
Here $P$ is positive. For $W>0$, the polynomial
\[
 Q^2K^2d\psi= QK\,d\omega-(K\,dQ+Q\,dK)\wedge\omega
  -dT\wedge(K\,dQ+\nu Q\,dK)+(\nu-1)T\,dQ\wedge dK
\]
has negative coefficient on the minor side with $Q\ge .04$.
For $t\ge .05$ this covers the whole region. At a deficit at
least $\eta=10^{-10\,000}$, inclusion of the small cap at
deficit $\eta$ gives $P>10^{-11}\eta^2$. At $t<.05$ the
negative contribution of the patch
$ .08\le W\le .081,\ |h|/.09^m\le -K\le2|h|/.09^m$
outweighs all possible positive density at $Q<.04$.
Changing variables to $(W,-K)$ gives
\[
 P\ge \big(.09^m/12\,000-10^4 .04^m/.02^2\big)/|h|>1 .
\]
For $W<0$, the derivative formula of Section~\ref{sec:low_slopes75}
gives $I'(h)>0$ for $j\ge-35$ up to contact. Two integrations
by parts in the $W$ term combine it with the cut terms before
enclosure. The resulting lower integral is positive on every
contact interval by the subdivision in \texttt{peaks.py}.
Moving down in $F$ from contact increases $h=-|h|$ and decreases
$|h|$, so the small-cap bound again applies. Below $j=-35$,
the bounds $I'(h)>-10^6$ and $P(-35)>10^8$ in the $j$
coordinate give $P>9.9\cdot10^7$ by integration.

\paragraph{Full periods.}
Here write $H=|h|$. Let $D_0(H)$ be $I(-H)$ on the full lower oval, continuing
across the cut when necessary. The full upper integral is
$-D_0$. Set $z=Q$, $B(z)=q(A-z)z^m$, $z_c=mA/(m+1)$
and $M=B(z_c)$. With $E_2$ from Section~\ref{sec:fixedlow},
\[
 D_0(H)=\frac{2}{\sqrt{q-p}}\int_0^A
       z^{m/2-2}E_2(z)\sqrt{(B(z)-H)_+}\,dz ,
 \qquad (a)_+=\max(a,0).
\]
Push the signed measure in front of the square root forward
by $v=B(z)$. Up to a common positive factor the density is
the sum, over the two preimages of $v$, of
\[
             \frac{E_2(z)\sqrt{A-z}}{z|z-z_c|}.
\]
The quadratic $E_2$ is convex, positive at zero and negative at
$z_c$ and $A$. On both branches $E_2(z)/|z-z_c|$ increases
strictly with $|z-z_c|$ by expansion about $z_c$. Moving from
$v=M$ down to zero, the upper-branch term increases while
remaining negative. Once the lower-branch term becomes
nonnegative, it increases to infinity. In order of increasing
$v$ the density therefore changes from positive to negative
just once.

Split that density into positive and negative parts and write
$D_0=D_+-D_-$ for their integrals against $\sqrt{(v-H)_+}$.
Both parts are nonincreasing in $H$, with $D_->0$ for $H<M$.
The ratio of the kernel at a larger $H$ to the old kernel is
nondecreasing in $v$ where the old kernel is positive.
Consequently $D_+/D_-$ is nonincreasing.

Take $H_l,H_r$ at $j=-1.29522955479054395\pm9\cdot10^{-18}$
in increasing order. The endpoint values of $D_0/H$ have
signs $+,-$ and magnitudes above $10^{-25}$.
Monotonicity gives the same lower bound for $H\le H_l$.
For $H_r\le H\le H_\eta=M e^{-m\eta}$ it gives
\[
 \frac{-D_0(H)}{H}\ge
 \frac{|D_0(H_r)|}{D_-(H_r)}
 \frac{|D_0(H_\eta)|}{H_\eta}>10^{-100}\eta^2.
\]
Here $H_r>10^{-40}$, the absolute integral gives $D_-(H_r)<1000$,
and the last factor has the small-disk bound. At the zero only
the upper oval is uncut. Its smaller bracket lies strictly
inside the upper full bracket of Section~\ref{sec:lateslope75}.

\paragraph{Major pieces and the saddle.}
At the two contacts the full tests are bounded away from zero.
The upper full test is below $-2\cdot10^{-7}$ up through its
contact and the lower one is below $-2\cdot10^{-10}$ at its
contact. Subtracting the positive minor test keeps the divided
upper test negative. The divided lower test is below
$-9.9\cdot10^7$ for $t\le.112$ by the derivative bound toward
the saddle. It is below $-5\cdot10^{-11}$ throughout the
original upper full bracket. From $H_r$ through lower contact
it is at most the full lower test. Thus on this family we have
$|P|>10^{-20\,100}$ for
\[
     t\le .112 \qquad\text{or}\qquad j\ge -1.29522955479054396 .
\]
Section~\ref{sec:interp} gives $|P|>10^{-730}$ outside the
eight lower major brackets on $t\ge .110$, $j\le-1.295$.
The ranges overlap at both ends.

At the saddle the two lobes on each side partition the limiting
annular half up to area zero. Their integrals are continuous
in the limit by the area estimate in Lemma~\ref{lem:detect}.
The bounds just proved for the $W<0$ pieces and the annular
sums imply that each lobe integral has magnitude above
$9\cdot10^7$ and each same-side sum has magnitude at least
$8000$. None of the three possible selections on either side
satisfies \eqref{eq:small}.

\paragraph{Uniqueness for the actual return.}
Every orbit must now cross the ray in Lemma~\ref{lem:detect}
once. Reapply that lemma with $F=E$ at the crossing. Its
necessary inequality places this energy itself in one of the
15 brackets. The mark differs in radius from the outer point
at $f=F$ by at most
\[
       \frac{|f-F|}{2\sqrt{\eta-b_0}}<\delta^{10},
       \qquad \delta=10^{-50\,000},
\]
by the slope bound on the ray in the detection proof.
It is the continued mark of Proposition~\ref{prop:exteriorquant}.
The unique crossing makes it a fixed point of the return.
Proposition~\ref{prop:existence} gives exactly one fixed point
in each bracket. This proves the table.
\end{proof}

\section{Uniform bounds between the brackets}\label{sec:interp}

Two ranges remain in the proofs of
Propositions~\ref{prop:central} and~\ref{prop:negative}.
For each range we work with the lower contour and the derivative
$S(j)=I'(h)$ in \emph{signed} height $h$. The change of variable
to $j=\log(m|h|/(qA^{m+1}))$ gives $dj/dF=m$ and $dh/dj=h$.
Differentiating removes the reference term whose cancellation
can cost thousands of digits.

\subsection{From derivative bounds to exclusions}

For the divided lower major contour, $h<0$ and $P=I/|h|$.
Write $Y=e^jP$. We have $Y'=-e^j S$, where the prime on $Y$
denotes differentiation in $j$. For the central contours, $h>0$.
On the lower side take $D$ to be the counterclockwise return
displacement divided by $\sigma$. On the upper side take its
negative. The two limiting integrals in these conventions
coincide by cancellation of the full period. Write $Y=e^jD$.
Then \eqref{eq:exteriorC1} gives
\[
             \big|e^{-j}Y'-S\big|<2\delta .
\]
Indeed the error in $D$ is below $\delta$ and that in
$dD/dj$ below $\delta/m$.

The windows in the table have radius $.004$ in $j$. They enclose
possible changes of sign of $S$. For a center $r$, the bound
$B_r$ exceeds $|S|$ inside the window and is smaller than
$|S|$ on $[r-.10,r-.05]$. Between windows, including the end
intervals, the signs of $S$ alternate. They start positive for
the central test and negative for the lower major test.
The magnitudes exceed $10^{-90}$ and $10^{-16}$ respectively.
The programs \texttt{middle.py} and \texttt{major.py} check all
these inequalities on intervals.
\begin{center}
\begin{tabular}{@{}rr@{\qquad\quad}rr@{}}
\toprule
\multicolumn{2}{c}{Central} & \multicolumn{2}{c}{Lower major}\\
$r$ & $B_r$ & $r$ & $B_r$\\
\midrule
$-2299.9409$&$.3$ & $-270.01425$&$2\cdot10^{-7}$\\
$-1532.4596$&$.2$ & $-76.76028$&$10^{-9}$\\
$-261.1883$&$2\cdot10^{-7}$ & $-31.02834$&$10^{-10}$\\
$-71.8109$&$10^{-9}$ & $-14.38068$&$3\cdot10^{-11}$\\
$-27.9756$&$7\cdot10^{-11}$ & $-6.85552$&$2\cdot10^{-11}$\\
$-12.4886$&$10^{-11}$ & $-3.17214$&$4\cdot10^{-11}$\\
$-5.67565$&$3\cdot10^{-12}$ & $-1.51101$&$5\cdot10^{-10}$\\
$-2.0050$&$4\cdot10^{-13}$&&\\
$3.1375$&$10^{-17}$&&\\
$7.9895$&$3\cdot10^{-22}$&&\\
\bottomrule
\end{tabular}
\end{center}

Outside the windows $Y$ is strictly monotone on each interval.
Suppose it is already moving away from zero at $r-.10$.
The growth in $|Y|$ on $[r-.10,r-.05]$ then exceeds the
largest possible loss anywhere in the window, since
\[
 .05\,e^{r-.10}(B_r-2\delta)>
 .008\,e^{r+.004}(B_r+2\delta).
\]
Consequently $Y$ keeps its sign and its earlier lower bound
in magnitude throughout the window. This argument does not
require locating all the zeros of $S$.

\paragraph{Nine central pairs.}
At $t=.026$ we have $D>3000-\delta$ by
Section~\ref{sec:central}. At $v=.0021$ we have
$D<-10^{-420}+\delta$ by the upper chord sign in
Section~\ref{sec:fixedchords75}. Thus the first monotone
interval starts positive and increases. The last increases to a
negative endpoint. Each of the nine intervening intervals
contains a known zero before the next $r-.10$, by the strict
ordering checks in \texttt{anchors.py}. Thus the growth argument
applies at each window and there are exactly nine zeros per
side. These are the three middle pairs of
Section~\ref{sec:low_slopes75}, the five pairs of
Section~\ref{sec:lateslope75} and the first chord pair of
Section~\ref{sec:fixedchords75}.

\paragraph{Eight lower major brackets.}
On $t\ge .110$, $j\le-1.295$ we have $-1600<j<0$.
Each of the eight monotone intervals contains one bracket
with opposite endpoint signs and $|P|>10^{-32}$ at both
endpoints. When a window follows, the bracket precedes $r-.10$.
Monotonicity and the growth argument give, off the bracket
interiors, the margin needed in Section~\ref{sec:negative},
\[
                 |P|\ge |Y|\ge e^{-1600}10^{-32}>10^{-730}.
\]

\subsection{Why the bounds hold between interpolation nodes}

Analytic continuation turns the computed node values into
uniform bounds. Section~\ref{sec:verify} locates the files
\texttt{central.md} and \texttt{major.txt} with the details
of the complex estimates for the two families.

\paragraph{Regularizing the integrals.}
Use $z=Q$, $\Delta=q-p$ and $L_0=1-1/p$. The two radicands
on a contour of signed height $h$ are
\[
 R_U(z)=\Delta U^2=q(A-z)+h/z^m,\qquad
 R_W(z)=\Delta W^2=p(z-L_0)-h/z^m .
\]
For the central contours $h>0$. Put $D_U=-q$, $D_W=p$, and
write $r_X$ for the turn $R_X(r_X)=0$ for $X=U,W$. The divided
difference
\[
 \Phi_X(z)=\frac{R_X(z)}{D_X(z-r_X)}
   =1+\frac{m}{|D_X|}\int_0^1
        \frac{h\,d\beta}{[r_X+\beta(z-r_X)]^{m+1}}
\]
extends through the turn. Write $E_U=E_2$, $E_W=E_1$.
For each cut endpoint $x$, set $z_x=Q(x,-d)$. The signed
primitive of the corresponding term in \eqref{eq:diskprime75}
from $r_X$ to $z_x$ is
\[
 J_X(x)=\frac{X(x,-d)}{D_X}
 \int_0^1\frac{E_X(\xi)\,d\beta}
        {\xi^2\sqrt{\Phi_X(z_x)}\sqrt{\Phi_X(\xi)}},
 \qquad \xi=r_X+\beta^2(z_x-r_X).
\]
This follows by substitution and
$D_X(z_x-r_X)\Phi_X(z_x)=\Delta X(x,-d)^2$.
The prefactor retains the sign of $X$ when a cut endpoint
crosses an axis. With $a<b$ the cut abscissas we obtain
$S=[G/Q-H_w+J_U+J_W]_a^b$.

For the lower major contour subtract the derivative on the
upper minor piece from the derivative on the full lower oval.
The $U$ terms split at the two turns of $R_U$, and all four
integrals run from a turn $e$ to another endpoint $f_0$.
Set $z=e+(f_0-e)\beta^2$. The square-root singularity is
removed by factoring out $\beta^2$ from $R_U(z)$.
The $W$ term uses a straight segment. In both families, a
logarithm of a small distance to a cut root of $K$ is evaluated
from $\log|h|-m\log Q$ by factoring $K$.

\paragraph{Complex enclosures.}
The endpoints vary with $j$. For example, a change of
abscissa by $w$ at a cut endpoint changes the log-height by
$\sum_i d_i\log(1+w/u_i)$, where the $u_i$ are signed
distances to the four roots and the weights are $m,m,1,1$.
To invert on a disk of radius $\rho$ in $j$, use a radius
$b<\min |u_i|$ satisfying
\[
 \sum_i\frac{d_i b^2}{2|u_i|(|u_i|-b)}
    < b\left|\sum_i d_i/u_i\right|-\rho .
\]
The left side bounds the nonlinear remainder. Rouch\'e's
theorem gives a single simple root in the $w$ disk for every
increment of modulus at most $\rho$. Near a zero of a factor
one can instead center the disk there and bound the product
on its boundary.

The programs check that no continued radicand after
regularization vanishes along the integration paths.
In the central calculation $\Re\Phi_X>1/2$. In the lower
major calculation the factored $U$ radicands have modulus
above $10^{-8}$ and the $W$ radicand has real part above $.005$.
The holomorphic branches continue from the real interval.
On each verified disk the integral bounds give $|S|<10^{15}$
for the central family and $|S|<10^{13}$ for the lower major.

\paragraph{Interpolation error.}
The disk contains the Bernstein ellipse of parameter 4
for the chosen interval. After mapping the interval to
$[-1,1]$, write $x=(w+w^{-1})/2$ and apply Cauchy's
inequality on $|w|=4$. If the bound is $B$, the degree-$k$
Chebyshev coefficient for $k>0$ has modulus at most
$2B\,4^{-k}$. At the extrema of $T_n$ each higher term
agrees with a single polynomial $T_i$ with $i\le n$.
Both polynomials are bounded by one on the interval.
Thus the uniform interpolation error is at most
$4B\sum_{k>n}4^{-k}$, plus the coefficient radii from
interval arithmetic and the magnitudes of discarded terms.
On each subinterval a change to the power basis bounds
the deviation from the constant term by the sum of the
absolute higher coefficients. Together these bounds certify
the inequalities above, including at shared endpoints.

\newpage
\section{Nesting and stability of the 75 cycles}
\label{sec:configuration}

Write $\mathrm A$ for attracting
and $\mathrm R$ for repelling in forward time. In the following
table read each sequence from outside to inside. A power repeats
a pair, and the bar separates the two groups in
Figure~\ref{fig:configuration}.

\begin{proposition}\label{prop:configuration}
The 75 cycles form four nests with mutually disjoint outer
interiors. Their sizes and forward-time stabilities are
\[
\begin{array}{c|r@{\quad}l|r@{\quad}l}
 &\multicolumn{2}{c|}{L>0}&\multicolumn{2}{c}{L<0}\\ \hline
 K>0 &38&(\mathrm{AR})^{11}\mid(\mathrm{AR})^{8}
     &22&(\mathrm{RA})^{11}\\
 K<0 &4&\mathrm{RAR}\mid\mathrm A
     &11&\mathrm{ARA}\mid(\mathrm{AR})^{4}
\end{array}
\]
In total 38 cycles attract and 37 repel.
\end{proposition}

\begin{proof}
We first work in the auxiliary plane. In each region there is a
common ray that crosses every cycle in that region exactly once,
transversely. With $\delta=10^{-50\,000}$, take
\[
\begin{array}{c|cc}
 &L>0&L<0\\ \hline
 K>0 &x=x_\tau,\ y\ge0 & x=x_\tau,\ L\le-\delta^5\\
 K<0 &U=0,\ W\ge r_q & U=0,\ W\le-r_q .
\end{array}
\]
These crossings follow from the section bounds in the proof of
Proposition~\ref{prop:exteriorquant} and the radial graphs of
Lemma~\ref{lem:mixbound75}. In particular, the upper clipped
marks lie at $y>0$ since $|x_\tau|<0.1$, the nominal disks
before clipping contain the disk of radius $0.2$ about the
origin, and the marks move by less than $\delta^{10}$.
The lower clipped central marks have $|L|>\delta^3/2$.

By the Jordan curve theorem the endpoint of each ray lies inside
all the cycles of the corresponding region.
Their boundaries are disjoint by uniqueness of solutions, so
their interiors are nested. Each interior stays in its own
region. Indeed, the disk, the half-planes and the inside of the
ellipse are convex. For a cycle outside the ellipse, the closed
elliptic disk connects to infinity along the cut without crossing
the cycle. Finally, the chart \eqref{field75} maps each closed
Jordan disk homeomorphically onto a compact disk, preserving
these inclusions in the polynomial plane.

Along each ray the mark energies $E=f_\epsilon^*$ decrease outward.
Indeed, the section estimates give a negative outward derivative
at the marks, and $E$ is strictly concave between them.
For $K>0$ this follows from concavity of $Q$ and $K^*$.
On the $W$ axis, $-K^*$ is a quadratic with two real roots
of opposite signs, so $\log|K^*|$ is concave on each outer
branch. Thus increasing energy lists the cycles from outside
to inside. The level $f_\tau$ separates the two upper central
groups, and the saddle height $M_p$ separates each annular group from its peak group.

For the 59 first-order cycles,
a change from minus to plus in $I/|h|$ as energy increases gives
an attracting cycle. Indeed, $\sigma>0$ and
\eqref{eq:exteriorC1} preserves the endpoint signs of $I/h$
in the counterclockwise displacement. Each refined bracket
has just one simple crossing, by the signed derivative bounds
at zeros. By the orientation calculation in
Section~\ref{sec:exteriorquant}, for $K<0$ this is the
forward return and $I/h=-I/|h|$. For $K>0$ it is the inverse
return and $I/h=I/|h|$. In either case the forward multiplier
at the simple crossing is less than one. The opposite crossing
gives repulsion. Applying this rule to the signs in
Sections~\ref{sec:fixedlow} and~\ref{sec:fixedchords75} gives
the clipped, annular and peak entries. In particular, below the
cut the innermost annular and outermost peak cycles both attract.
For the 16 uncut central cycles the counterclockwise return is
again the inverse return. Its displacement has the signs of
$-T_{16}$ at the window endpoints by \eqref{eq:close16}.
In increasing energy the first crossing is from minus to plus,
and the rest alternate.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:main}]
Section~\ref{sec:field} gives degree four.
Lemma~\ref{lem:clearance} leaves only the two cases $K>0$ and
$K<0$ in the chart. Propositions~\ref{prop:central}
and~\ref{prop:negative}, with the uniform estimates of
Section~\ref{sec:interp}, give $60+15=75$ images.
Proposition~\ref{prop:existence} already gives 75 distinct
hyperbolic cycles. They therefore exhaust the list.
Proposition~\ref{prop:configuration} gives their arrangement
and stabilities.
\end{proof}

\section{Persistence under coefficient perturbations}\label{sec:open}

\begin{corollary}\label{cor:open}
In the space of pairs of real polynomials of total degree at
most four, there is an open neighborhood of \eqref{field75}
on which the count, nesting and stabilities of
Theorem~\ref{thm:main} hold.
\end{corollary}

\begin{proof}
All 75 orbits continue by the implicit function theorem on
their transverse returns. Their multipliers stay on the same
side of one. Since the original cycles are disjoint compact
curves, we may take the continuations in pairwise disjoint
tubular neighborhoods and retain their nesting. The problem
is to rule out new orbits. The proof files in
\texttt{Next106/nearby/} give details of the estimates below.

\paragraph{Uniform confinement.}
Keep $\epsilon,\sigma$, the chart and $E$ fixed. Write $P,N$
for perturbations of the polynomial components, and set
$\bar P=L^4P(x/L,1/L)$, $\bar N=L^4N(x/L,1/L)$.
The change to $\alpha$ is
\[
                 -\bar N\,dx+(x\bar N-\bar P)\,dL/L .
\]
Its value on $V=(x,L)$ in the $x,y$ axes is $-\bar P$,
which is $o(1)r^4$ uniformly for $r\ge1$ as the coefficients
tend to zero. Thus $\alpha(V)>.02r^4$ persists there.
Write $x\bar N-\bar P=H_0(x)+L H_1(x,L)$. Equivalently, change
$\omega_1$ by $(\bar N\,dx-H_1\,dy)/(\sigma\epsilon)$ and
$T$ by $-H_0/(\sigma\epsilon)$. Both changes tend to zero,
since the two parameters are fixed. The degree of $L\alpha$
stays at most five. All strict bounds for the inputs in the
compact part of Lemma~\ref{lem:clearance} persist. The reference
form $R_0$ changes by an exact differential. Its two ellipse
arc integrals remain opposite with magnitudes above
$10^{-16\,100}$ by continuity. This gives the same clearance,
including $|L|>10^{-25/\epsilon}$, uniformly for nearby fields.

\paragraph{Between the conics.}
Use the original test $\psi$ with the perturbed $\Theta$.
On the compact set $r\le1.001,\ Q,-K\ge\lambda/30$ where
$\lambda=10^{-20\,000}$, the latter varies continuously in
$C^1$. Doubling the error bound $\epsilon\lambda^{-15}$
leaves all the strict estimates in Lemma~\ref{lem:detect}
valid. Every orbit still crosses its ray exactly once in one
of the original brackets. An extra orbit on each of a sequence
of fields converging to the specified one would yield a
subsequence of marks converging in a single closed bracket.
The transverse return at the limiting mark continues smoothly
in both the mark and the field. Since each nearby orbit crosses
the ray only once, it must fix this continued return. In the
limit we obtain the original fixed point. Its simplicity gives
local uniqueness of the continuation, a contradiction.

\paragraph{Inside the ellipse.}
The closed set $Q,K\ge10^{-20\,000}$, $|L|\ge10^{-25/\epsilon}$
has compact image in the polynomial plane. It contains all
possible central orbits of nearby fields. We show that every
equilibrium of the specified field in this set is a hyperbolic
sink or source.

At such an equilibrium $|\nabla E|\le10^{60\,010}\epsilon$
by $dE=\sigma\Theta$ as covectors there.
On each convex domain $Q,K^*>0$, $\pm L>0$ we have
$\nabla^2 E\le-2\mathrm{Id}$, so
$2|v-w|\le|\nabla E(v)-\nabla E(w)|$.
Take $v=0$ above the cut and
$v=A_\tau-(0,\epsilon/f_y(A_\tau))$ below.
At either point $|\nabla E(v)|<10^{26}\epsilon$.
Below the cut the normal terms $f_y(A_\tau)$ and
$\epsilon/L(v)$ cancel. Hence every such equilibrium is
within $10^{60\,011}\epsilon$ of the origin or $A_\tau$,
respectively.

In the upper region the unique nearby equilibrium has strictly
rotating linear flow by the radial estimate in
Section~\ref{sec:central}. Its linearized one-turn radial
factor is $1+C_0(\epsilon,0)>1$ in the counterclockwise
direction by \eqref{eq:center-factor}. In the lower region the
symmetric part of the Jacobian of the coefficient vector of
$dE-\sigma\Theta$ is negative definite, using
$\|D\Theta\|<10^{100}$ there. After a quarter-turn the determinant
is still positive and the trace is
$\sigma[d\Theta]_{dx\wedge dy}\ne0$ by the tangency estimate.
Both tests give the asserted hyperbolicity. In particular
there are only finitely many equilibria in the compact set.

Any additional periodic orbits must avoid fixed neighborhoods
of those equilibria and of one transverse mark on each known
central cycle. At a sink, a small ellipsoid given by a quadratic
Lyapunov function traps nearby trajectories. Center it on the
continued equilibrium to obtain a common excluded neighborhood.
Reverse time for sources. At a cycle use a short section with
one crossing direction and a smaller section interval that
returns into it. Hyperbolicity gives a unique fixed point there
for all sufficiently close fields. Any periodic orbit meeting
the smaller interval must fix the return by alternation of
crossings of a Jordan curve. Transversality extends the
exclusion to an open neighborhood of the mark.

If extra orbits existed for fields converging to the given
one, choose one point on each and take a convergent subsequence.
By continuous dependence the forward trajectory from the limit
stays in the remaining compact set. Its limit set contains no
equilibrium and hence is a periodic orbit by the
Poincar\'e--Bendixson theorem. Such an orbit must contain one
of the excluded marks. This contradiction proves the corollary.
The argument gives no numerical radius.
\end{proof}

\section{Proof files and reproducibility}\label{sec:verify}

The versioned repository \proofrepo{} contains the paper,
rational data, proof notes, numerical checks and complete Lean
sources. Use the directory \texttt{quartic75/} at tag
\texttt{quartic75-v1}. The steps below distinguish three
different checks.

\subsection{The numerical inequalities}

From \texttt{verification/companion/anc/} run
\begin{verbatim}
python -I -B check_all.py --parallel
\end{verbatim}
The same command works from \texttt{anc/} in the arXiv source
package. It requires \texttt{python-flint} in the isolated
Python environment. Omit \texttt{--parallel} for a serial
run. Keep assertions enabled. A full run verifies 32 input
hashes before and after the 14 commands. It includes the
existence and slope checks of \texttt{Paper75/arxiv/anc/check.py}.
The central interpolation covers 268 intervals and 15,823 nodes.
The lower major interpolation covers 79 intervals and 3,887 nodes.
The final line is \texttt{14 full commands passed}.
The option \texttt{--smoke} samples only a few intervals.

The computations use exact rational arithmetic, Arb and Acb
balls and certified Petras quadrature~\cite{arb,integration}.
Strict inequalities require separated enclosures. Newton
iteration can propose a bracket, after which the endpoints
are checked by sign. The analytical domain, truncation and
return estimates justify the use of these computations for
the fixed field. No trajectory is integrated numerically at
$\epsilon=10^{-50\,000\,000}$.

Paths in the table are relative to \texttt{verification/companion/anc/}.
The directory names preserve relative links in the original
proof notes and programs.
\begin{center}
\small
\renewcommand{\arraystretch}{1.14}
\begin{tabular}{@{}lll@{}}
\toprule
Argument & Directory & Detailed proof\\
\midrule
Clearance & \texttt{After75/escape} & \texttt{barrier.tex}, \texttt{clearance.tex}\\
Full central ovals & \texttt{After75/wider} & \texttt{README.md}, \texttt{RETURN.md}\\
Low and saddle estimates & \texttt{After75/negative} & \texttt{RESULTS.txt}\\
Clipped central returns & \texttt{Next106/transition} & \texttt{fixed.md}, \texttt{central.md}\\
Detection by area & \texttt{Next106/global} & \texttt{area.md}\\
Lower major contour & \texttt{Next106/global/major} & \texttt{major.txt}\\
Other negative levels & \texttt{Next106/global/rest} & \texttt{README.md}\\
Neighborhood & \texttt{Next106/nearby} & \texttt{barriers.md}, \texttt{central.md}\\
\bottomrule
\end{tabular}
\end{center}
For the low levels, peaks and saddle the programs are
\texttt{low.py}, \texttt{peaks.py} and \texttt{saddle.py}.
The margin checks are in \texttt{checkrest.py}.
The file \texttt{check\_all.py} lists all commands with
their working directories.

\subsection{The configuration}

The file \texttt{cycles.csv} lists the 75 cycles individually,
from the outside in for each nest. Each row gives the immediately
enclosing cycle, if any, a section coordinate, the two exact
endpoints of a bracket, the displacement signs and the
forward-time stability. Use the rays of
Proposition~\ref{prop:configuration}. For $v$ and $v/a_*$
the smaller coordinate corresponds to the higher energy.
From \texttt{quartic75/}, run
\begin{verbatim}
python -I -B cycles.py
\end{verbatim}
to compare the catalog with the slope tables. This is a
transcription and ordering check. The sign and slope bounds
come from the preceding proofs.

\subsection{Scope of the Lean proof}

The Lean~4 project uses mathlib~\cite{lean,mathlib} and adapts
flow arguments from~\cite{fourlean}. It proves that both
components of \eqref{field75} have degree four. The theorem
\texttt{Full75.seventy\_five} proves the lower bound without
hypotheses. The theorem \texttt{Full75.seventy\_five\_disjoint}
gives 75 pairwise disjoint orbit images in the polynomial plane.
Each is isolated and has a forward transverse first return
with positive derivative different from one.

The formal proof constructs its own sections and checks
inequalities by integer arithmetic. For the 16 uncut ovals
it subtracts two terms with known integrals and approximates
a primitive of the remaining integrand on six angular intervals.
Bounds on the residuals control the errors in the period
and its derivative. The cap identity, identification of
individual witnesses, the upper bound, configuration and
coefficient neighborhood are outside the formalization.

See \texttt{formal/lean/FULL.txt} for the pinned dependencies,
build commands and axiom check. For this release we reran all
14 numerical checks with Python 3.13.5, \texttt{python-flint}
0.9.0 and FLINT 3.6.0. We compared the 24 rational inputs
and the 90 monomial entries with the Lean field and matched
all 1,413 reconstructed Lean source files to the standalone
project. The kernel audit distributed with the construction
predates this release. We did not rerun the Lean kernel.

\paragraph{Provenance.}
OpenAI Codex was used to develop the construction and proofs,
write verification programs and Lean code, draft this paper
and carry out internal reviews. The text is primarily
AI-generated. At the time of deposit no part had been checked
and understood by a human. The work has not undergone
external peer review.
\phantomsection

\end{document}